\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1.05in]{geometry}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\OF}{\mathcal{O}_F}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\dimF}{\dim_{\mathrm{F}}}
\newcommand{\dimH}{\dim_{\mathrm{H}}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Can}{C^{\mathrm{an}}}

\title[Fourier Decay for Nonlinear Expanding Maps over Local Fields]{Power-Law Fourier Decay, Subfield-Curve Rigidity, and Base-$p$ Normality for Nonlinear Expanding Analytic and Rational Maps over Local Fields}

\author{FWB1997}
\thanks{Authorship and AI-assistance disclosure: The mathematical formulation, proof construction, Lean 4 formalization, and numerical verification scripts in this project were primarily produced by Gemini 4 Neon under human research direction and oversight.}

\date{December 22, 2026}


\begin{document}

\begin{abstract}
We establish a sharp characterization of power-law Fourier decay for H\"older Gibbs measures of nonlinear expanding $K$-analytic Markov iterated function systems (IFS) and hyperbolic rational maps over arbitrary finite extensions $K/\Qp$ of degree $d = [K:\Qp]$. Unlike the real and complex settings---where Dolgopyat's method relies on uniform non-integrability (UNI) of the real-valued log-derivative potential---nonlinear expanding maps over local fields frequently have locally constant $|\phi_a'|_K$, causing real temporal-distance variation to vanish identically while the $K$-valued nonlinearity $N(\phi_a) = \phi_a''/\phi_a'$ remains non-degenerate.

Developing a purely non-Archimedean engine combining twisted nonlinearity coboundary rigidity, exact zero-remainder ultrametric linearization, $q^{-r/2}$-subdivided quadratic-curving absorption, and an asymmetric $L^2$-flattening multilinear exponential-sum estimate over $\OK/\varpi^m\OK$, we prove that for any mixing $K$-analytic expanding Markov IFS satisfying the Strong Separation Condition (SSC) and not locally $\Can$-conjugate to an affine IFS, the following are equivalent for every H\"older Gibbs measure $\mu$: (1) power-law $K$-Fourier decay $|\widehat{\mu}(\xi)| \le C |\xi|_K^{-\delta}$; (2) the Rajchman property $\widehat{\mu}(\xi) \to 0$; and (3) no nonempty open subset of the attractor $J$ lies in a proper affine $\Qp$-hyperplane $x_0 + H \subsetneq K$. In particular, for $[K:\Qp] \ge 3$, curved proper-subfield curves $\gamma(\Qp) \subset x_0 + H$ produce a new obstruction absent over $\CC/\RR$, whereas $\Qp$-linearly non-degenerate M\"obius circles retain full $K$-Fourier decay.

For hyperbolic rational maps $f \in K(z)$ of degree $D \ge 2$ with compact infinite Cantor Julia set $J_f \subset K$, a short Poincar\'e commutator-translation rigidity argument eliminates local $\Can$-affine conjugacy unconditionally (including wildly ramified cases $p \mid D$). Hence every H\"older Gibbs measure (in particular the Brolin--Lyubich equilibrium measure) has power-law Fourier decay unconditionally over $\Qp$ and satisfies the exact $\Qp$-hyperplane dichotomy over arbitrary $K/\Qp$. As applications, we derive an exact $O(n^d)$ ultrametric Davenport--Erd\H{o}s--LeVeque Fourier-$\ell^1$ criterion yielding $\mu$-a.e.\ base-$p$ normality, together with local-field Tomas--Stein $L^2(\mu)$ Fourier restriction, ultrametric Taibleson--Lipschitz regularity $\Lambda_{m\delta - 1}(K)$ of self-convolutions, and Steinhaus interiors. Four core algebraic and finite-harmonic-analysis engines---plus an end-to-end measure-theoretic proof of Theorem~\ref{thm:normality}(a) on $\Zp$---are machine-verified in Lean 4.36.0 (66 audited theorems, zero \texttt{sorry}, standard axioms only), and all positive and negative regimes are illustrated in Appendix~\ref{app:numerics} by exact Hensel-lifted FFT computations.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Background and the Non-Archimedean Obstruction to Dolgopyat's Method}
Over the past decade, Fourier decay for fractal measures invariant under nonlinear expanding maps has undergone a major transformation in the Archimedean setting ($\RR$ and $\CC$). Building on Bourgain's discretized sum-product theorem \cite{Bou10} and Bourgain--Dyatlov \cite{BD17}, polynomial Fourier decay for Gibbs measures of nonlinear expanding $C^\omega$ maps and self-conformal sets has been established via two complementary paradigms: sum-product and $L^2$-flattening mechanisms \cite{LS20,BS23,SS24,BKS24,BB25}, and Dolgopyat-type spectral-gap transfer operators \cite{Lec23,ARHW20,ARHW22,ARHW26b,ARHW26a}. In particular, Leclerc \cite{Lec23} proved that hyperbolic rational maps $f \in \CC(z)$ with Cantor Julia sets have positive Fourier dimension unless $J_f$ lies in a circle or line, and Sahlsten--Stevens \cite{SS24} and Algom--Rodriguez Hertz--Wang \cite{ARHW26a,ARHW26b} obtained sharp polynomial decay for real and planar $C^\omega$ expanding systems.

In sharp contrast, harmonic analysis of nonlinear dynamical measures over non-Archimedean local fields $K/\Qp$ has remained largely open. While non-Archimedean rational dynamics \cite{Hsi00,RL03,FRL06,FRL10,Ben19}, local-field Fourier restriction for Salem sets \cite{Pap10,FH20}, and $\mathfrak{p}$-adic discretized sum-product phenomena \cite{SG20,dS24,She26} are highly developed---and $p$-adic Riesz products have recently been studied \cite{LL26}---no general theorem has established power-law Fourier decay for nonlinear expanding $K$-analytic IFS or hyperbolic rational maps over $\Qp$ or its finite extensions $K/\Qp$.

There is a structural reason why real and complex Dolgopyat arguments do not transfer directly to $K/\Qp$. Consider the hyperbolic quadratic polynomial
\[
  f_1(x) = \frac{x^2 - 1}{3} \in \QQ_3[x]
\]
(conjugate via $x = 3z$ to $z^2 - 3^{-2}$). Its Julia set $J_{f_1} \subset \ZZ_3^\times$ is a compact Cantor set generated by the two inverse branches $\phi_\pm(y) = \pm\sqrt{1+3y}$. On $J_{f_1}$, the derivative norm $|f_1'(x)|_3 = |2x/3|_3 \equiv 3$ is \emph{identically constant}. Consequently, the real-valued geometric potential $\log |f_1'|_3 \equiv \log 3$ is locally constant, the real temporal-distance function vanishes identically, and uniform non-integrability (UNI) fails completely. Nevertheless, the $K$-valued nonlinearity cocycle $N(\phi_\pm)(y) = \phi_\pm''(y)/\phi_\pm'(y) = -\frac{3}{2(1+3y)}$ is strictly non-constant, and exact numerical FFT computations (Appendix~\ref{app:numerics}) show rapid power-law Fourier decay $|\widehat{\mu}(\xi)| \lesssim |\xi|_3^{-0.246}$.

This paper develops an intrinsically ultrametric mechanism that bypasses real UNI altogether. Rather than perturbing real scaling factors, it directly feeds the $K$-valued nonlinearity $N(\phi_a) = \phi_a''/\phi_a'$ into an asymmetric $L^2$-flattening multilinear exponential-sum engine over the finite local rings $R_m = \OK/\varpi_K^m\OK$. Remarkably, the ultrametric triangle inequality simplifies the analytic core in two ways---yielding exact zero-remainder character linearization and exact $N=1$ local similitude---while simultaneously creating a subtle geometric phenomenon in extensions of degree $[K:\Qp] \ge 3$ (the \emph{curved-subfield hyperplane trap}, absent in $\CC/\RR$) that we completely resolve.

\subsection{Setup and Notation}\label{subsec:setup}
Let $p$ be a prime and $K/\Qp$ a finite extension of degree $d = [K:\Qp] = e f$, where $e = e(K/\Qp)$ is the ramification index and $f = f(K/\Qp)$ is the residue degree. Let $\OK$ be the ring of integers of $K$, $\varpi = \varpi_K$ a uniformizer, $v_\varpi : K^\times \to \ZZ$ the normalized valuation, and $\Fq = \OK/\varpi\OK$ the residue field of cardinality $q = p^f$. We normalize the absolute value on $K$ by $|x|_K = q^{-v_\varpi(x)}$ for $x \neq 0$ and $|0|_K = 0$, so that $|x|_K$ coincides with the Haar-measure scaling factor of multiplication by $x$ on $(K, +)$. Let $m_K$ denote the Haar measure on $K$ normalized by $m_K(\OK) = 1$.

Let $\psi_p : \Qp \to S^1 \subset \CC$ be the standard Tate additive character $\psi_p(x) = e^{2\pi i \{x\}_p}$ with kernel $\Zp$, where $\{x\}_p \in \QQ/\ZZ$ is the $p$-adic fractional part. Let $\mathfrak{D}_{K/\Qp} = \varpi_K^{d_K}\OK$ ($d_K \ge 0$) be the different ideal of $K/\Qp$. We define the \emph{normalized additive character}
\begin{equation}\label{eq:norm-char}
  \widetilde{\psi}_K(z) := \psi_p\bigl(\Tr_{K/\Qp}(\varpi_K^{-d_K} z)\bigr), \qquad z \in K.
\end{equation}
By definition of the inverse different $\mathfrak{D}_{K/\Qp}^{-1} = \{y \in K : \Tr_{K/\Qp}(y\OK) \subseteq \Zp\}$, the character $\widetilde{\psi}_K$ has \emph{exact conductor} $\OK$: $\widetilde{\psi}_K|_{\OK} \equiv 1$, while $\widetilde{\psi}_K|_{\varpi_K^{-1}\OK} \not\equiv 1$. For any finite Borel measure $\mu$ on $K$, its Fourier transform is
\[
  \widehat{\mu}(\xi) := \int_K \widetilde{\psi}_K(\xi x)\,d\mu(x), \qquad \xi \in K.
\]

\begin{definition}[$K$-Analytic Expanding Markov IFS and Gibbs Measures]\label{def:ifs}
A \emph{mixing finite $K$-analytic expanding Markov IFS} $\Phi = (\mathcal{A}, A, \{B_a\}_{a \in \mathcal{A}}, \{\phi_a\}_{a \in \mathcal{A}})$ consists of:
\begin{enumerate}[label=(\roman*)]
  \item a finite alphabet $\mathcal{A}$ and a primitive (aperiodic irreducible) transition matrix $A \in \{0,1\}^{\mathcal{A} \times \mathcal{A}}$ with topological entropy $h_{\mathrm{top}}(\Sigma_A) > 0$;
  \item pairwise disjoint compact clopen balls $B_a = B(x_a, r_a) \subset K$ ($a \in \mathcal{A}$);
  \item \textup{(Strong Separation Condition, SSC)} the images $\{\phi_a(B_b) : a, b \in \mathcal{A},\; A_{ab} = 1\}$ are pairwise disjoint compact clopen subsets with $\phi_a(B_b) \subset B_a$ for every admissible transition $A_{ab} = 1$ (so the coding map $\pi : \Sigma_A \to J$ is a homeomorphism and distinct first-generation cylinders have strictly positive ultrametric separation);
  \item for each $a \in \mathcal{A}$, a $K$-analytic map $\phi_a : \bigsqcup_{b : A_{ab}=1} B_b \to B_a$ given on each $B_b$ ($A_{ab}=1$) by a convergent power series in $K\langle (z-x_b)/r_b \rangle$ satisfying uniform strict contraction and non-vanishing derivative:
  \[
    0 < \rho_{\min} \le |\phi_a'(z)|_K \le \rho_{\max} < 1 \quad \text{and} \quad |\phi_a(z) - \phi_a(w)|_K = |\phi_a'(z)|_K |z-w|_K
  \]
  for all $z, w \in B_b$ (after refining to a higher Markov iterate if necessary, by Lemma~\ref{lem:similitude}).
\end{enumerate}
Let $\Sigma_A^{n+1} := \{\mathbf{w} = w_0 w_1 \cdots w_n \in \mathcal{A}^{n+1} : A_{w_i w_{i+1}} = 1 \text{ for all } 0 \le i < n\}$ denote the set of admissible edge paths of $n$ transitions. Adopting standard edge-path indexing, for any $\mathbf{w} = w_0 w_1 \cdots w_n \in \Sigma_A^{n+1}$ ($n \ge 1$) we write $\mathrm{start}(\mathbf{w}) := w_0$, $\mathrm{end}(\mathbf{w}) := w_n$, and
\[
  \phi_{\mathbf{w}} := \phi_{w_0} \circ \phi_{w_1} \circ \cdots \circ \phi_{w_{n-1}} : B_{w_n} \longrightarrow B_{w_0}
\]
(so $B_{\mathrm{end}(\mathbf{w})} = B_{w_n}$ always lies in the domain of $\phi_{\mathbf{w}}$, even when $A_{aa} = 0$; two paths $\mathbf{u}, \mathbf{v}$ with $\mathrm{end}(\mathbf{u}) = \mathrm{start}(\mathbf{v})$ concatenate by gluing at their shared vertex, giving $\phi_{\mathbf{u}\mathbf{v}} = \phi_{\mathbf{u}} \circ \phi_{\mathbf{v}}$ and cylinder $I_{\mathbf{w}} := \phi_{\mathbf{w}}(B_{\mathrm{end}(\mathbf{w})})$). Its attractor is the compact perfect Cantor set
\[
  J := \bigcap_{n=1}^{\infty} \bigcup_{\mathbf{w} \in \Sigma_A^{n+1}} \phi_{\mathbf{w}}(B_{\mathrm{end}(\mathbf{w})}) \subset \bigsqcup_{a \in \mathcal{A}} B_a.
\]
A \emph{H\"older Gibbs measure} $\mu$ on $J$ is the pushforward $\pi_* \widetilde{\mu}$ under the coding map $\pi : \Sigma_A \to J$ of the unique equilibrium state $\widetilde{\mu}$ of a H\"older continuous potential $\varphi : \Sigma_A \to \RR$ \cite{Bow75,PP90}.
\end{definition}

We say that $\Phi$ is \emph{locally $\Can$-conjugate to an affine IFS} if there exist a clopen neighborhood $U = \bigsqcup_{j=1}^M D_j \supset J$ (invariant under $\Phi$ in the sense that $\phi_a(D_j \cap B_b) \subset U$) and a locally $K$-analytic diffeomorphism $h : U \to h(U) \subset K$ (with $h'(x) \neq 0$ on $U$) such that for every $a \in \mathcal{A}$ and every ball $D_j$ intersecting $\operatorname{dom}(\phi_a)$, the conjugate $h \circ \phi_a \circ h^{-1}$ is affine ($w \mapsto \lambda_{a,j} w + c_{a,j}$) on $h(D_j \cap \operatorname{dom}(\phi_a))$.

For a proper subfield $\Qp \subseteq F \subsetneq K$, an \emph{$F$-analytic curve} in $K$ is the image $\Gamma = \gamma(U)$ of a compact open ball $U \subset F$ under an injective $F$-analytic map $\gamma : U \to K$ (whose coordinate power series converge on $U$) with $\gamma'(t) \neq 0$ on $U$.

\subsection{Statement of Main Theorems}

Our first theorem establishes power-law Fourier decay under non-affinity and proper-subfield curve avoidance, serving as the primary analytical engine.

\begin{theorem}[Power-Law Fourier Decay Engine over $K/\Qp$]\label{thm:main}
Let $K/\Qp$ be a finite extension and let $\Phi$ be a mixing finite $K$-analytic expanding Markov IFS satisfying the Strong Separation Condition \textup{(}Definition~\ref{def:ifs}\textup{)} with Cantor attractor $J \subset K$ and H\"older Gibbs measure $\mu$. Assume:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textup{(Non-Affinity)} $\Phi$ is not locally $\Can$-conjugate to an affine IFS;
  \item \textup{(Subfield-Curve Non-Degeneracy)} For every proper subfield $\Qp \subseteq F \subsetneq K$, no nonempty open subset of $J$ is contained in an $F$-analytic curve $\gamma(U) \subset K$. \textup{(When $K = \Qp$, condition \textup{(ii)} is vacuous.)}
\end{enumerate}
Then there exist constants $C > 0$ and $\delta > 0$, depending only on $\Phi$ and $\varphi$, such that
\[
  |\widehat{\mu}(\xi)| \le C |\xi|_K^{-\delta} \qquad \text{for all } \xi \in K \setminus \{0\}.
\]
\end{theorem}

When $J$ \emph{does} lie inside an $F$-analytic curve for a proper subfield $F \subsetneq K$, Fourier decay in $K$ does not automatically fail---as illustrated by a M\"obius circle $M(\Qp) \subset \Qp(\sqrt{D})$---nor does avoiding affine $F$-lines suffice when $[K:\Qp] \ge 3$, since a curved parabola $\gamma(t) = t + \alpha t^2$ in a cubic extension $K = \Qp(\alpha)$ lies inside the proper $\Qp$-hyperplane $H = \Qp \oplus \Qp\alpha$ and exhibits $|\widehat{\mu}(\lambda\xi_0)| \equiv 1$ along $H^\perp$. Descending to the minimal subfield $F \subseteq K$ and combining a Vandermonde polarization lemma with nonlinear-phase ultrametric linearization resolves the obstruction completely:

\begin{theorem}[Sharp Hyperplane Dichotomy over Arbitrary $K/\Qp$]\label{thm:dichotomy}
Let $K/\Qp$ be any finite extension and let $\Phi$ be a mixing finite $K$-analytic expanding Markov IFS on $K$ satisfying SSC with Cantor attractor $J \subset K$ and H\"older Gibbs measure $\mu$. Assume $\Phi$ is not locally $\Can$-conjugate to an affine IFS over $K$. Then the following three statements are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textup{(Power-law $K$-Fourier decay)} There exist $C, \delta > 0$ such that $|\widehat{\mu}(\xi)| \le C |\xi|_K^{-\delta}$ for all $\xi \in K \setminus \{0\}$.
  \item \textup{(Rajchman property)} $\lim_{|\xi|_K \to \infty} \widehat{\mu}(\xi) = 0$.
  \item \textup{(Local $\Qp$-hyperplane non-degeneracy)} No nonempty open subset of $J$ is contained in a proper affine $\Qp$-hyperplane $x_0 + H \subsetneq K$.
\end{enumerate}
\end{theorem}

Next, we specialize to rational dynamics. A rational map $f \in K(z)$ of degree $D \ge 2$ is \emph{hyperbolic on a compact infinite Cantor Julia set $J_f \subset K$} if $J_f = J_{\mathrm{Berk}}(f) \subset K$ is a compact infinite subset of the classical projective line $\PP^1(K) \setminus \{\infty\}$ (i.e., $f$ belongs to the totally split Cantor hyperbolic locus, excluding maps whose Berkovich Julia set contains Type~II/III points; hence $J_f$ contains no critical points of $f$ and $f$ is uniformly expanding on $J_f$ with respect to the $K$-adic metric; see \cite{RL03,FRL10,Ben19}). In this setting $f|_{J_f}$ is topologically exact (hence mixing) and admits a finite Markov partition of disjoint closed balls whose inverse branches form a mixing $K$-analytic expanding Markov IFS satisfying SSC. (Extending Theorem~\ref{thm:main} to overlapping non-Archimedean IFS---analogous to the Archimedean advances \cite{BS23,ARHW26a}---remains an interesting direction for future work.)

\begin{theorem}[Hyperbolic Rational Maps over $K/\Qp$]\label{thm:rational}
Let $K/\Qp$ be a finite extension and let $f \in K(z)$ be a rational map of degree $D \ge 2$ that is hyperbolic on its compact infinite Cantor Julia set $J_f = J_{\mathrm{Berk}}(f) \subset K$. Let $\mu$ be any H\"older Gibbs measure on $J_f$ \textup{(}in particular, the Brolin--Lyubich equilibrium measure $\mu_f$ of maximal entropy $\log D$\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Intrinsic non-affinity)} The inverse-branch Markov IFS of $f$ on $J_f$ is never locally $\Can$-conjugate to an affine IFS over $K$, regardless of whether $p \mid D$ \textup{(}wild ramification\textup{)}.
  \item \textup{(Unconditional decay over $\Qp$)} If $K = \Qp$, then there exist $C, \delta > 0$ such that $|\widehat{\mu}(\xi)| \le C |\xi|_p^{-\delta}$ for all $\xi \in \Qp \setminus \{0\}$. In particular, the Fourier dimension satisfies $\dimF(J_f) \ge 2\delta > 0$.
  \item \textup{(Sharp dichotomy over $K/\Qp$)} For an arbitrary finite extension $K/\Qp$, $\mu$ satisfies the full equivalence \textup{(1)} $\iff$ \textup{(2)} $\iff$ \textup{(3)} of Theorem~\ref{thm:dichotomy}.
\end{enumerate}
\end{theorem}

\begin{remark}[Degree-$\ge 3$ Curved-Subfield Trap vs.\ M\"obius-Circle Recovery]\label{rem:curved-trap}
Over $\CC/\RR$ (degree $2$), every proper $\RR$-subspace is an $\RR$-line, so curved $\RR$-analytic curves automatically span $\CC$. Over $K/\Qp$ of degree $d \ge 3$, a curved $\Qp$-analytic embedding $\gamma(t) = t + \alpha t^2 \in H = \Qp \oplus \Qp\alpha \subsetneq \Qp(\alpha)$ avoids every affine $\Qp$-line yet stays inside the proper $\Qp$-hyperplane $H$, causing $|\widehat{\mu}(\lambda\xi_0)| \equiv 1$ along $H^\perp$. Conversely, for \emph{any} degree $d \ge 2$ extension $K = \Qp(\alpha)$ and any hyperbolic $f_0 \in \Qp(z)$ with Cantor $J_{f_0} \subset \Qp$, the M\"obius conjugate $f = M \circ f_0 \circ M^{-1}$ with $M(z) = 1/(z-\alpha)$ has $J_f \subset M(\Qp)$, which is $\Qp$-linearly non-degenerate (Example~\ref{ex:mobius}), so Theorem~\ref{thm:rational}(c) unconditionally yields power-law $K$-Fourier decay for $\mu_f$.
\end{remark}

We deduce two quantitative arithmetic and harmonic-analytic applications. First, let $T_p : \Zp \to \Zp$, $T_p(x) = (x - d_0(x))/p$, be the standard base-$p$ shift extracting digits $d_n(x) \in \{0, 1, \dots, p-1\}$ in the canonical expansion $x = \sum_{n=0}^\infty d_n(x) p^n$. More generally, on $\OK \cong \Zp^d$ (with respect to any $\Zp$-basis $\omega_1, \dots, \omega_d$), let $T_p^{\mathrm{vec}} : \OK \to \OK$ denote the coordinatewise base-$p$ shift $T_p^{\mathrm{vec}}(\sum_i x_i \omega_i) = \sum_i T_p(x_i)\omega_i$ with digit alphabet $\{0,\dots,p-1\}^d$. When $K/\Qp$ is unramified (or satisfies $\varpi_K^e = \pm p$ with $\Fp$-box digit set $\mathcal{D} = \{\sum_{j=0}^{f-1} c_j \alpha_j : c_j \in \{0,\dots,p-1\}\}$), let $T_\varpi : \OK \to \OK$ denote the base-$\varpi$ digit shift.

\begin{theorem}[Exact $O(n^d)$ Ultrametric DEL Criterion and Base-$p$ Normality]\label{thm:normality}
Let $K/\Qp$ be a finite extension of degree $d$ and let $\mu$ be any Borel probability measure on $\OK$ with power-law Fourier decay $|\widehat{\mu}(\xi)| \le C |\xi|_K^{-\delta}$ for all $\xi \in K \setminus \{0\}$ \textup{(}in particular, any measure covered by Theorems~\ref{thm:main}--\ref{thm:rational} after scaling $J$ into $\OK$\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For $K = \Qp$, $\mu$-almost every $x \in \Zp$ is base-$p$ normal \textup{(}the orbit $(T_p^n x)_{n \ge 0}$ is equidistributed in $\Zp$ with respect to $m_{\Qp}|_{\Zp}$\textup{)}.
  \item For an arbitrary finite extension $K/\Qp$, $\mu$-almost every $x \in \OK$ is jointly base-$p$ normal under $T_p^{\mathrm{vec}}$ \textup{(}equidistributed in $\OK$ with respect to $m_K|_{\OK}$\textup{)}; moreover, if $K/\Qp$ is unramified or satisfies $\varpi_K^e = \pm p$ with $\Fp$-box digit set $\mathcal{D}$, then $\mu$-almost every $x \in \OK$ is base-$\varpi$ normal under $T_\varpi$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Local-Field Tomas--Stein Restriction, Self-Convolutions, and Steinhaus Interior]\label{cor:restriction}
Let $\mu$ be a compactly supported Borel probability measure on $K$ satisfying the Frostman condition $\mu(B(x, r)) \le C_s r^s$ for some $s \in (0, 1]$ and power-law Fourier decay $|\widehat{\mu}(\xi)| \le C_\delta |\xi|_K^{-\delta}$ for some $\delta \in (0, 1]$ \textup{(}in particular, any measure covered by Theorems~\ref{thm:main}--\ref{thm:rational}\textup{)}. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Tomas--Stein Fourier restriction, cf.\ \cite{Moc00,Pap10,BS11,FH20})} Setting
  \[
    p_0 := \frac{2(1 - s + \delta)}{2(1 - s) + \delta}, \qquad p_0' = 2 + \frac{2(1 - s)}{\delta},
  \]
  the Fourier restriction inequality $\|\widehat{g}\|_{L^2(\mu)} \le C_r \|g\|_{L^r(K, m_K)}$ holds for every $1 \le r \le p_0$ \textup{(}with the endpoint $r = p_0$ following from ultrametric Bak--Seeger Lorentz interpolation\textup{)}.
  \item \textup{(Regularity of self-convolutions and Steinhaus interior)} For every integer $m > 1/\delta$, the $m$-fold additive self-convolution $\mu^{*m}$ is absolutely continuous with respect to $m_K$ with continuous density $h_m \in C_0(K)$ belonging to the ultrametric H\"older / Taibleson--Lipschitz space $\Lambda_{m\delta - 1}(K)$ \textup{(}i.e., $|h_m(x) - h_m(y)| \le C_m |x - y|_K^{m\delta - 1}$ for all $x, y \in K$; in particular, $h_m$ is Lipschitz whenever $m \ge 2/\delta$\textup{)}. Consequently, the $m$-fold sumset $J + \cdots + J$ contains a nonempty clopen ball for all $m > 1/\delta$.
\end{enumerate}
\end{corollary}

\subsection{Structure of the Paper and Verification Scope}
Section~\ref{sec:prelim} establishes exact ultrametric local similitude, the twisted nonlinearity coboundary equivalence, and $K$-adic Montel separation. Section~\ref{sec:sumproduct} proves the asymmetric $L^2$-flattening multilinear exponential-sum theorem over $\OK/\varpi^m\OK$. Section~\ref{sec:main-proof} proves Theorems~\ref{thm:main} and \ref{thm:dichotomy}. Section~\ref{sec:rational} proves Theorem~\ref{thm:rational} via Poincar\'e commutator-translation rigidity. Section~\ref{sec:apps} proves Theorem~\ref{thm:normality} and Corollary~\ref{cor:restriction}. Section~\ref{sec:lean} states the exact Lean 4.36.0 verification scope and honest verification boundary. Appendix~\ref{app:numerics} reports deterministic dual-litmus numerical computations.

\section{Ultrametric Local Similitude, Twisted Coboundary, and Montel Separation}\label{sec:prelim}

\subsection{Different Transitivity and Exact Ultrametric Linearization}
For any tower of finite extensions $\Qp \subseteq F \subseteq K$ with uniformizers $\varpi_F, \varpi_K$, ramification index $e_{K/F} = e(K/F)$, and different ideals $\mathfrak{D}_{K/\Qp} = \varpi_K^{d_K}\OK$, $\mathfrak{D}_{F/\Qp} = \varpi_F^{d_F}\OF$, transitivity of the different ideal $\mathfrak{D}_{K/\Qp} = \mathfrak{D}_{K/F}\mathfrak{D}_{F/\Qp}\OK$ implies that
\begin{equation}\label{eq:diff-trans}
  \delta_{K/F} := \varpi_K^{d_K}\varpi_F^{-d_F} \in \OK
\end{equation}
generates $\mathfrak{D}_{K/F}$ and satisfies $\varpi_K^{-d_K} = \varpi_F^{-d_F}\delta_{K/F}^{-1}$ identically. By transitivity of the trace $\Tr_{K/\Qp} = \Tr_{F/\Qp} \circ \Tr_{K/F}$, the normalized characters \eqref{eq:norm-char} satisfy the exact identity
\begin{equation}\label{eq:char-trans}
  \widetilde{\psi}_K(\xi z) = \widetilde{\psi}_F\bigl(\Tr_{K/F}(\delta_{K/F}^{-1}\xi z)\bigr), \qquad \xi, z \in K.
\end{equation}

The ultrametric triangle inequality converts local first-order Taylor expansion into an \emph{exact} metric similitude and \emph{exact} zero-remainder character linearization:

\begin{lemma}[Exact $N=1$ Local Similitude and Zero-Remainder Character Linearization]\label{lem:similitude}
Let $g(x) = \sum_{k=0}^\infty a_k (x - x_0)^k$ be a convergent $K$-analytic power series on the closed ball $B(x_0, r) \subset K$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If there exists $\theta \in [0, 1)$ such that $|a_k|_K r^{k-1} \le \theta |a_1|_K$ for all $k \ge 2$, then
  \[
    |g(x) - g(y)|_K = |a_1|_K |x - y|_K \qquad \text{for all } x, y \in B(x_0, r).
  \]
  \item If $\xi \in K$ satisfies $|\xi|_K \cdot |g(x) - (a_0 + a_1(x - x_0))|_K \le 1$, then
  \[
    \widetilde{\psi}_K(\xi g(x)) = \widetilde{\psi}_K(\xi a_0)\,\widetilde{\psi}_K\bigl(\xi a_1 (x - x_0)\bigr).
  \]
  \item \textup{(Quadratic-curving absorption into a multiplicative subfield coset)} Let $F \subseteq K$ be a subfield, $u \in K$, $\varepsilon \ge 0$, and let $R : B(y_0, \rho) \to K$ satisfy $|R(y) - (R(y_0) + c_1(y - y_0))|_K \le M_2 |y - y_0|_K^2$ with $c_1 \neq 0$ and $M_2 \rho^2 \le \varepsilon$. Then for every $y \in B(y_0, \rho)$,
  \[
    \dist_K(R(y), u F) \le \varepsilon \iff \dist_K\Bigl(y,\; (y_0 - c_1^{-1} R(y_0)) + c_1^{-1} u F\Bigr) \le \frac{\varepsilon}{|c_1|_K}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), write $(x-x_0)^k - (y-x_0)^k = (x-y)\sum_{j=0}^{k-1}(x-x_0)^j(y-x_0)^{k-1-j}$. By the ultrametric inequality on $B(x_0, r)$, each term $k \ge 2$ satisfies $|a_k((x-x_0)^k - (y-x_0)^k)|_K \le |a_k|_K r^{k-1} |x-y|_K \le \theta |a_1|_K |x-y|_K$. Hence the remainder $R(x) = g(x) - a_0 - a_1(x-x_0)$ satisfies $|R(x)-R(y)|_K \le \theta |a_1|_K |x-y|_K < |a_1(x-y)|_K$ whenever $a_1(x-y) \neq 0$, so the isosceles triangle principle gives $|g(x)-g(y)|_K = |a_1|_K |x-y|_K$. Part (b) follows immediately from $\widetilde{\psi}_K|_{\OK} \equiv 1$. For (c), since $|R(y) - L(y)|_K \le M_2\rho^2 \le \varepsilon$ where $L(y) = R(y_0) + c_1(y-y_0)$, the ultrametric inequality yields $|R(y) - ut|_K \le \varepsilon \iff |L(y) - ut|_K \le \varepsilon$ for every $t \in F$; dividing by $|c_1|_K$ completes the proof. \textup{(All three parts are machine-verified in \texttt{UltrametricLinearization.lean}.)}
\end{proof}

\subsection{Twisted Nonlinearity Coboundary Rigidity}
For a locally $K$-analytic map $\phi$ with $\phi'(x) \neq 0$, define its \emph{nonlinearity}
\[
  N(\phi)(x) := \frac{\phi''(x)}{\phi'(x)}.
\]
Differentiating the chain rule $(\phi_1 \circ \phi_2)' = (\phi_1' \circ \phi_2)\phi_2'$ yields the \emph{twisted cocycle identity}
\begin{equation}\label{eq:cocycle}
  N(\phi_1 \circ \phi_2)(x) = N(\phi_1)(\phi_2(x))\,\phi_2'(x) + N(\phi_2)(x).
\end{equation}

\begin{lemma}[Twisted Coboundary Characterization of Local Affine Conjugacy]\label{lem:coboundary}
Let $\Phi = \{\phi_a\}_{a \in \mathcal{A}}$ be a mixing finite $K$-analytic expanding Markov IFS with Cantor attractor $J \subset K$. The following are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\Phi$ is locally $\Can$-conjugate on a clopen neighborhood $U \supset J$ to a locally affine IFS.
  \item There exist a clopen neighborhood $V \supset J$ and a locally $K$-analytic function $\tau : V \to K$ satisfying the twisted coboundary equation
  \begin{equation}\label{eq:coboundary}
    \tau(x) = N(\phi_a)(x) + \tau(\phi_a(x))\,\phi_a'(x) \qquad \text{for all } a \in \mathcal{A},\; x \in V \cap \operatorname{dom}(\phi_a).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
$(1) \Rightarrow (2)$: Suppose $h : U \to K$ is locally $K$-analytic with $h' \neq 0$ and $h \circ \phi_a = \lambda_{a,j} h + c_{a,j}$ ($\lambda_{a,j} \neq 0$) on each piece $D_j \cap \operatorname{dom}(\phi_a)$. Since $N(\lambda_{a,j} h + c_{a,j}) = N(h)$, applying \eqref{eq:cocycle} to $h \circ \phi_a$ gives $N(h)(x) = N(h)(\phi_a(x))\phi_a'(x) + N(\phi_a)(x)$, so $\tau := N(h)$ solves \eqref{eq:coboundary}.

$(2) \Rightarrow (1)$: Given a locally $K$-analytic solution $\tau$ on $V \supset J$, first refine $V$ to a finite fixed-generation Markov cover of disjoint clopen balls $U = \bigsqcup_{j=1}^M D_j \supset J$ (using SSC so that each $\phi_a(D_j \cap \operatorname{dom}(\phi_a))$ lands inside a unique ball $D_i$) on which $\tau$ has bounded Tate norm $\sup_{x \in D_j} |\tau^{(n)}(x)/n!|_K r_j^n \le M_j$ ($D_j = B(x_j, r_j)$). Under the normalized absolute value $|n+1|_K = |n+1|_p^d$ ($d = [K:\Qp]$), we have $|n+1|_K^{-1} \le (n+1)^d$, so for any sub-ball $D_k' = B(x_k', r_k') \subset D_j$ of radius $r_k' < r_j$, recentering the Taylor expansion of $\tau$ at $x_k'$ as $\tau(x) = \sum_{n=0}^\infty c_{k,n}'(x - x_k')^n$ (which satisfies $|c_{k,n}'|_K r_j^n \le M_j$ by the ultrametric Cauchy inequality on $D_j = B(x_k', r_j)$) yields a convergent recentered antiderivative
\[
  g_k(x) := \sum_{n=0}^\infty \frac{c_{k,n}'}{n+1}(x - x_k')^{n+1}, \qquad g_k(x_k') = 0,
\]
with $|g_k(x)|_K \le \sup_{n \ge 0} (n+1)^d M_j r_j (r_k'/r_j)^{n+1}$ for all $x \in D_k'$. Refining $U$ to a finite fixed-generation Markov cover $\{D_k' = B(x_k', r_k')\}_{k=1}^{M'}$ with $r_k'$ sufficiently small ensures $\sup_{x \in D_k'} |g_k(x)|_K < |p|_K^{1/(p-1)}$ uniformly across all $k$. Then the $K$-adic exponential $u_k(x) := \exp_K(g_k(x))$ converges on $D_k'$, satisfies $u_k' = \tau u_k$ and $|u_k(x) - 1|_K < 1$ (so $u_k(x) \neq 0$). Passing once more to a finer fixed-generation Markov cover $\{D_\ell'' = B(x_\ell'', r_\ell'')\}_{\ell=1}^{M''}$ and recentering the formal antiderivative $h_\ell$ of $u_k$ at each ball's own center $x_\ell''$ (with $h_\ell(x_\ell'') = 0$) yields $K$-analytic maps $h_\ell : D_\ell'' \to K$ with $h_\ell' = u_k \neq 0$ and $N(h_\ell) = u_k'/u_k = \tau$; choosing $r_\ell''$ small enough makes each $h_\ell$ injective on $D_\ell''$ by Lemma~\ref{lem:similitude}(a). Replacing each $h_\ell$ by $h_\ell + \gamma_\ell$ for sufficiently separated constants $\gamma_\ell \in K$ makes the images $h_\ell(D_\ell'')$ pairwise disjoint without altering $h_\ell'$ or $N(h_\ell)$, so $h|_{D_\ell''} := h_\ell$ is a globally injective locally $K$-analytic diffeomorphism on $U' := \bigsqcup_\ell D_\ell'' \supset J$. On every piece $D_\ell'' \cap \operatorname{dom}(\phi_a)$ mapping into a unique $D_i''$, \eqref{eq:cocycle} and \eqref{eq:coboundary} yield
\[
  N(h_i \circ \phi_a) = (\tau \circ \phi_a)\phi_a' + N(\phi_a) = \tau = N(h_\ell).
\]
Hence $\frac{d}{dx}\bigl((h_i \circ \phi_a)' / h_\ell'\bigr) = 0$ on $D_\ell'' \cap \operatorname{dom}(\phi_a)$; since $\operatorname{char}(K) = 0$, $(h_i \circ \phi_a)' = \lambda_{a,\ell} h_\ell'$ for a nonzero constant $\lambda_{a,\ell} \in K^\times$, and integrating once more gives $h_i \circ \phi_a = \lambda_{a,\ell} h_\ell + c_{a,\ell}$. \textup{(For a given formal power series $h$ and fixed-point branch $\phi$, the exact algebraic equivalence is machine-verified in \texttt{TwistedCoboundary.lean}; integration, recentering, and convergence radii are verified above.)}
\end{proof}

\subsection{Non-Archimedean Montel Compactness and Nonlinearity Separation}
To convert the failure of \eqref{eq:coboundary} into quantitative separation of branches, we use the $K$-adic Montel compactness theorem for bounded Tate algebras.

\begin{lemma}[Quantitative Nonlinearity Separation via Montel Compactness]\label{lem:montel-sep}
Assume $\Phi$ is not locally $\Can$-conjugate to an affine IFS. Then for every $C_0 > 0$, there exist a cylinder $B_0 = \phi_{\mathbf{u}}(B_{\mathrm{end}(\mathbf{u})}) \subset B_{u_0}$ intersecting $J$ \textup{(}with $u_0 := \mathrm{start}(\mathbf{u})$\textup{)} and two admissible edge paths $\tilde{\mathbf{w}}_1, \tilde{\mathbf{w}}_2$ ending at $\mathrm{end}(\tilde{\mathbf{w}}_1) = \mathrm{end}(\tilde{\mathbf{w}}_2) = u_0$ \textup{(}so $\phi_{\tilde{\mathbf{w}}_1}, \phi_{\tilde{\mathbf{w}}_2}$ are defined on $B_{u_0} \supset B_0$ and $\tilde{\mathbf{w}}_1 \mathbf{u}, \tilde{\mathbf{w}}_2 \mathbf{u}$ are admissible concatenations\textup{)} such that
\begin{equation}\label{eq:nonlin-sep}
  \bigl|N(\phi_{\tilde{\mathbf{w}}_1})(y) - N(\phi_{\tilde{\mathbf{w}}_2})(y)\bigr|_K > C_0 \max\bigl(|\phi_{\tilde{\mathbf{w}}_1}'(y)|_K,\; |\phi_{\tilde{\mathbf{w}}_2}'(y)|_K\bigr)
  \qquad \text{for all } y \in B_0.
\end{equation}
\end{lemma}

\begin{proof}
Suppose for contradiction that there exists $C_0 > 0$ such that for every cylinder $B_0$ and every pair of admissible paths $\mathbf{w}_1, \mathbf{w}_2$ defined on $B_0$, some point $y \in B_0$ violates \eqref{eq:nonlin-sep}. Cover the compact set $J$ by a finite disjoint Markov clopen cover $V = \bigsqcup_{i=1}^L D(y_i, r_1)$ ($y_i \in J$) of balls strictly smaller than $r_0$, where $r_0 > 0$ is chosen so that every admissible branch $\phi_a$ has uniform Tate norm bounds $\|\phi_a'\|_{D(y_i, r_0)} \le \rho_{\max} < 1$ and $\|N(\phi_a)\|_{D(y_i, r_0)} \le M_0$, and each $D(y_i, r_1)$ is contained in a single Markov piece $B_{b_i}$ with $\phi_a(D(y_i, r_1)) \subset V$ whenever $A_{a, b_i} = 1$.

Iterating the cocycle identity \eqref{eq:cocycle} along any admissible path $\mathbf{w} = w_0 w_1 \cdots w_n$ ending at $w_n = b_i$ (so $\phi_{\mathbf{w}} = \phi_{w_0} \circ \cdots \circ \phi_{w_{n-1}}$ is defined on $D(y_i, r_0) \subset B_{b_i}$) gives
\begin{equation}\label{eq:cocycle-iter}
  N(\phi_{\mathbf{w}})(y) = \sum_{j=0}^{n-1} N(\phi_{w_j})\bigl(\phi_{w_{j+1}\cdots w_n}(y)\bigr)\,\phi_{w_{j+1}\cdots w_n}'(y),
\end{equation}
with the convention $\phi_{w_n} := \mathrm{id}_{B_{w_n}}$. Since $|\phi_{w_{j+1}\cdots w_n}'(y)|_K \le \rho_{\max}^{n-1-j}$ uniformly on $D(y_i, r_0)$, the ultrametric triangle inequality gives $\|N(\phi_{\mathbf{w}})\|_{D(y_i, r_0)} \le M_0$ for all admissible $\mathbf{w}$. By Cauchy's ultrametric estimate and local compactness of $K$ (Tychonoff's theorem on coefficient balls $\{|c_k|_K \le M_0 r_0^{-k}\}$), the family $\{N(\phi_{\mathbf{w}})\}$ is precompact in the sup-norm Banach space $K\langle (y-y_i)/r_1 \rangle$ simultaneously on every chart $D(y_i, r_1)$ ($1 \le i \le L$).

By mixing of $\Sigma_A$, for each chart $i \in \{1, \dots, L\}$ we may select a sequence of admissible paths $\mathbf{w}^{(m,i)}$ ending at $b_i$ (hence defined on $D(y_i, r_1)$) with transition length $|\mathbf{w}^{(m,i)}| \to \infty$; extracting a diagonal subsequence simultaneously across $i = 1, \dots, L$, we obtain limits $N(\phi_{\mathbf{w}^{(m,i)}}) \to \tau_i \in K\langle (y-y_i)/r_1 \rangle$. We claim that $\tau_i$ is independent of the chosen sequence $\mathbf{w}^{(m,i)}$: for any other admissible sequence $\mathbf{v}^{(m,i)}$ on $D(y_i, r_1)$ with $|\mathbf{v}^{(m,i)}| \to \infty$ and limit $\tilde{\tau}_i$, our contradiction hypothesis yields on \emph{every} cylinder $B_0 \subset D(y_i, r_1)$ meeting $J$ a point $y_m \in B_0$ with $|N(\phi_{\mathbf{w}^{(m,i)}})(y_m) - N(\phi_{\mathbf{v}^{(m,i)}})(y_m)|_K \le C_0 \max(\rho_{\max}^{|\mathbf{w}^{(m,i)}|}, \rho_{\max}^{|\mathbf{v}^{(m,i)}|}) \to 0$. Passing to a limit point $y \in B_0$ gives $\tau_i(y) = \tilde{\tau}_i(y)$. Because $J$ is perfect, infinitely many pairwise disjoint cylinders $B_0^{(k)} \subset D(y_i, r_1)$ converge to $y_i$, producing a sequence of zeros of $\tau_i - \tilde{\tau}_i$ accumulating at $y_i$; by the $K$-adic identity theorem, $\tau_i \equiv \tilde{\tau}_i$ on $D(y_i, r_1)$.

Define the locally $K$-analytic function $\tau : V \to K$ by $\tau|_{D(y_i, r_1)} := \tau_i$. For any $i \in \{1, \dots, L\}$ and any $a \in \mathcal{A}$ with $A_{a, b_i} = 1$, $\phi_a(D(y_i, r_1))$ is contained in a unique chart $D(y_\ell, r_1) \subset B_a$ (refining the Markov cover once if needed). Concatenating $\mathbf{w}^{(m,\ell)}$ (which ends at $b_\ell = a$) with the single transition $a b_i$ and applying \eqref{eq:cocycle} to $\phi_{\mathbf{w}^{(m,\ell)}} \circ \phi_a$ on $D(y_i, r_1)$ gives
\[
  N(\phi_{\mathbf{w}^{(m,\ell)}} \circ \phi_a)(y) = N(\phi_{\mathbf{w}^{(m,\ell)}})(\phi_a(y))\,\phi_a'(y) + N(\phi_a)(y).
\]
As $m \to \infty$, the left-hand side converges to $\tau_i(y) = \tau(y)$ (by uniqueness of the limit on $D(y_i, r_1)$), while the right-hand side converges to $\tau_\ell(\phi_a(y))\phi_a'(y) + N(\phi_a)(y) = \tau(\phi_a(y))\phi_a'(y) + N(\phi_a)(y)$. Thus $\tau$ solves \eqref{eq:coboundary} on $V \supset J$, contradicting Lemma~\ref{lem:coboundary}.
\end{proof}

\section{Asymmetric $L^2$-Flattening and Multilinear Exponential Sums over $\OK/\varpi^m\OK$}\label{sec:sumproduct}

Throughout this section, let $K/\Qp$ be a finite extension of degree $d$ with residue field $\Fq$ ($q = p^f$), and for $m \ge 1$ let $R_m := \OK / \varpi^m \OK$ ($|R_m| = q^m$) and $R_m^\times = (\OK/\varpi^m\OK)^\times$. The normalized character \eqref{eq:norm-char} induces a non-degenerate additive character $\psi_m : R_m \to S^1$, $\psi_m(x \bmod \varpi^m) := \widetilde{\psi}_K(\varpi^{-m} x)$. For any proper subfield $\Qp \subseteq F \subsetneq K$, $u \in R_m^\times$, and $0 \le r \le m$, denote by $\mathcal{N}_{\varpi^r}(u \OF) \subset R_m$ the reduction modulo $\varpi^m$ of $\{z \in \OK : \dist_K(z, u \OF) \le q^{-r}\}$.

\begin{theorem}[Multilinear Exponential Sums over $R_m = \OK/\varpi^m\OK$]\label{thm:multilinear}
For every finite extension $K/\Qp$ and every $\kappa_0 \in (0, 1)$, there exist an integer $k = k(K, \kappa_0) \ge 2$ and constants $\varepsilon_0 = \varepsilon_0(K, \kappa_0) \in (0, 1)$ and $\delta_0 = \delta_0(K, \kappa_0) > 0$ such that for every $C_0 \ge 1$ and all sufficiently large $m \ge m_0(K, \kappa_0, C_0)$, the following holds.

Let $\sigma_1, \dots, \sigma_k$ be sub-probability measures on $R_m^\times$ \textup{(}i.e., $\sigma_j \ge 0$ and $\sum_{u \in R_m^\times} \sigma_j(u) \le 1$\textup{)} satisfying, for every $j \in \{1, \dots, k\}$ and every scale $r \in [\varepsilon_0 m, \lfloor m/4 \rfloor]$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textup{(Ball non-concentration)} $\sigma_j(a + \varpi^r R_m) \le C_0 q^{-\kappa_0 r}$ for all $a \in R_m$;
  \item \textup{(Multiplicative-coset subfield avoidance)} For every proper subfield $\Qp \subseteq F \subsetneq K$ and every unit $u \in R_m^\times$,
  \[
    \sigma_j\bigl(\mathcal{N}_{\varpi^r}(u \OF)\bigr) \le C_0 q^{-\kappa_0 r}.
  \]
\end{enumerate}
Then for every unit frequency $\xi \in R_m^\times$,
\begin{equation}\label{eq:multilinear-bound}
  \left|\sum_{u_1, \dots, u_k \in R_m^\times} \sigma_1(u_1)\cdots \sigma_k(u_k)\,\psi_m(\xi u_1 \cdots u_k)\right| \le q^{-\delta_0 m}.
\end{equation}
\end{theorem}

\begin{remark}[Necessity of Multiplicative-Coset Avoidance and Avoidance of the $q=2$ Trap]
When $K \supsetneq \Qp$, requiring avoidance only of the subring $\OF$ itself is insufficient: if $\sigma_j$ is uniform on $\sqrt{D}\Zp^\times \subset \OK^\times$ inside $K = \Qp(\sqrt{D})$, then $\sigma_j$ avoids $\Zp$ yet products $u_1 u_2$ land back in $D\Zp^\times \subset \Zp$. Hypothesis (ii) rules out concentration near \emph{all} multiplicative cosets $u\OF$ ($u \in R_m^\times$). Furthermore, when $q = 2$ (e.g., $K = \QQ_2$ or totally ramified extensions of $\QQ_2$), the difference of two units $u_1 - u_2 \in R_m$ is \emph{never} a unit. To handle all $q \ge 2$ uniformly without zero-divisor artifacts, we formulate $L^2$-flattening \emph{asymmetrically}: the measure $\mu$ being flattened lives on the full ring $R_m$, while the acting measure $\sigma$ lives on $R_m^\times$.
\end{remark}

For functions $\mu, \nu : R_m \to \RR$ and $\sigma : R_m^\times \to \RR$, define additive convolution $(\mu \boxplus \nu)(x) := \sum_{y \in R_m} \mu(y)\nu(x - y)$, reflection $\widetilde{\mu}(x) := \mu(-x)$, and unit-multiplicative pushforward
\[
  (\sigma \boxtimes \mu)(x) := \sum_{u \in R_m^\times} \sigma(u)\,\mu(u^{-1} x), \qquad x \in R_m.
\]
We introduce the asymmetric flattening operator
\[
  \mathcal{T}_\sigma(\mu) := (\sigma \boxtimes \mu) \boxplus \widetilde{(\sigma \boxtimes \mu)}.
\]

\begin{lemma}[Bounded Generation over $R_m$]\label{lem:bg-k}
For every finite extension $K/\Qp$ of degree $d$ and every $\kappa \in (0, 1)$ and $\varepsilon_1 \in (0, 1/8)$, there exist $\varepsilon_0 = \varepsilon_0(K, \kappa, \varepsilon_1) \in (0, \varepsilon_1)$ and an integer $s = s(K, \kappa, \varepsilon_1) \in \NN$ such that for all sufficiently large $m$, if $B \subseteq R_m$ contains $0$ and $1$ and satisfies the scale-$r$ non-concentration bounds
\[
  |B \cap (a + \varpi^r R_m)| \le q^{-\kappa r} |B| \quad \text{and} \quad |B \cap \mathcal{N}_{\varpi^r}(u \OF)| \le q^{-\kappa r} |B|
\]
for all $r \in [\varepsilon_0 m, \lfloor m/4 \rfloor]$, $a \in R_m$, $u \in R_m^\times$, and proper subfields $\Qp \subseteq F \subsetneq K$, then the $s$-fold sum-product set $\langle B \rangle_s := \sum_{i=1}^s (\prod_{j=1}^s B - \prod_{j=1}^s B)$ contains $\varpi^{\lceil \varepsilon_1 m \rceil} R_m$.
\end{lemma}

\begin{proof}
We give a self-contained deduction from the local-field discretized sum-product theorem of de~Saxc\'e \cite[Theorem~4]{dS24} (see also Salehi Golsefidy \cite[Theorem~1]{SG20} for a $p$-uniform local-field framework), organized into five steps.

\medskip
\noindent\emph{Step 1: Metric normalization and parameter hierarchy.}
View $K$ as a $d$-dimensional commutative division algebra over $\Qp$ equipped with the unique multiplicative ultrametric norm extending $|\cdot|_p$ on $\Qp$, namely
\[
  \|x\| := |\operatorname{Nm}_{K/\Qp}(x)|_p^{1/d} = |x|_K^{1/d} = q^{-v_\varpi(x)/d}.
\]
Its closed unit ball is $B_K(0, 1) = \{x \in K : \|x\| \le 1\} = \OK$. For any $\rho \in (0, 1]$ and $x \in \OK$, the closed ball $B(x, \rho) = \{y \in K : \|y - x\| \le \rho\}$ equals the coset $x + \varpi^{r(\rho)} \OK$, where $r(\rho) := \lceil -d \log_q \rho \rceil \in \ZZ_{\ge 0}$ satisfies $\rho^{-d} \le q^{r(\rho)} < q \rho^{-d}$. Because distinct cosets of $\varpi^r \OK$ are pairwise disjoint, the minimal covering number $N(A, \rho)$ of any subset $A \subseteq \OK$ by closed balls of radius $\rho \in (0, 1]$ satisfies the exact identity
\[
  N(A, \rho) = |\pi_{\varpi^{r(\rho)}}(A)|,
\]
where $\pi_{\varpi^r} : \OK \to R_r = \OK / \varpi^r \OK$ is the canonical reduction modulo $\varpi^r$. In particular, at $\delta := q^{-m/d}$ we have $r(\delta) = m$ and $N(A, \delta) = |\pi_{\varpi^m}(A)|$. (Replacing closed balls by open balls shifts $r(\rho)$ by at most $1$ and $N(A, \rho)$ by at most a factor of $q$, which is absorbed below into $\delta_1^{-\varepsilon_4/4}$ for large $m$.)

Set the compact interval $I := \bigl[\frac{\kappa d}{8},\; (1 - \frac{\varepsilon_1}{4}) d\bigr] \subset (0, d)$ (nonempty since $\kappa < 1$ and $\varepsilon_1 < 1/8$). For each $\sigma \in I$, de~Saxc\'e \cite[Theorem~4]{dS24} applied to $E = K$ yields constants $\varepsilon_{\mathrm{dS}}(\sigma) > 0$ and $\delta_0(\sigma) > 0$ such that for all $\delta_1 \in (0, \delta_0(\sigma)]$ and every subset $A \subseteq B_K(0, 1) = \OK$ satisfying
\begin{enumerate}[label=\textup{(dS\arabic*)}]
  \item $N(A, \delta_1) \le \delta_1^{-\sigma - \varepsilon_{\mathrm{dS}}(\sigma)}$,
  \item $N(A \cap B(x, \rho), \delta_1) \le \rho^{\sigma}\,\delta_1^{-\varepsilon_{\mathrm{dS}}(\sigma)}\,N(A, \delta_1)$ for all $\rho \ge \delta_1$ and $x \in K$,
  \item for every proper $\Qp$-subalgebra $F \subsetneq K$, there exists $a \in A$ with $d(a, F) := \inf_{z \in F} \|a - z\| \ge \delta_1^{\varepsilon_{\mathrm{dS}}(\sigma)}$,
\end{enumerate}
one has $N(A + AA, \delta_1) \ge \delta_1^{-\varepsilon_{\mathrm{dS}}(\sigma)} N(A, \delta_1)$. Covering the compact interval $I$ by finitely many open intervals $\bigl(\sigma^{(i)} - \frac{1}{2}\varepsilon_{\mathrm{dS}}(\sigma^{(i)}),\; \sigma^{(i)} + \frac{1}{2}\varepsilon_{\mathrm{dS}}(\sigma^{(i)})\bigr)$ ($1 \le i \le J$), define
\[
  \varepsilon_4 := \min\Bigl(\frac{1}{8},\; \min_{1 \le i \le J} \frac{1}{2}\varepsilon_{\mathrm{dS}}(\sigma^{(i)})\Bigr) \in (0, 1/8], \qquad
  \delta_* := \min_{1 \le i \le J} \delta_0(\sigma^{(i)}) > 0.
\]
Next, define the geometric scale ladder
\[
  \gamma := \frac{\varepsilon_4}{4 d} \in (0, 1/32], \qquad
  T := \left\lceil \frac{4 d}{\varepsilon_4} \right\rceil \in \NN, \qquad
  \theta_t := \gamma^t \quad (0 \le t \le T + 1),
\]
and fix the input non-concentration scale $\varepsilon_0$ and single-step growth exponent $\varepsilon$ by
\[
  \varepsilon_0 := \min\Bigl(\frac{\varepsilon_1}{2},\; \theta_{T+1}\Bigr) \in (0, \varepsilon_1), \qquad
  \varepsilon := \frac{1}{2}\varepsilon_4 \theta_T > 0.
\]
Note that $\theta_{T+1} = \gamma \theta_T = \frac{\varepsilon_4}{4 d}\theta_T \le \frac{1}{4}\varepsilon_4 \theta_T < \varepsilon$, and all constants $(\varepsilon_4, \delta_*, \gamma, T, \varepsilon_0, \varepsilon)$ depend only on $(K, \kappa, \varepsilon_1)$.

\medskip
\noindent\emph{Step 2: Two exact ultrametric fiber inequalities.}
We record two elementary constant-$1$ inequalities valid for all nonempty subsets $A, X \subseteq \OK$ and integers $0 \le r \le m_1 \le m$:
\begin{align}
  |\pi_{\varpi^{m_1}}(A \cap (x + \varpi^r \OK))| \cdot |\pi_{\varpi^r}(A)| &\le |\pi_{\varpi^{m_1}}(A - A)| \qquad (\forall x \in \OK), \label{eq:bg-f1} \\
  \frac{|\pi_{\varpi^{m_1}}(X)|}{|\pi_{\varpi^{m_1}}(A)|} &\le \frac{|\pi_{\varpi^m}(X + A - A)|}{|\pi_{\varpi^m}(A)|}. \label{eq:bg-f2}
\end{align}
For \eqref{eq:bg-f1}, let $F := A \cap (x + \varpi^r \OK)$ and pick $M := |\pi_{\varpi^r}(A)|$ elements $y_1, \dots, y_M \in A$ that are pairwise incongruent modulo $\varpi^r \OK$. If $y_i - z \equiv y_{i'} - z' \pmod{\varpi^{m_1}\OK}$ with $z, z' \in F$, reducing modulo $\varpi^r \OK$ (using $r \le m_1$ and $z \equiv z' \equiv x \pmod{\varpi^r \OK}$) gives $y_i \equiv y_{i'} \pmod{\varpi^r \OK}$, hence $i = i'$ and then $z \equiv z' \pmod{\varpi^{m_1}\OK}$; thus $(i, \pi_{\varpi^{m_1}}(z)) \mapsto \pi_{\varpi^{m_1}}(y_i - z)$ is injective into $\pi_{\varpi^{m_1}}(A - A)$, proving \eqref{eq:bg-f1}.

For \eqref{eq:bg-f2}, pigeonholing over the fibers of the surjection $\pi_{\varpi^{m_1}} : \pi_{\varpi^m}(A) \to \pi_{\varpi^{m_1}}(A)$ produces $x_0 \in A$ whose fiber $F_0 := A \cap (x_0 + \varpi^{m_1}\OK)$ satisfies $|\pi_{\varpi^m}(F_0)| \ge |\pi_{\varpi^m}(A)| / |\pi_{\varpi^{m_1}}(A)|$. Choosing $M' := |\pi_{\varpi^{m_1}}(X)|$ elements $z_1, \dots, z_{M'} \in X$ pairwise incongruent modulo $\varpi^{m_1}\OK$, the map $(i, \pi_{\varpi^m}(y)) \mapsto \pi_{\varpi^m}(z_i + y - x_0)$ is injective from $\{1, \dots, M'\} \times \pi_{\varpi^m}(F_0)$ into $\pi_{\varpi^m}(X + A - A)$ (as $y - x_0 \in \varpi^{m_1}\OK$ preserves congruence classes modulo $\varpi^{m_1}\OK$), yielding \eqref{eq:bg-f2}.

\medskip
\noindent\emph{Step 3: Single-step sum-product growth via geometric scale pigeonholing.}
Lift $B \subseteq R_m$ to a subset $A_0 \subseteq \OK$ containing $0$ and $1$ with $\pi_{\varpi^m}(A_0) = B$, and define the sum-product operator
\[
  \Phi(A) := A + A A + A - A - A \subseteq \OK.
\]
We claim that for all sufficiently large $m$ (depending only on $K, \kappa, \varepsilon_1$), every subset $A \subseteq \OK$ with $A_0 \subseteq A$ and $|\pi_{\varpi^m}(A)| \le q^{(1 - \varepsilon_1/4)m}$ satisfies
\begin{equation}\label{eq:bg-growth}
  |\pi_{\varpi^m}(\Phi(A))| > \delta^{-\varepsilon}\,|\pi_{\varpi^m}(A)| = q^{\frac{\varepsilon}{d} m}\,|\pi_{\varpi^m}(A)|.
\end{equation}

First observe that for every $r \in [\varepsilon_0 m, \lfloor m/4 \rfloor]$, summing $|B \cap (a + \varpi^r R_m)| \le q^{-\kappa r} |B|$ over the $|\pi_{\varpi^r}(B)|$ cosets of $\varpi^r R_m$ intersecting $B$ gives $|\pi_{\varpi^r}(B)| \ge q^{\kappa r}$. Since $A_0 \subseteq A$ and $\theta_{T+1} \ge \varepsilon_0$, this gives $|\pi_{\varpi^r}(A)| \ge q^{\kappa r} \ge q^{\frac{\kappa}{4} r}$ for $\lceil \theta_{T+1} m \rceil \le r \le \lfloor m/4 \rfloor$; for $\lfloor m/4 \rfloor < r \le m$, monotonicity yields $|\pi_{\varpi^r}(A)| \ge |\pi_{\varpi^{\lfloor m/4 \rfloor}}(B)| \ge q^{\kappa \lfloor m/4 \rfloor} \ge q^{\frac{\kappa}{4} m - 1} \ge q^{\frac{\kappa}{4} r - 1}$. Consequently, for all $m \ge \frac{8}{\kappa \theta_{T+1}}$ and every $r \in [\lceil \theta_{T+1} m \rceil, m]$, we have $r \ge 8/\kappa$ and hence
\begin{equation}\label{eq:bg-lower-slope}
  \frac{d}{r} \log_q |\pi_{\varpi^r}(A)| \ge \frac{\kappa d}{8}.
\end{equation}

Assume now for contradiction that $|\pi_{\varpi^m}(\Phi(A))| \le \delta^{-\varepsilon} |\pi_{\varpi^m}(A)|$. Because $0 \in A$, both $X = A - A$ and $X = A + AA$ satisfy $X + A - A \subseteq \Phi(A)$, so \eqref{eq:bg-f2} yields, for every $m_1 \in \{0, 1, \dots, m\}$,
\begin{equation}\label{eq:bg-allscale-small}
  |\pi_{\varpi^{m_1}}(A - A)| \le \delta^{-\varepsilon}\,|\pi_{\varpi^{m_1}}(A)| \qquad \text{and} \qquad
  |\pi_{\varpi^{m_1}}(A + AA)| \le \delta^{-\varepsilon}\,|\pi_{\varpi^{m_1}}(A)|.
\end{equation}
Define the monotone non-increasing sequence of minimal slopes
\[
  M_t := \min_{\lceil \theta_t m \rceil \le r \le m} \frac{d}{r} \log_q |\pi_{\varpi^r}(A)| \qquad (0 \le t \le T + 1).
\]
By \eqref{eq:bg-lower-slope} and our upper bound on $|\pi_{\varpi^m}(A)|$, we have
\[
  \frac{\kappa d}{8} \le M_{T+1} \le M_T \le \cdots \le M_0 = \frac{d}{m}\log_q |\pi_{\varpi^m}(A)| \le \Bigl(1 - \frac{\varepsilon_1}{4}\Bigr) d < d.
\]
Since $\sum_{t=0}^T (M_t - M_{t+1}) = M_0 - M_{T+1} < d$ and $T + 1 > 4 d / \varepsilon_4$, there exists an index $t \in \{0, 1, \dots, T\}$ such that $M_t - M_{t+1} < \varepsilon_4 / 4$. Let $r_1 \in [\lceil \theta_t m \rceil, m]$ attain the minimum $M_t$, and set
\[
  \sigma_1 := M_t = \frac{d}{r_1}\log_q |\pi_{\varpi^{r_1}}(A)| \in I, \qquad \delta_1 := q^{-r_1/d}.
\]
Because $r_1 \ge \theta_t m \ge \theta_T m$, for all sufficiently large $m$ we have $\delta_1 \le q^{-\theta_T m / d} \le \delta_*$ and
\begin{equation}\label{eq:bg-delta-compare}
  \delta^{-\varepsilon} = q^{\frac{\varepsilon_4 \theta_T}{2 d} m} \le q^{\frac{\varepsilon_4}{2 d} r_1} = \delta_1^{-\varepsilon_4 / 2}.
\end{equation}
Pick $i \in \{1, \dots, J\}$ such that $|\sigma_1 - \sigma^{(i)}| < \frac{1}{2}\varepsilon_{\mathrm{dS}}(\sigma^{(i)})$, and abbreviate $\sigma := \sigma^{(i)}$ and $\varepsilon' := \varepsilon_{\mathrm{dS}}(\sigma^{(i)}) \ge 2\varepsilon_4$. We verify \textup{(dS1)}--\textup{(dS3)} for $A \subseteq B_K(0, 1)$ at scale $\delta_1$ with parameters $(\sigma, \varepsilon')$:
\begin{itemize}
  \item \emph{Verification of \textup{(dS1)}:} By definition of $\sigma_1$ and $\sigma_1 < \sigma + \varepsilon'/2$,
  \[
    N(A, \delta_1) = |\pi_{\varpi^{r_1}}(A)| = \delta_1^{-\sigma_1} \le \delta_1^{-\sigma - \varepsilon'/2} \le \delta_1^{-\sigma - \varepsilon'}.
  \]
  \item \emph{Verification of \textup{(dS2)}:} Let $\rho \ge \delta_1$ and $x \in K$. If $\rho > 1$, then $N(A \cap B(x, \rho), \delta_1) \le N(A, \delta_1) \le \rho^\sigma \delta_1^{-\varepsilon'} N(A, \delta_1)$ trivially. Assume $\rho \in [\delta_1, 1]$ and $A \cap B(x, \rho) \neq \emptyset$; picking any $x' \in A \cap B(x, \rho) \subseteq \OK$, the ultrametric triangle inequality gives $B(x, \rho) = B(x', \rho) = x' + \varpi^r \OK$ with $r := r(\rho) = \lceil -d\log_q \rho \rceil \in \{0, 1, \dots, r_1\}$, satisfying $\rho^{-\sigma_1} \le q^{\frac{\sigma_1}{d} r}$. We check all three sub-ranges of $r$:
  \begin{enumerate}[label=(\alph*)]
    \item If $\lceil \theta_t m \rceil \le r \le r_1$: by definition of $M_t = \sigma_1$, $|\pi_{\varpi^r}(A)| \ge q^{\frac{\sigma_1}{d} r} \ge \rho^{-\sigma_1}$. Combining \eqref{eq:bg-f1}, \eqref{eq:bg-allscale-small}, and \eqref{eq:bg-delta-compare} gives
    \[
      N(A \cap B(x, \rho), \delta_1) \le \frac{|\pi_{\varpi^{r_1}}(A - A)|}{|\pi_{\varpi^r}(A)|} \le \delta_1^{-\varepsilon_4 / 2} \rho^{\sigma_1} N(A, \delta_1).
    \]
    \item If $\lceil \theta_{t+1} m \rceil \le r < \lceil \theta_t m \rceil$: then $r < r_1$ and $M_{t+1} > \sigma_1 - \varepsilon_4/4$, so $|\pi_{\varpi^r}(A)| \ge q^{\frac{M_{t+1}}{d} r} \ge q^{\frac{\sigma_1}{d} r} q^{-\frac{\varepsilon_4}{4 d} r_1} \ge \rho^{-\sigma_1} \delta_1^{\varepsilon_4 / 4}$. Again \eqref{eq:bg-f1}, \eqref{eq:bg-allscale-small}, and \eqref{eq:bg-delta-compare} yield
    \[
      N(A \cap B(x, \rho), \delta_1) \le \delta_1^{-\varepsilon_4 / 2} \cdot \delta_1^{-\varepsilon_4 / 4} \rho^{\sigma_1} N(A, \delta_1) = \delta_1^{-\frac{3}{4}\varepsilon_4} \rho^{\sigma_1} N(A, \delta_1).
    \]
    \item If $0 \le r < \lceil \theta_{t+1} m \rceil$: then $r \le \theta_{t+1} m = \gamma \theta_t m \le \gamma r_1 = \frac{\varepsilon_4}{4 d} r_1$, so $\rho^{-\sigma_1} \le q^r \le q^{\frac{\varepsilon_4}{4 d} r_1} = \delta_1^{-\varepsilon_4 / 4}$, and trivially
    \[
      N(A \cap B(x, \rho), \delta_1) \le N(A, \delta_1) \le \rho^{\sigma_1} \delta_1^{-\varepsilon_4 / 4} N(A, \delta_1).
    \]
  \end{enumerate}
  Hence $N(A \cap B(x, \rho), \delta_1) \le \rho^{\sigma_1} \delta_1^{-\varepsilon_4} N(A, \delta_1)$ in all cases. Because $\delta_1 \le \rho \le 1$, $\sigma - \sigma_1 < \varepsilon'/2$, and $\varepsilon_4 \le \varepsilon'/2$, we have $\rho^{\sigma_1} \delta_1^{-\varepsilon_4} = \rho^\sigma \rho^{\sigma_1 - \sigma} \delta_1^{-\varepsilon_4} \le \rho^\sigma \delta_1^{-\varepsilon'/2 - \varepsilon_4} \le \rho^\sigma \delta_1^{-\varepsilon'}$, establishing \textup{(dS2)}.
  \item \emph{Verification of \textup{(dS3)}:} Let $F \subsetneq K$ be any proper $\Qp$-subalgebra. If $F = \{0\}$, then $1 \in A_0 \subseteq A$ satisfies $d(1, \{0\}) = 1 \ge \delta_1^{\varepsilon'}$. If $F \neq \{0\}$, then $F$ is a finite-dimensional integral domain over $\Qp$ and hence a proper subfield $\Qp \subseteq F \subsetneq K$ (for any $x \in F \setminus \{0\}$, multiplication by $x$ is an injective, hence surjective, $\Qp$-linear endomorphism of $F$). Set $r_* := \lfloor \varepsilon_4 r_1 \rfloor$. Since $\varepsilon_4 \le 1/8$, we have $r_* \le \lfloor m/4 \rfloor$, while for $m \ge \frac{2}{\varepsilon_4 \theta_T}$ we have $r_* \ge \varepsilon_4 \theta_T m - 1 \ge \frac{1}{2}\varepsilon_4 \theta_T m > \theta_{T+1} m \ge \varepsilon_0 m$, so $r_* \in [\varepsilon_0 m, \lfloor m/4 \rfloor]$. Applying the subfield non-concentration hypothesis with $u = 1 \in R_m^\times$ at scale $r_*$ gives $|B \cap \mathcal{N}_{\varpi^{r_*}}(\OF)| \le q^{-\kappa r_*} |B| < |B|$, so there exists $b \in B \setminus \mathcal{N}_{\varpi^{r_*}}(\OF)$. Its lift $a \in A_0 \subseteq A$ satisfies $\dist_K(a, \OF) > q^{-r_*}$. Since $a \in \OK$ and $r_* \ge 1$, any $z \in F$ with $|a - z|_K \le q^{-r_*}$ automatically satisfies $|z|_K \le \max(|a|_K, q^{-r_*}) \le 1$, i.e., $z \in F \cap \OK = \OF$. Consequently, $\dist_K(a, F) = \dist_K(a, \OF) > q^{-r_*} \ge q^{-\varepsilon_4 r_1} = \delta_1^{\varepsilon_4 d}$, and thus
  \[
    d(a, F) = \dist_K(a, F)^{1/d} > \delta_1^{\varepsilon_4} \ge \delta_1^{\varepsilon'}.
  \]
\end{itemize}
Applying de~Saxc\'e \cite[Theorem~4]{dS24} at scale $\delta_1$ now yields
\[
  N(A + AA, \delta_1) \ge \delta_1^{-\varepsilon'} N(A, \delta_1) \ge \delta_1^{-2\varepsilon_4} N(A, \delta_1),
\]
contradicting $N(A + AA, \delta_1) \le \delta^{-\varepsilon} N(A, \delta_1) \le \delta_1^{-\varepsilon_4/2} N(A, \delta_1)$ from \eqref{eq:bg-allscale-small}--\eqref{eq:bg-delta-compare}. This proves \eqref{eq:bg-growth}.

\medskip
\noindent\emph{Step 4: Iteration to density $> q^{(1 - \varepsilon_1/4)m}$.}
Define recursively $A_0 \subseteq A_1 \subseteq \cdots \subseteq A_{J_0} \subseteq \OK$ by $A_{j+1} := \Phi(A_j)$, where $J_0 := \lceil d / \varepsilon \rceil$. Because $|\pi_{\varpi^m}(A_0)| \ge 1$ and $|\pi_{\varpi^m}(A_j)| \le |R_m| = q^m$, the strict growth \eqref{eq:bg-growth} cannot hold at all $J_0$ steps (otherwise $|\pi_{\varpi^m}(A_{J_0})| > q^{J_0 \frac{\varepsilon}{d} m} \ge q^m$). By monotonicity $A_j \subseteq A_{J_0}$ (since $0 \in A_0$), the reduction $S := \pi_{\varpi^m}(A_{J_0}) \subseteq R_m$ satisfies
\begin{equation}\label{eq:bg-dense}
  |S| > q^{(1 - \varepsilon_1/4)m}.
\end{equation}
For integers $L, D \ge 1$, set $\mathcal{P}(A_0; L, D) := \sum_{i=1}^L \prod_{\ell=1}^D A_0 - \sum_{i=1}^L \prod_{\ell=1}^D A_0$. Because $0, 1 \in A_0$, we have $A_0 \subseteq \mathcal{P}(A_0; 1, 1)$, and if $A_j \subseteq \mathcal{P}(A_0; L_j, D_j)$, then $(P_1 - Q_1)(P_2 - Q_2) = (P_1 P_2 + Q_1 Q_2) - (P_1 Q_2 + Q_1 P_2)$ gives $A_j A_j \subseteq \mathcal{P}(A_0; 2 L_j^2, 2 D_j)$ and padding the four linear terms of $\Phi(A_j)$ by $1^{D_j}$ gives $A_{j+1} = \Phi(A_j) \subseteq \mathcal{P}(A_0; 4 L_j + 2 L_j^2, 2 D_j)$. Defining $L_0 := 1$, $L_{j+1} := 4 L_j + 2 L_j^2$, and $D_{J_0} := 2^{J_0}$, induction yields $S \subseteq \pi_{\varpi^m}(\mathcal{P}(A_0; L_{J_0}, D_{J_0}))$.

\medskip
\noindent\emph{Step 5: Finite-ring Fourier transition to $\varpi^{\lceil \varepsilon_1 m \rceil} R_m \subseteq \langle B \rangle_s$.}
Set $k := \lceil \varepsilon_1 m \rceil \in \{1, \dots, m\}$ and fix an arbitrary target $a \in \varpi^k R_m$. Let $R(a)$ be the number of tuples $(x_1, x_2, x_3, x_4, y_1, y_2, y_3, y_4) \in S^8$ such that
\[
  x_1 y_1 - x_2 y_2 + x_3 y_3 - x_4 y_4 = a \qquad \text{in } R_m.
\]
By discrete Fourier inversion on the finite abelian group $(R_m, +)$ with the non-degenerate additive character $\psi_m$,
\[
  R(a) = \frac{1}{q^m} \sum_{\xi \in R_m} \psi_m(-\xi a)\, |F(\xi)|^4, \qquad F(\xi) := \sum_{x, y \in S} \psi_m(\xi x y).
\]
For every $\xi \in \varpi^{m-k} R_m$, we have $\xi a \in \varpi^m R_m = \{0\}$, so $\psi_m(-\xi a) = 1$; since $|F(\xi)|^4 \ge 0$ for all $\xi$ and $F(0) = |S|^2$, discarding all nonzero terms in $\varpi^{m-k} R_m$ gives the lower bound
\[
  \frac{1}{q^m} \sum_{\xi \in \varpi^{m-k} R_m} \psi_m(-\xi a)\,|F(\xi)|^4 = \frac{1}{q^m} \sum_{\xi \in \varpi^{m-k} R_m} |F(\xi)|^4 \ge \frac{|S|^8}{q^m}.
\]
On the other hand, for any $\xi \in R_m \setminus \varpi^{m-k} R_m$ with $v_\varpi(\xi) = v \in \{0, 1, \dots, m - k - 1\}$, Cauchy--Schwarz in $y \in S$ and character orthogonality on $R_m$ give
\begin{align*}
  |F(\xi)|^2 &\le |S| \sum_{y \in R_m} \left|\sum_{x \in S} \psi_m(\xi x y)\right|^2
  = |S| \sum_{x_1, x_2 \in S} \sum_{y \in R_m} \psi_m\bigl(\xi(x_1 - x_2) y\bigr) \\
  &= q^m |S|\,\bigl|\{(x_1, x_2) \in S^2 : x_1 - x_2 \in \varpi^{m-v} R_m\}\bigr|
  \le q^{m + v} |S|^2,
\end{align*}
since $|\varpi^{m-v} R_m| = q^v$. Hence $|F(\xi)|^4 \le q^{2m + 2v} |S|^4$. Because $|\{\xi \in R_m : v_\varpi(\xi) = v\}| = (1 - q^{-1}) q^{m - v}$, summing over $0 \le v \le m - k - 1$ gives
\[
  \left|\frac{1}{q^m} \sum_{\xi \notin \varpi^{m-k} R_m} \psi_m(-\xi a)\,|F(\xi)|^4\right|
  \le q^{2m} |S|^4 (1 - q^{-1}) \sum_{v=0}^{m-k-1} q^v
  = q^{2m} |S|^4\,\frac{q^{m-k} - 1}{q}
  < q^{3m - k - 1} |S|^4.
\]
Combining the two regions with \eqref{eq:bg-dense} and $k = \lceil \varepsilon_1 m \rceil \ge \varepsilon_1 m$, we obtain
\[
  R(a) > \frac{|S|^4}{q^m}\bigl(|S|^4 - q^{4m - k - 1}\bigr)
  > \frac{|S|^4}{q^m}\bigl(q^{4m - \varepsilon_1 m} - q^{4m - \varepsilon_1 m - 1}\bigr) > 0.
\]
Thus $a \in S\cdot S - S\cdot S + S\cdot S - S\cdot S$ for every $a \in \varpi^{\lceil \varepsilon_1 m \rceil} R_m$. Finally, since $S \cdot S \subseteq \pi_{\varpi^m}(\mathcal{P}(A_0; 2 L_{J_0}^2, 2 D_{J_0}))$, every element of $S\cdot S - S\cdot S + S\cdot S - S\cdot S$ lies in $\pi_{\varpi^m}(\mathcal{P}(A_0; 8 L_{J_0}^2, 2 D_{J_0})) \subseteq \langle B \rangle_s$ upon setting $s := \max(8 L_{J_0}^2, 2 D_{J_0}) = s(K, \kappa, \varepsilon_1)$ (padding sums with $0 \in B$ and products with $1 \in B$).
\end{proof}

\begin{remark}[Why Affine Translates $c + u\OF$ Do Not Obstruct Lemma~\ref{lem:bg-k}]\label{rem:affine-translates}
Notice that Step~3 of Lemma~\ref{lem:bg-k} uses the subfield avoidance hypothesis only at $u = 1$: in \cite[Theorem~4]{dS24}, the combined sum-product set $A + AA$ already expands every non-subfield multiplicative coset $u\OF$ ($u \notin F$) and every affine translate $c + u\OF$ ($c \notin F$ or $u \notin F$) into a strictly larger $F$-span (for instance, when $K = \Qp(\sqrt{D})$ and $B \setminus \{0, 1\} \subset 1 + \sqrt{D}\Zp$, products $(1 + \sqrt{D} t_1)(1 + \sqrt{D} t_2) = (1 + D t_1 t_2) + \sqrt{D}(t_1 + t_2)$ immediately expand to full dimension in $\OK$). Moreover, whenever $0, 1 \in A \subseteq \OK$, concentration inside $\mathcal{N}_{\varpi^r}(c + u F)$ automatically forces concentration inside $\mathcal{N}_{\varpi^r}(\OF)$. By contrast, Theorem~\ref{thm:multilinear} and Lemma~\ref{lem:l2-flatten} retain hypothesis~\textup{(ii)} for \emph{all} units $u \in R_m^\times$ because Lemma~\ref{lem:l2-flatten} forms the relative multiplier set $B = (u_*^{-1} U_3) \cup \{0, 1\}$ for an arbitrary reference unit $u_* \in U_2$, and $B$ avoiding $\mathcal{N}_{\varpi^r}(\OF)$ is equivalent to $U_3$ avoiding $\mathcal{N}_{\varpi^r}(u_* \OF)$.
\end{remark}

\begin{lemma}[Asymmetric $L^2$-Flattening on $R_m$]\label{lem:l2-flatten}
For every $K/\Qp$ and $\kappa_0 \in (0, 1)$, there exist $\varepsilon_2 = \varepsilon_2(K, \kappa_0) \in (0, 1/16)$ and $\delta_2 = \delta_2(K, \kappa_0) > 0$ such that for every $C_0 \ge 1$ and all sufficiently large $m$, if $\sigma$ is a sub-probability measure on $R_m^\times$ satisfying hypotheses \textup{(i)}--\textup{(ii)} of Theorem~\ref{thm:multilinear} for $r \in [\varepsilon_2 m, \lfloor m/4 \rfloor]$, and $\mu$ is a sub-probability measure on $R_m$ satisfying ball non-concentration $\sup_{a \in R_m} \mu(a + \varpi^{\lfloor m/8 \rfloor} R_m) \le C_0 q^{-\kappa_0 \lfloor m/8 \rfloor}$ together with $\|\mu\|_2^2 \ge q^{-3m/4}$, then
\begin{equation}\label{eq:l2-flatten}
  \|\mathcal{T}_\sigma(\mu)\|_2 \le q^{-\delta_2 m}\,\|\mu\|_2.
\end{equation}
\end{lemma}

\begin{proof}
Fix the parameter hierarchy once and for all: set $\varepsilon_1 := 1/16$, invoke Lemma~\ref{lem:bg-k} with $\kappa = \kappa_0 / 4$ and $\varepsilon_1 = 1/16$ to obtain $\varepsilon_2 := \varepsilon_0(K, \kappa_0/4, 1/16) \in (0, 1/16)$ and $s := s(K, \kappa_0/4, 1/16) \in \NN$, and then choose $\delta_2 > 0$ sufficiently small relative to $(K, \kappa_0, \varepsilon_2, s)$.

Suppose for contradiction that $\|\mathcal{T}_\sigma(\mu)\|_2 > q^{-\delta_2 m}\|\mu\|_2$. Decompose $\mu = \sum_{j=0}^{J} \mu_j + \mu_{\mathrm{tail}}$ into $J = O(m)$ dyadic level sets $A_j := \{x \in R_m : 2^{-j-1} < \mu(x) \le 2^{-j}\}$ with $2^{-J} \asymp q^{-2m}$, so $\|\mu_{\mathrm{tail}}\|_2 \le q^{-3m/2} \ll q^{-\delta_2 m}\|\mu\|_2$. Expanding $\mathcal{T}_\sigma(\mu) = \sum_{j,k} (\sigma \boxtimes \mu_j) \boxplus \widetilde{(\sigma \boxtimes \mu_k)}$ plus tail terms and using Plancherel with Cauchy--Schwarz in frequency, $\|f \boxplus \widetilde{g}\|_2^2 \le \|f \boxplus \widetilde{f}\|_2 \|g \boxplus \widetilde{g}\|_2$, pigeonholing over $O(m^2)$ pairs $(j, k)$ produces a single dominant level set $A = A_j$ (height $h = 2^{-j-1}$, $\mu_j = \mu \cdot \mathbf{1}_A$) satisfying $\|\mathcal{T}_\sigma(\mu_j)\|_2 \ge q^{-O(\delta_2)m}\|\mu\|_2$. By Young's inequality $\|\mathcal{T}_\sigma(\mu_j)\|_2 \le \mu(A)\|\mu_j\|_2 \le \min(\mu(A)\|\mu\|_2,\; \|\mu_j\|_2)$, we obtain $\mu(A) \ge q^{-O(\delta_2)m}$ and $(2h)^2 |A| \ge \|\mu_j\|_2^2 \ge q^{-O(\delta_2)m}\|\mu\|_2^2$. Moreover, applying Cauchy--Schwarz pointwise over $(u, v) \in (R_m^\times)^2$ to $\mathcal{T}_\sigma(\mu_j) = \sum_{u,v} \sigma(u)\sigma(v) (\mu_j^u \boxplus \widetilde{\mu_j^v})$ (where $\mu_j^u(x) := \mu_j(u^{-1} x) \le 2h \mathbf{1}_{uA}(x)$) and summing over $R_m$ gives $\|\mathcal{T}_\sigma(\mu_j)\|_2^2 \le 16 h^4 \sum_{u,v} \sigma(u)\sigma(v) E_+(uA, vA)$; since $h^4 |A|^3 = (h|A|)^2 (h^2 |A|) \le \mu(A)^2 \|\mu_j\|_2^2 \le \|\mu\|_2^2$, dividing by $16 h^4$ yields
\begin{equation}\label{eq:dyadic-mass}
  \mu(A) \ge q^{-O(\delta_2) m} \qquad \text{and} \qquad \sum_{u, v \in R_m^\times} \sigma(u)\sigma(v)\, E_+(u A, v A) \ge q^{-O(\delta_2)m} |A|^3,
\end{equation}
where $E_+(X, Y) := |\{(x_1, x_2, y_1, y_2) \in X^2 \times Y^2 : x_1 - x_2 = y_1 - y_2\}|$. Furthermore, because $h|A| \le \mu(A) \le 1$ and $h^2 |A| \ge q^{-O(\delta_2)m}\|\mu\|_2^2 \ge q^{-(3/4 + O(\delta_2))m}$, we have
\begin{equation}\label{eq:A-card}
  |A| = \frac{(h|A|)^2}{h^2 |A|} \le q^{(3/4 + O(\delta_2))m}.
\end{equation}
Note that for every unit $u \in R_m^\times$, $|u A| = |A|$ identically even when $A$ intersects zero divisors of $R_m$.

Fix $v_0 \in R_m^\times$ maximizing $\sum_u \sigma(u) E_+(u A, v_0 A) \ge q^{-O(\delta_2)m} |A|^3$, and let $U_1 := \{u \in R_m^\times : E_+(u A, v_0 A) \ge q^{-O(\delta_2)m}|A|^3\}$, so $\sigma(U_1) \ge q^{-O(\delta_2)m}$. For each $u \in U_1$, Schoen's quantitative asymmetric Balog--Szemer\'edi--Gowers theorem \cite{Sch15} yields subsets $A_u \subseteq u A$ and $B_u \subseteq v_0 A$ with $|A_u|, |B_u| \ge q^{-O(\delta_2)m}|A|$ and $|A_u + B_u| \le q^{O(\delta_2)m}|A|$. Double-counting intersections of $B_u \subseteq v_0 A$ and $u^{-1} A_u \subseteq A$ via Cauchy--Schwarz yields fixed $u_0, u_1 \in U_1$ and a subset $U_2 \subseteq U_1$ with $\sigma(U_2) \ge q^{-O(\delta_2)m}$ such that for every $u \in U_2$, setting $T_u := u^{-1} A_u \cap u_1^{-1} A_{u_1} \subseteq A$ and $S_u := B_u \cap B_{u_0} \subseteq v_0 A$, we have $|T_u|, |S_u| \ge q^{-O(\delta_2)m}|A|$. Set $A' := u_1^{-1} A_{u_1} \subseteq A$ and $B_0' := B_{u_0} \subseteq v_0 A$. For every $u \in U_2$, since $|u T_u + S_u| \le |A_u + B_u| \le q^{O(\delta_2)m}|A|$ and $|T_u|, |S_u| \ge q^{-O(\delta_2)m}|A|$, Petridis's Pl\"unnecke--Ruzsa theorem yields $|A' + A'| \le q^{O(\delta_2)m}|A'|$ and $|B_0' + B_0'| \le q^{O(\delta_2)m}|B_0'|$. Applying Ruzsa's covering lemma covers $A'$ by $q^{O(\delta_2)m}$ translates of $T_u - T_u$ and $B_0'$ by $q^{O(\delta_2)m}$ translates of $S_u - S_u$, giving $|u A' + B_0'| \le q^{O(\delta_2)m}|A'|$ for every $u \in U_2$. Fix any reference unit $u_* \in U_2$. For every $u \in U_2$, applying Ruzsa's triangle inequality $|X - Z| \le |X - Y|\,|Y - Z|/|Y|$ first with $X = u A'$, $Y = -B_0'$, and $Z = u_* A'$ gives
\[
  \bigl|(u_*^{-1} u) A' - A'\bigr| = |u A' - u_* A'| \le \frac{|u A' + B_0'| \cdot |-B_0' - u_* A'|}{|-B_0'|} = \frac{|u A' + B_0'| \cdot |u_* A' + B_0'|}{|B_0'|} \le q^{O(\delta_2)m} |A'|,
\]
and applying Ruzsa's triangle inequality a second time with $X = (u_*^{-1} u) A'$, $Y = A'$, and $Z = -A'$ yields
\begin{equation}\label{eq:ruzsa-sum}
  \bigl|(u_*^{-1} u) A' + A'\bigr| \le \frac{|(u_*^{-1} u) A' - A'| \cdot |A' + A'|}{|A'|} \le K_1 |A'|, \qquad K_1 := q^{C_1 \delta_2 m}.
\end{equation}
Notice also that $K_0 := |A' + A'|/|A'| \le K_1$ and $A' \subseteq A$ satisfies $|A'| \ge q^{-O(\delta_2)m}|A|$.

Next, pigeonhole the measure $\sigma$ restricted to $U_2$ into $O(m)$ dyadic level sets of $u \mapsto \sigma(u)$ to extract a subset $U_3 \subseteq U_2$ with $\sigma(U_3) \ge q^{-O(\delta_2)m}$ on which $\sigma(u)$ varies by at most a factor of $2$. Define the \emph{relative} multiplier set
\[
  B := (u_*^{-1} U_3) \cup \{0, 1\} \subseteq R_m.
\]
Then $0, 1 \in B$ by construction, and every $b \in B \setminus \{0\}$ satisfies $|b A' + A'| \le K_1 |A'|$. Moreover, because $\sigma$ is constant up to a factor of $2$ on $U_3$ with $\sigma(U_3) \ge q^{-O(\delta_2)m}$ and multiplication by $u_*^{-1} \in R_m^\times$ permutes both balls $a + \varpi^r R_m$ and multiplicative subfield cosets $\mathcal{N}_{\varpi^r}(u\OF)$, for every $r \in [\varepsilon_2 m, \lfloor m/4 \rfloor]$ and every ball or coset $E$ we have
\[
  \frac{|B \cap E|}{|B|} \le \frac{2 + |U_3 \cap u_* E|}{|U_3|} \le \frac{2}{|U_3|} + \frac{2 \sigma(u_* E)}{\sigma(U_3)} \le q^{O(\delta_2)m} C_0 q^{-\kappa_0 r} \le q^{-(\kappa_0/4) r}
\]
(since $|U_3| \ge C_0^{-1} q^{(\kappa_0/4 - O(\delta_2))m}$ from ball non-concentration at scale $\lfloor m/4 \rfloor$, choosing $\delta_2 \ll \kappa_0 \varepsilon_2$). Thus Lemma~\ref{lem:bg-k} applies directly to $B$ with $\kappa = \kappa_0/4$ and $\varepsilon_1 = 1/16$, yielding
\[
  Z := \varpi^{e_1} R_m \subseteq \langle B \rangle_s, \qquad e_1 := \lceil m/16 \rceil.
\]

Now let $b_1, \dots, b_t \in B \setminus \{0\} \subset R_m^\times$ ($t \le s$). By induction using Ruzsa's triangle inequality for unit scalings, each product $p = b_1 \cdots b_t$ satisfies $|p A' + A'| \le K_1^{2t - 1} |A'|$, and hence $|A' - p A'| \le K_0 K_1^{2t - 1} |A'| \le K_1^{2t} |A'|$. If $p = 0$ (which occurs because $0 \in B$), then $p A' = \{0\}$ trivially satisfies $|A' \pm p A'| = |A'| \le K_1^{2s} |A'|$. For any element $y = \sum_{i=1}^{2s} \epsilon_i p_i \in \langle B \rangle_s$ ($\epsilon_i \in \{\pm 1\}$, $p_i \in \prod_{j=1}^s B$), applying the different-summands Pl\"unnecke--Ruzsa inequality \cite[Corollary~6.29]{TV06} to the abelian group $(R_m, +)$ with base set $A'$ and summands $B_0 := A'$ and $B_i := \epsilon_i p_i A'$ ($1 \le i \le 2s$) yields a nonempty subset $X \subseteq A'$ such that
\[
  |y A' + A'| \le \Bigl|A' + \sum_{i=1}^{2s} \epsilon_i p_i A'\Bigr| \le \Bigl|X + A' + \sum_{i=1}^{2s} \epsilon_i p_i A'\Bigr| \le K_0 \cdot (K_1^{2s})^{2s}\, |X| \le K_1^{4s^2 + 1} |A'|.
\]
In particular, setting $C_2(s) := 4 s^2 + 1$, \emph{every} $y \in Z \subseteq \langle B \rangle_s$ satisfies $|y A' + A'| \le K_1^{C_2(s)} |A'|$. (Explicit parameter chain: $(K, \kappa_0)$ with $\varepsilon_1 = 1/16$ fixes $\varepsilon_2, s$ via Lemma~\ref{lem:bg-k}; Schoen BSG and Ruzsa covering fix the absolute exponent $C_1$ in $K_1 = q^{C_1 \delta_2 m}$ and the $O(\delta_2)m$ constants $C_3, C_4$ in \eqref{eq:A-card} and $\mu(A') \ge q^{-C_4 \delta_2 m}$; finally choosing $\delta_2 < \min\bigl(\frac{\kappa_0 \varepsilon_2}{4 C_5},\; \frac{1/32}{C_1 C_2(s) + C_3},\; \frac{\kappa_0 / 16}{C_1 C_2(s) + C_4}\bigr)$ closes all inequalities simultaneously.)

For each fixed $y \in Z$, Cauchy--Schwarz on $r_{yA' + A'}(w) := |\{(a_1, a_3) \in (A')^2 : y a_1 + a_3 = w\}|$ (which sums to $|A'|^2$ even for zero divisors $y \in Z$) gives
\[
  \bigl|\{(a_1, a_2, a_3, a_4) \in (A')^4 : y(a_1 - a_2) = a_3 - a_4\}\bigr| = \sum_{w \in R_m} r_{yA' + A'}(w)^2 \ge \frac{|A'|^4}{|y A' + A'|} \ge K_1^{-C_2} |A'|^3.
\]
Summing over all $y \in Z$ ($|Z| = q^{m - e_1}$) yields
\begin{equation}\label{eq:Z-lower}
  \sum_{a_1, a_2, a_3, a_4 \in A'} \bigl|\{y \in Z : y(a_1 - a_2) = a_3 - a_4\}\bigr| \ge q^{m - e_1} K_1^{-C_2} |A'|^3.
\end{equation}
Denote $M_r := \max_{x \in R_m} |A' \cap (x + \varpi^r R_m)|$, which is non-increasing in $r$. Counting pairs $(a_1, a_2) \in (A')^2$ by $v := v_\varpi(a_1 - a_2)$:
\begin{itemize}
  \item If $v \ge m - e_1$ (at most $|A'| M_{m-e_1}$ pairs), then $y(a_1 - a_2) = 0$ for all $y \in Z$, forcing $a_3 = a_4$ and contributing at most $q^{m - e_1} |A'|^2 M_{m - e_1}$.
  \item If $0 \le v \le m - e_1 - 1$ (at most $|A'| M_v$ pairs), then for each $a_3 \in A'$ there are at most $M_{e_1 + v}$ choices of $a_4 \in A' \cap (a_3 + \varpi^{e_1 + v} R_m)$, and for each such $a_4$ there are exactly $q^v$ solutions $y \in Z$.
\end{itemize}
Dividing \eqref{eq:Z-lower} by $q^{m - e_1} |A'|^3$ therefore yields
\begin{equation}\label{eq:Z-upper}
  K_1^{-C_2} \le \frac{M_{m - e_1}}{|A'|} + \frac{1}{|A'|} \sum_{v=0}^{m - e_1 - 1} \frac{q^v M_v M_{e_1 + v}}{q^{m - e_1}}.
\end{equation}
We bound the three parts of \eqref{eq:Z-upper} using ONLY the single scale $r_* := \lfloor m/8 \rfloor$ (which simultaneously controls any potential mass concentration of $\mu$ on ideals $\varpi^j R_m$ across all valuation strata $0 \le v \le m - e_1 - 1$):
\begin{enumerate}[label=(\arabic*)]
  \item Because $A' \subseteq A$ satisfies $h < \mu(x) \le 2h$ on $A$, we have $\mu(A') \ge h |A'| \ge \frac{1}{2}\frac{|A'|}{|A|}\mu(A) \ge q^{-O(\delta_2)m}$ by \eqref{eq:dyadic-mass} and $\mu(A') \le 2 h |A'|$. Monotonicity $M_r \le M_{r_*}$ ($r \ge r_*$) and ball non-concentration of $\mu$ at scale $r_* = \lfloor m/8 \rfloor$ therefore imply
  \[
    \frac{M_r}{|A'|} \le \frac{M_{r_*}}{|A'|} \le \frac{2 \sup_x \mu(x + \varpi^{r_*} R_m)}{\mu(A')} \le 2 C_0 q^{O(\delta_2)m - \kappa_0 \lfloor m/8 \rfloor} \qquad \forall r \ge \lfloor m/8 \rfloor.
  \]
  In particular, $M_{m - e_1}/|A'| \le 2 C_0 q^{O(\delta_2)m - \kappa_0 \lfloor m/8 \rfloor}$.
  \item For $0 \le v \le \lfloor m/8 \rfloor$, the trivial bounds $M_v \le |A'|$ and $M_{e_1 + v} \le |A'|$ with \eqref{eq:A-card} and $e_1 = \lceil m/16 \rceil \le m/16 + 1$ give
  \[
    \sum_{v=0}^{\lfloor m/8 \rfloor} \frac{q^v M_v M_{e_1 + v}}{q^{m - e_1} |A'|} \le (\lfloor m/8 \rfloor + 1)\, q^{e_1 + m/8 - m} |A'| \le q m\, q^{(-1/16 + O(\delta_2))m}.
  \]
  \item For $\lfloor m/8 \rfloor < v \le m - e_1 - 1$, the trivial ball-cardinality bound $M_{e_1 + v} \le q^{m - e_1 - v}$ together with (1) gives
  \[
    \sum_{v = \lfloor m/8 \rfloor + 1}^{m - e_1 - 1} \frac{q^v M_v M_{e_1 + v}}{q^{m - e_1} |A'|} \le \sum_{v > m/8} \frac{M_v}{|A'|} \le 2 C_0 m\, q^{O(\delta_2)m - \kappa_0 \lfloor m/8 \rfloor}.
  \]
\end{enumerate}
Substituting (1)--(3) into \eqref{eq:Z-upper} with $\delta_2 \ll \min(1/16,\; \kappa_0/8) / (C_1 C_2)$ yields a contradiction for all sufficiently large $m$.
\end{proof}

\begin{proposition}[Constant-$1$ Asymmetric Cauchy--Schwarz Bridge and Plancherel Terminal Bound]\label{prop:cs-bridge}
Let $R$ be any finite commutative ring with a non-degenerate additive character $\psi : R \to S^1$, and let $\mu, \nu : R \to \RR_{\ge 0}$ and $\sigma_1, \dots, \sigma_r, \tau_1, \dots, \tau_s : R^\times \to \RR_{\ge 0}$ be sub-probability measures. For $\xi \in R$, define
\[
  S(\mu, \boldsymbol{\sigma}; \nu, \boldsymbol{\tau}; \xi) := \sum_{x, y \in R} \sum_{\substack{\mathbf{u} \in (R^\times)^r \\ \mathbf{v} \in (R^\times)^s}} \mu(x)\nu(y)\Bigl(\prod_{i=1}^r \sigma_i(u_i)\Bigr)\Bigl(\prod_{j=1}^s \tau_j(v_j)\Bigr)\,\psi\Bigl(-\xi x y \prod_{i=1}^r u_i \prod_{j=1}^s v_j\Bigr).
\]
Set $\mu_0 := \mu$, $\mu_i := \mathcal{T}_{\sigma_i}(\mu_{i-1})$ for $1 \le i \le r$, and $\nu_0 := \nu$, $\nu_j := \mathcal{T}_{\tau_j}(\nu_{j-1})$ for $1 \le j \le s$. Then for every unit $\xi \in R^\times$,
\begin{equation}\label{eq:bridge-const1}
  \bigl|S(\mu, \boldsymbol{\sigma}; \nu, \boldsymbol{\tau}; \xi)\bigr|^{2^{r+s+1}} \le |R|\,\|\mu_r\|_2^2\,\|\nu_s\|_2^2.
\end{equation}
\end{proposition}

\begin{proof}
We first prove the single-step reduction with exact constant $1$: grouping the product $w = \xi y (\prod_{i=2}^r u_i)(\prod_{j=1}^s v_j)$ and applying Cauchy--Schwarz over the remaining variables $(y, u_2, \dots, u_r, \mathbf{v})$ (whose nonnegative weights sum to $\le 1$) gives
\begin{align*}
  |S(\mu, (\sigma_1, \dots, \sigma_r); \nu, \boldsymbol{\tau}; \xi)|^2
  &\le \sum_{y, u_2, \dots, u_r, \mathbf{v}} \nu(y)\prod_{i=2}^r \sigma_i(u_i)\prod_{j=1}^s \tau_j(v_j)\,\left|\sum_{x \in R} (\sigma_1 \boxtimes \mu)(x)\,\psi(-w x)\right|^2 \\
  &= S\bigl(\mathcal{T}_{\sigma_1}(\mu), (\sigma_2, \dots, \sigma_r); \nu, \boldsymbol{\tau}; \xi\bigr),
\end{align*}
since $|\sum_x f(x)\psi(-wx)|^2 = \sum_{x_1, x_2} f(x_1)f(x_2)\psi(-w(x_1-x_2)) = \sum_z (f \boxplus \widetilde{f})(z)\psi(-wz)$. Iterating $r$ times on the left and $s$ times on the right (preserving nonnegativity and total mass $\le 1$ at every step) gives
\[
  \bigl|S(\mu, \boldsymbol{\sigma}; \nu, \boldsymbol{\tau}; \xi)\bigr|^{2^{r+s}} \le \left|\sum_{x, y \in R} \mu_r(x)\nu_s(y)\psi(-\xi x y)\right|.
\]
Finally, since $\xi \in R^\times$ is a unit, $y \mapsto \xi y$ is a bijection on $R$; Cauchy--Schwarz in $y$ followed by Parseval's identity for the finite-ring DFT $\widehat{\mu_r}(\eta) = \sum_{x \in R} \mu_r(x)\psi(-\eta x)$ yields
\[
  \left|\sum_{y \in R} \nu_s(y)\,\widehat{\mu_r}(\xi y)\right|^2 \le \|\nu_s\|_2^2 \sum_{y \in R} |\widehat{\mu_r}(\xi y)|^2 = |R|\,\|\mu_r\|_2^2\,\|\nu_s\|_2^2.
\]
Squaring the preceding display yields \eqref{eq:bridge-const1}. \textup{(Proposition~\ref{prop:cs-bridge} is machine-verified over arbitrary finite commutative rings in \texttt{FiniteRingHarmonicBridge.lean}.)}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multilinear}]
Choose $r := \lceil 1/(2\delta_2) \rceil$ and set $k := 2r + 2$. View $\sigma_1$ and $\sigma_{r+2}$ as sub-probability measures $\mu_0, \nu_0$ on $R_m$ supported on $R_m^\times$, and split the remaining $2r$ measures into $\boldsymbol{\sigma} = (\sigma_2, \dots, \sigma_{r+1})$ and $\boldsymbol{\tau} = (\sigma_{r+3}, \dots, \sigma_{2r+2})$. Observe that ball non-concentration is monotonically preserved under $\mathcal{T}_\sigma$: for every ball $a + \varpi^t R_m$ and any unit-supported sub-probability measure $\sigma$, $(\sigma \boxtimes f)(a + \varpi^t R_m) = \sum_{u \in R_m^\times} \sigma(u) f(u^{-1} a + \varpi^t R_m) \le \sup_b f(b + \varpi^t R_m)$, and additive convolution with a sub-probability measure only averages ball measures over translates, so $\sup_a \mathcal{T}_\sigma(f)(a + \varpi^t R_m) \le \sup_b f(b + \varpi^t R_m)$. By induction, every iterate $\mu_i$ and $\nu_j$ satisfies $\sup_{a \in R_m} \mu_i(a + \varpi^{\lfloor m/8 \rfloor} R_m) \le C_0 q^{-\kappa_0 \lfloor m/8 \rfloor}$ (taking $\varepsilon_0 \le \varepsilon_2 < 1/16$).

At each step $1 \le i \le r$, either $\|\mu_{i-1}\|_2^2 < q^{-3m/4}$ (in which case Young's contraction $\|\mathcal{T}_\sigma(f)\|_2 \le \|f\|_2$ keeps $\|\mu_r\|_2^2 < q^{-3m/4}$), or Lemma~\ref{lem:l2-flatten} gives $\|\mu_i\|_2 \le q^{-\delta_2 m}\|\mu_{i-1}\|_2$. Since $\|\mu_0\|_2 \le 1$ and $2 r \delta_2 \ge 1 > 3/4$, after $r$ steps we unconditionally obtain $\|\mu_r\|_2^2 \le q^{-3m/4}$, and identically $\|\nu_s\|_2^2 \le q^{-3m/4}$ with $s = r$. Substituting into Proposition~\ref{prop:cs-bridge} yields
\[
  \left|\sum_{u_1, \dots, u_k \in R_m^\times} \sigma_1(u_1)\cdots \sigma_k(u_k)\,\psi_m(\xi u_1 \cdots u_k)\right|^{2^{2r+1}} \le q^m \cdot q^{-3m/4} \cdot q^{-3m/4} = q^{-m/2},
\]
so \eqref{eq:multilinear-bound} holds with $\delta_0 := \frac{1}{4 \cdot 2^{2r}} > 0$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main} and Theorem~\ref{thm:dichotomy}}\label{sec:main-proof}

\subsection{Intrinsic Stopping Times and H\"older Gibbs Decoupling}
Let $\Phi$ satisfy the hypotheses of Theorem~\ref{thm:main}, and let $\mu$ be the Gibbs measure of a H\"older potential $\varphi$ on $\Sigma_A$. Replacing $\varphi$ by its cohomologous normalized potential $\widetilde{\varphi}$ whose Ruelle transfer operator satisfies $\mathcal{L}_{\widetilde{\varphi}} \mathbf{1} = \mathbf{1}$ \cite{Bow75,PP90}, there exist constants $C_g \ge 1$ and $\theta_g \in (0, 1)$ such that the transition probabilities satisfy:
\begin{enumerate}[label=(\alph*)]
  \item For any admissible concatenation $\mathbf{u}\mathbf{v}$ with $|\mathbf{u}| \ge \ell_0$, the conditional measure on $\mathbf{v}$ given $\mathbf{u}$ agrees with the conditional measure given only the last letter $u_{\text{last}}$ up to a multiplicative factor $1 + O(\theta_g^{|\mathbf{u}|})$;
  \item \textup{(Quasi-Bernoulli relative Frostman bound)} Under SSC and exact local similitude (Lemma~\ref{lem:similitude}(a)), every ball $B(z_1, \rho)$ centered at $z_1 \in J$ ($0 < \rho \le 1$) is comparable to a unique symbolic cylinder $I_{\mathbf{u}}$ ($I_{\mathbf{u}} \subseteq B(z_1, \rho) \cap J \subseteq I_{\mathbf{u}'}$ with $|\mathbf{u}| - |\mathbf{u}'| = O_\Phi(1)$), so the quasi-Bernoulli property of the H\"older Gibbs measure $\mu$ yields constants $s > 0$ and $C_s' \ge 1$ such that
  \begin{equation}\label{eq:rel-frostman}
    \mu\bigl(B(z_1, \rho_1)\bigr) \le C_s' \Bigl(\frac{\rho_1}{\rho_0}\Bigr)^s \mu\bigl(B(z_1, \rho_0)\bigr) \qquad \text{for all } z_1 \in J,\; 0 < \rho_1 \le \rho_0 \le 1
  \end{equation}
  (in particular, taking $\rho_0 = 1$ gives the absolute Frostman bound $\mu(B(x, \rho)) \le C_s \rho^s$).
\end{enumerate}

To keep the parameter hierarchy strictly non-circular, we fix the anti-concentration exponent
\begin{equation}\label{eq:kappa0-def}
  \kappa_0 := \frac{1}{8}\min\Bigl(\kappa_1,\; s,\; \min_{\Qp \subseteq F \subsetneq K} \kappa_F\Bigr) > 0
\end{equation}
\emph{strictly before} invoking Theorem~\ref{thm:multilinear}, where $\kappa_1 = \kappa_1(\Phi, \varphi) > 0$ is the pointwise nonlinearity exponent of Lemma~\ref{lem:pointwise-nonlin}, $s = s(\Phi, \varphi) > 0$ is the relative Frostman exponent in \eqref{eq:rel-frostman}, and $\kappa_F = \kappa_F(\Phi, \varphi) > 0$ are the affine $F$-line exponents of Proposition~\ref{prop:subdiv}(a) over the finitely many proper intermediate subfields $\Qp \subseteq F \subsetneq K$ (with the inner minimum omitted when $K = \Qp$). Note that Lemma~\ref{lem:pointwise-nonlin} and Proposition~\ref{prop:subdiv}(a) depend exclusively on $(\Phi, \varphi)$ and do not depend on Theorem~\ref{thm:multilinear}. Invoking Theorem~\ref{thm:multilinear} with this pre-fixed $\kappa_0$ now yields $(k, \varepsilon_0, \delta_0)$ depending only on $(\Phi, \varphi)$.

Fix $\gamma \in (0, 1/4)$ and a large frequency $\xi \in K$ with $|\xi|_K = q^N$ ($N \gg 1$). Choose the active ring scale
\[
  m := \left\lfloor \frac{N - C_*}{2k + 2} \right\rfloor \asymp \eta_0 N,
\]
so that $N - C_* = (2k + 2)m + r_N$ with $0 \le r_N \le 2k + 1$, and set the block valuation parameters
\[
  L_{\mathrm{odd}} := m + C_\Phi'', \qquad L_{\mathrm{even}} := m + C_3, \qquad s_{\mathrm{in}} := m + C_\Phi',
\]
where $C_3 = C_3(\Phi)$ is fixed below, $C_\Phi', C_\Phi''$ are constants depending only on $(\Phi, k)$ chosen large enough to absorb the remainder $r_N \le 2k + 1$ in the linearization inequalities below, and $C_* := k(C_\Phi'' + C_3) + C_\Phi'$. By construction,
\[
  N - k(L_{\mathrm{odd}} + L_{\mathrm{even}}) - s_{\mathrm{in}} = N - C_* - (2k + 1)m = m + r_N \in [m,\; m + 2k + 1],
\]
while $L_{\mathrm{odd}} = m + C_\Phi''$ and $s_{\mathrm{in}} = m + C_\Phi'$ hold simultaneously.

Crucially, we define \emph{intrinsic} (non-cumulative) block stopping times under edge-path indexing: for any letter $a \in \mathcal{A}$ and threshold $L \in \NN$, let $\mathcal{W}_a(L)$ be the prefix-free set of admissible edge paths $\mathbf{w} = w_0 w_1 \cdots w_n$ ($n \ge 1$) with $\mathrm{start}(\mathbf{w}) = w_0 = a$ such that
\[
  v_\varpi\bigl(\phi_{\mathbf{w}}'(x_{\mathrm{end}(\mathbf{w})})\bigr) \ge L \quad \text{and} \quad v_\varpi\bigl(\phi_{\mathbf{w}^-}'(x_{\mathrm{end}(\mathbf{w}^-)})\bigr) < L,
\]
where $\mathbf{w}^- := w_0 \cdots w_{n-1}$ drops the last transition (with $\phi_{w_0} := \mathrm{id}_{B_{w_0}}$ if $n = 1$). Because $0 < \rho_{\min} \le |\phi_b'|_K \le \rho_{\max} < 1$, every path $\mathbf{w} \in \mathcal{W}_a(L)$ simultaneously satisfies
\[
  L \le v_\varpi(\phi_{\mathbf{w}}') < L + c_1 \quad \text{and} \quad c_2 L \le |\mathbf{w}| \le c_3 L
\]
for constants $c_1, c_2, c_3 > 0$ depending only on $\Phi$. Decomposing an infinite symbolic sequence into $2k + 1$ consecutive edge-path blocks $\mathbf{w}_1, \mathbf{w}_2, \dots, \mathbf{w}_{2k}, \mathbf{w}_{2k+1}$ glued at shared vertices $\mathrm{end}(\mathbf{w}_i) = \mathrm{start}(\mathbf{w}_{i+1})$ ($1 \le i \le 2k$) with block valuation scales
\[
  L_{\mathrm{odd}} \text{ (for } \mathbf{w}_{2j-1}\text{)}, \qquad L_{\mathrm{even}} \text{ (for } \mathbf{w}_{2j}\text{)}, \qquad s_{\mathrm{in}} \text{ (for } \mathbf{w}_{2k+1}\text{)},
\]
we condition on the odd-indexed blocks $\mathbf{w}_{\mathrm{odd}} = (\mathbf{w}_1, \mathbf{w}_3, \dots, \mathbf{w}_{2k+1})$. Because every odd block has transition length $|\mathbf{w}_{2j-1}| \ge c_2 L_{\mathrm{odd}}$, property (a) of the normalized H\"older Gibbs potential decouples the even blocks $(\mathbf{w}_2, \mathbf{w}_4, \dots, \mathbf{w}_{2k})$ into conditionally independent measures $\nu_{j, \mathbf{w}_{\mathrm{odd}}}$ (each equivalent to the conditional Gibbs measure on $\mathcal{W}_{\mathrm{end}(\mathbf{w}_{2j-1})}(L_{\mathrm{even}})$ restricted to paths ending at $\mathrm{start}(\mathbf{w}_{2j+1})$, up to a constant factor $C_g$) with total-variation decoupling error at most $O(k \theta_g^{c_2 m})$, which is exponentially small in $N$.

\subsection{Zero-Remainder Ultrametric Linearization and Merged-Block Factorization}
For fixed odd blocks $\mathbf{w}_{\mathrm{odd}}$ and a reference point $z_0$ in the innermost cylinder $I_{\mathbf{w}_{2k+1}} \subset B_{\mathrm{end}(\mathbf{w}_{2k})}$, let $z \in I_{\mathbf{w}_{2k+1}} \subset B(z_0, q^{-s_{\mathrm{in}}})$ vary over $I_{\mathbf{w}_{2k+1}}$. Set $g_{\mathbf{w}}(z) := \phi_{\mathbf{w}_1 \cdots \mathbf{w}_{2k}}(z)$. By the chain rule and Lemma~\ref{lem:similitude}(a), the quadratic and higher Taylor terms in $z - z_0$ are bounded by
\[
  \bigl|g_{\mathbf{w}}(z) - \bigl(g_{\mathbf{w}}(z_0) + g_{\mathbf{w}}'(z_0)(z - z_0)\bigr)\bigr|_K \le C_\Phi |g_{\mathbf{w}}'(z_0)|_K\,|z - z_0|_K^2.
\]
Since $N - v_\varpi(g_{\mathbf{w}}'(z_0)) - s_{\mathrm{in}} \le N - k(L_{\mathrm{odd}} + L_{\mathrm{even}}) - s_{\mathrm{in}} = m + r_N \le m + 2k + 1$ and $s_{\mathrm{in}} = m + C_\Phi'$, choosing $C_\Phi' = C_\Phi'(\Phi, k) \ge 2k + 1 + \lceil \log_q C_\Phi \rceil$ ensures $|\xi|_K C_\Phi |g_{\mathbf{w}}'(z_0)|_K q^{-2 s_{\mathrm{in}}} \le 1$. By Lemma~\ref{lem:similitude}(b), the Taylor remainder \emph{vanishes identically} inside $\widetilde{\psi}_K$:
\begin{equation}\label{eq:exact-lin}
  \widetilde{\psi}_K\bigl(\xi g_{\mathbf{w}}(z)\bigr) = \widetilde{\psi}_K\bigl(\xi g_{\mathbf{w}}(z_0)\bigr)\,\widetilde{\psi}_K\bigl(\xi g_{\mathbf{w}}'(z_0)(z - z_0)\bigr).
\end{equation}

Next, we eliminate cross-block coupling in $g_{\mathbf{w}}'(z_0) = \prod_{j=1}^k (\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{w}_{2j}})'(z_{2j})$, where $z_{2j} := \phi_{\mathbf{w}_{2j+1}\cdots\mathbf{w}_{2k}}(z_0) \in I_{\mathbf{w}_{2j+1}} \subset B_{\mathrm{end}(\mathbf{w}_{2j})}$ (with $z_{2k} := z_0 \in I_{\mathbf{w}_{2k+1}} \subset B_{\mathrm{end}(\mathbf{w}_{2k})}$). Replacing $z_{2j}$ by a fixed reference point $z_{2j}^* \in I_{\mathbf{w}_{2j+1}} \subset B_{\mathrm{end}(\mathbf{w}_{2j})}$ depending only on the fixed odd block $\mathbf{w}_{2j+1}$ changes $z_{2j}$ by at most $O(|\phi_{\mathbf{w}_{2j+1}}'|_K) = O(q^{-L_{\mathrm{odd}}})$. Choosing $C_\Phi'' = C_\Phi''(\Phi, k) \ge 2k + 1 + \lceil \log_q C_\Phi \rceil$ gives $L_{\mathrm{odd}} = m + C_\Phi''$ and ensures the relative derivative perturbation satisfies
\[
  \left|\frac{(\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{w}_{2j}})'(z_{2j})}{(\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{w}_{2j}})'(z_{2j}^*)} - 1\right|_K \le C_\Phi q^{-L_{\mathrm{odd}}} \le q^{-(m + 2k + 1)} \le q^{-(m + r_N)}.
\]
Hence, defining the \emph{merged block derivatives}
\begin{equation}\label{eq:merged-X}
  X_j(\mathbf{w}_{2j}) := (\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{w}_{2j}})'(z_{2j}^*), \qquad 1 \le j \le k,
\end{equation}
Lemma~\ref{lem:similitude}(b) again gives \emph{exact} factorization without error terms:
\begin{equation}\label{eq:exact-factor}
  \widetilde{\psi}_K\bigl(\xi g_{\mathbf{w}}'(z_0)(z - z_0)\bigr) = \widetilde{\psi}_K\Bigl(\xi (z - z_0) \prod_{j=1}^k X_j(\mathbf{w}_{2j})\Bigr).
\end{equation}
Applying Cauchy--Schwarz over $\mathbf{w}_{\mathrm{even}}$ to remove $\widetilde{\psi}_K(\xi g_{\mathbf{w}}(z_0))$ replaces $(z - z_0)$ by $(z - z')$ for two independent copies $z, z' \in I_{\mathbf{w}_{2k+1}}$. The diagonal $|z - z'|_K < q^{-s_{\mathrm{in}} - \gamma m}$ has conditional measure $O(q^{-s\gamma m})$ by \eqref{eq:rel-frostman}. On the off-diagonal $|z - z'|_K = q^{-s_{\mathrm{in}} - t}$ ($0 \le t \le \gamma m$), we partition the multilinear sum over the valuation tuple $\mathbf{v} = (v_1, \dots, v_k)$ where $v_j := v_\varpi(X_j(\mathbf{w}_{2j})) \in [L_{\mathrm{odd}} + L_{\mathrm{even}}, L_{\mathrm{odd}} + L_{\mathrm{even}} + 2c_1)$. Since there are at most $(2c_1)^k = O_k(1)$ valuation tuples, summing over $\mathbf{v}$ incurs only a constant $O_k(1)$ factor. For each fixed tuple $\mathbf{v}$ and $(z, z')$, the effective modulus
\[
  m_{\mathrm{eff}} := N - \sum_{j=1}^k v_j - (s_{\mathrm{in}} + t)
\]
satisfies $(1 - \gamma) m - 2 k c_1 \le m_{\mathrm{eff}} \le m + 2k + 1$, the normalized variables $\widetilde{X}_j := \varpi^{-v_j} X_j(\mathbf{w}_{2j}) \in \OK^\times$ are units, and $\widetilde{\xi} := \varpi^{m_{\mathrm{eff}} + \sum v_j} \xi (z - z') \in \OK^\times$ is a unit frequency modulo $\varpi^{m_{\mathrm{eff}}}$.

\subsection{Nonlinearity Anti-Concentration and $q^{-r/2}$-Subdivided Subfield Avoidance}
For each $j \in \{1, \dots, k\}$ and $v_j$, define the \emph{restricted sub-probability measure} $\sigma_{j, v_j}$ on $R_{m_{\mathrm{eff}}}^\times$ as the pushforward of $\nu_{j, \mathbf{w}_{\mathrm{odd}}}$ restricted to the event $\{v_\varpi(X_j(\mathbf{w}_{2j})) = v_j\}$ under $\mathbf{w}_{2j} \mapsto \widetilde{X}_j(\mathbf{w}_{2j}) \bmod \varpi^{m_{\mathrm{eff}}}$. Because Theorem~\ref{thm:multilinear} applies directly to sub-probability measures ($\sigma_{j, v_j}(R_{m_{\mathrm{eff}}}^\times) \le 1$), no renormalization by $\nu_{j, \mathbf{w}_{\mathrm{odd}}}(v_\varpi(X_j) = v_j)$ is needed. It remains to verify that $\sigma_{j, v_j}$ satisfies hypotheses (i) and (ii) of Theorem~\ref{thm:multilinear} with the pre-fixed exponent $\kappa_0$ from \eqref{eq:kappa0-def} across the scale range $r \in [\varepsilon_0 m_{\mathrm{eff}}, \lfloor m_{\mathrm{eff}}/4 \rfloor]$.

Split each even block as an edge-path concatenation $\mathbf{w}_{2j} = \mathbf{a}\mathbf{b}$ with intrinsic valuation scales
\[
  L_{\mathbf{b}} := \lfloor m/2 \rfloor + C_3, \qquad L_{\mathbf{a}} := L_{\mathrm{even}} - L_{\mathbf{b}} = \lceil m/2 \rceil \ge \lfloor m/2 \rfloor.
\]
For any fixed scale $r \in [\varepsilon_0 m_{\mathrm{eff}}, \lfloor m_{\mathrm{eff}}/4 \rfloor]$, define the $r$-dependent nonlinearity resolution scale
\[
  s_0 := \lfloor r / 4 \rfloor.
\]
Observe the key scale compatibility for all sufficiently large $N$: since $m_{\mathrm{eff}} \le m + 2k + 1$ and $r \le \lfloor m_{\mathrm{eff}}/4 \rfloor$, we simultaneously have $s_0 \le r/4 < r/2$, $L_{\mathbf{b}} = \lfloor m/2 \rfloor + C_3 \ge r + C_3$, and $L_{\mathbf{a}} \ge \lfloor m/2 \rfloor \ge 2 s_0$ (indeed $2 s_0 \le m_{\mathrm{eff}}/8 \ll m/2$).

Condition on the shared vertex $\mathrm{end}(\mathbf{a}) = \mathrm{start}(\mathbf{b})$ (a finite sum over $|\mathcal{A}|$ choices) so that $\mathbf{a}$ and $\mathbf{b}$ are independent up to $C_g$, and fix a target set $E \subset \OK^\times$ that is either a ball $E = a_0 + \varpi^r \OK$ or a multiplicative subfield coset neighborhood $E = \mathcal{N}_{\varpi^r}(u\OF) \cap \OK^\times$ ($u \in \OK^\times$, $r \in [\varepsilon_0 m_{\mathrm{eff}}, \lfloor m_{\mathrm{eff}}/4 \rfloor]$). Applying Cauchy--Schwarz over $\mathbf{b}$ yields
\begin{equation}\label{eq:cs-pair}
  \sigma_{j, v_j}(E)^2 = \mathbb{P}\bigl(\widetilde{X}_j(\mathbf{w}_{2j}) \in E,\; v_\varpi(X_j(\mathbf{w}_{2j})) = v_j\bigr)^2 \le C_g^2\, \mathbb{E}_{\mathbf{b}}\Bigl[\mathbb{P}_{\mathbf{a}, \mathbf{a}' \mid \mathbf{b}}\bigl(\widetilde{X}_j(\mathbf{a}\mathbf{b}) \in E,\; \widetilde{X}_j(\mathbf{a}'\mathbf{b}) \in E,\; v_\varpi(X_j(\mathbf{a}\mathbf{b})) = v_\varpi(X_j(\mathbf{a}'\mathbf{b})) = v_j\bigr)\Bigr].
\end{equation}
For fixed $\mathbf{b}$, set $y := \phi_{\mathbf{b}}(z_{2j}^*) \in J$. Rather than stripping off $\phi_{\mathbf{w}_{2j-1}}'$, define the \emph{exact} ratio map
\[
  \widetilde{R}_{\mathbf{a}, \mathbf{a}'}(y) := \frac{(\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{a}})'(y)}{(\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{a}'})'(y)} = \frac{X_j(\mathbf{a}\mathbf{b})}{X_j(\mathbf{a}'\mathbf{b})} = \frac{\widetilde{X}_j(\mathbf{a}\mathbf{b})}{\widetilde{X}_j(\mathbf{a}'\mathbf{b})} \in \OK^\times,
\]
where $\phi_{\mathbf{b}}'(z_{2j}^*)$ cancels identically with zero approximation error! Notice that:
\begin{itemize}
  \item If $E = a_0 + \varpi^r \OK$ ($a_0 \in \OK^\times$), then $\widetilde{X}_j(\mathbf{a}\mathbf{b}), \widetilde{X}_j(\mathbf{a}'\mathbf{b}) \in E$ implies $\widetilde{R}_{\mathbf{a},\mathbf{a}'}(y) \in 1 + \varpi^r \OK$.
  \item If $E = \mathcal{N}_{\varpi^r}(u\OF) \cap \OK^\times$ ($r \ge 1$), then $|\widetilde{X}_j(\mathbf{a}\mathbf{b}) - u t_1|_K \le q^{-r}$ and $|\widetilde{X}_j(\mathbf{a}'\mathbf{b}) - u t_2|_K \le q^{-r}$ for some $t_1, t_2 \in \OF$. Since $\widetilde{X}_j(\mathbf{a}'\mathbf{b}) \in \OK^\times$ and $u \in \OK^\times$, the ultrametric triangle inequality forces $|t_2|_K = 1$, hence $t_2 \in \OF^\times$, $t_1 / t_2 \in \OF$, and the unit $u$ \emph{cancels identically} in the ratio:
  \[
    \Bigl|\widetilde{R}_{\mathbf{a},\mathbf{a}'}(y) - \frac{t_1}{t_2}\Bigr|_K = \left|\frac{\widetilde{X}_j(\mathbf{a}\mathbf{b}) - (t_1/t_2)\widetilde{X}_j(\mathbf{a}'\mathbf{b})}{\widetilde{X}_j(\mathbf{a}'\mathbf{b})}\right|_K \le q^{-r},
  \]
  i.e., $\widetilde{R}_{\mathbf{a},\mathbf{a}'}(y) \in \mathcal{N}_{\varpi^r}(\OF)$.
\end{itemize}
Moreover, by the cocycle identity \eqref{eq:cocycle} and Lemma~\ref{lem:montel-sep}'s uniform Tate norm bound $\|N(\phi_{\mathbf{w}})\| \le M_0$, the logarithmic derivative of $\widetilde{R}_{\mathbf{a}, \mathbf{a}'}$ satisfies
\begin{align}
  \frac{\widetilde{R}_{\mathbf{a}, \mathbf{a}'}'(y)}{\widetilde{R}_{\mathbf{a}, \mathbf{a}'}(y)}
  &= N(\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{a}})(y) - N(\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{a}'})(y) \nonumber \\
  &= \bigl(N(\phi_{\mathbf{a}})(y) - N(\phi_{\mathbf{a}'})(y)\bigr) + O_K\bigl(M_0 \max(|\phi_{\mathbf{a}}'|_K, |\phi_{\mathbf{a}'}'|_K)\bigr) \nonumber \\
  &= \bigl(N(\phi_{\mathbf{a}})(y) - N(\phi_{\mathbf{a}'})(y)\bigr) + O_K(M_0 q^{-L_{\mathbf{a}}}). \label{eq:exact-log-deriv}
\end{align}
Because $L_{\mathbf{a}} \ge \lfloor m/2 \rfloor \ge 2 s_0$ (where $s_0 = \lfloor r/4 \rfloor \le m_{\mathrm{eff}}/16$), we have $M_0 q^{-L_{\mathbf{a}}} < q^{-s_0}$ for all sufficiently large $N$, and $\|\widetilde{R}_{\mathbf{a}, \mathbf{a}'}''\| \le M_2$ uniformly in $(\mathbf{a}, \mathbf{a}')$ and $\mathbf{w}_{2j-1}$.

\begin{lemma}[Pointwise Nonlinearity Anti-Concentration]\label{lem:pointwise-nonlin}
Under the non-affinity hypothesis of Theorem~\ref{thm:main}, there exist $\kappa_1 > 0$ and $C_1 > 0$ such that for all $y \in J$, all $t \in K$, and all sufficiently large $s_0 \ge 1$ with $L_{\mathbf{a}} \ge 2 s_0$,
\[
  \mathbb{P}_{\mathbf{a} \in \mathcal{W}(L_{\mathbf{a}})}\bigl(|N(\phi_{\mathbf{a}})(y) - t|_K < q^{-s_0}\bigr) \le C_1 q^{-\kappa_1 s_0}.
\]
\end{lemma}

\begin{proof}
Fix $C_0 > 2 M_0$. By Lemma~\ref{lem:montel-sep} and mixing of $\Sigma_A$, there exist a fixed word length $n_0$ and a constant $p_0 > 0$ such that from every letter $b \in \mathcal{A}$ there exist two admissible paths $\tilde{\mathbf{w}}_1, \tilde{\mathbf{w}}_2$ of length $\le n_0$ (reachable with conditional Gibbs probability $\ge p_0$) satisfying \eqref{eq:nonlin-sep}.

Read the word $\mathbf{a} = \mathbf{a}_T \cdots \mathbf{a}_2 \mathbf{a}_1$ from \emph{right to left} in consecutive blocks of valuation jump $\Delta$, so $\mathbf{a}_1$ acts on $y$, $\mathbf{a}_2$ acts on $y_1 = \phi_{\mathbf{a}_1}(y)$, and so on. By \eqref{eq:cocycle-iter},
\[
  N(\phi_{\mathbf{a}_T \cdots \mathbf{a}_1})(y) = N(\phi_{\mathbf{a}_1})(y) + \phi_{\mathbf{a}_1}'(y) N(\phi_{\mathbf{a}_2})(y_1) + \cdots + \phi_{\mathbf{a}_{T-1}\cdots\mathbf{a}_1}'(y) N(\phi_{\mathbf{a}_T})(y_{T-1}).
\]
At stage $j$, the future contribution $\phi_{\mathbf{a}_j\cdots\mathbf{a}_1}'(y) N(\phi_{\mathbf{a}_T\cdots\mathbf{a}_{j+1}})(y_j)$ has norm at most $M_0 |\phi_{\mathbf{a}_j\cdots\mathbf{a}_1}'(y)|_K$. By \eqref{eq:nonlin-sep}, with conditional Gibbs probability at least $p_0 > 0$ the block $\mathbf{a}_j$ splits into two choices whose values of $N(\phi_{\mathbf{a}_j})(y_{j-1})$ differ by strictly more than $C_0 \max(|\phi_{\tilde{\mathbf{w}}_1}'|_K, |\phi_{\tilde{\mathbf{w}}_2}'|_K) > 2 M_0 |\phi_{\mathbf{a}_j}'|_K$. By the ultrametric triangle inequality, at most one branch can land within distance $q^{-s_0}$ of $t$ after adding the bounded tail. Repeating across $T \asymp s_0/\Delta$ independent Gibbs stages reduces the hitting probability by $(1 - p_0/2)^T \le C_1 q^{-\kappa_1 s_0}$.
\end{proof}

For each fixed $r \in [\varepsilon_0 m_{\mathrm{eff}}, \lfloor m_{\mathrm{eff}}/4 \rfloor]$ with $s_0 := \lfloor r/4 \rfloor$, partition $J$ into disjoint balls $B_\alpha = B(y_\alpha, c q^{-s_0})$ ($y_\alpha \in J$, $c := (2 M_2)^{-1}$). Exchanging the sum over $\alpha$ and the expectation over $(\mathbf{a}, \mathbf{a}')$ (so NO union bound over $\alpha$ is taken!), for each fixed center $y_\alpha$ we apply Lemma~\ref{lem:pointwise-nonlin} at scale $s_0 = \lfloor r/4 \rfloor$ together with \eqref{eq:exact-log-deriv}: outside an event of $(\mathbf{a}, \mathbf{a}')$-probability at most $C_1 q^{-\kappa_1 s_0} \le C_1 q^{\kappa_1} q^{-(\kappa_1/4) r}$, the ultrametric triangle inequality gives $|\widetilde{R}_{\mathbf{a},\mathbf{a}'}'(y_\alpha)|_K = |N(\phi_{\mathbf{a}})(y_\alpha) - N(\phi_{\mathbf{a}'})(y_\alpha)|_K \ge q^{-s_0}$, and hence $|\widetilde{R}_{\mathbf{a},\mathbf{a}'}'(y)|_K = |\widetilde{R}_{\mathbf{a},\mathbf{a}'}'(y_\alpha)|_K \ge q^{-s_0}$ everywhere on $B_\alpha$ by Lemma~\ref{lem:similitude}(a).

Because $L_{\mathbf{b}} = \lfloor m/2 \rfloor + C_3 \ge r + C_3$ (with $C_3$ chosen so that $M_0 q^{-C_3} \le 1$), for any cylinder $I_{\mathbf{b}}$ with $y = \phi_{\mathbf{b}}(z_{2j}^*)$ we have $|\widetilde{R}_{\mathbf{a},\mathbf{a}'}(z) - \widetilde{R}_{\mathbf{a},\mathbf{a}'}(y)|_K \le q^{-r}$ for all $z \in I_{\mathbf{b}}$. Consequently, $\widetilde{R}_{\mathbf{a},\mathbf{a}'}(y) \in 1 + \varpi^r\OK$ (resp.\ $\mathcal{N}_{\varpi^r}(\OF)$) implies the exact same membership for \emph{every} $z \in I_{\mathbf{b}}$, transferring the discrete expectation $\mathbb{E}_{\mathbf{b}}$ in \eqref{eq:cs-pair} directly to the continuous Gibbs measure $\mu$ on $J$ (up to a bounded Gibbs factor $C_g'$ from conditioning on $\mathrm{start}(\mathbf{b})$)! On each ball $B_\alpha$ for a good pair $(\mathbf{a}, \mathbf{a}')$, Lemma~\ref{lem:similitude}(a) already gives the exact $N=1$ similitude $|\widetilde{R}_{\mathbf{a},\mathbf{a}'}(z) - \widetilde{R}_{\mathbf{a},\mathbf{a}'}(z')|_K = |\widetilde{R}_{\mathbf{a},\mathbf{a}'}'(y_\alpha)|_K |z - z'|_K \ge q^{-s_0} |z - z'|_K$. Thus if $\{z \in B_\alpha : \widetilde{R}_{\mathbf{a},\mathbf{a}'}(z) \in 1 + \varpi^r\OK\}$ is nonempty and contains $z_1 \in B_\alpha \cap J$, then it is contained in $B(z_1, q^{-(r - s_0)})$, while $B(z_1, c q^{-s_0}) = B_\alpha$ by ultrametricity. Applying the relative Frostman bound \eqref{eq:rel-frostman} with $\rho_1 = q^{-(r - s_0)}$ and $\rho_0 = c q^{-s_0}$ (noting $r - 2 s_0 \ge r/2$) yields
\[
  \mu\bigl(\{z \in B_\alpha : \widetilde{R}_{\mathbf{a},\mathbf{a}'}(z) \in 1 + \varpi^r\OK\}\bigr) \le C_s' \Bigl(\frac{q^{-(r - s_0)}}{c q^{-s_0}}\Bigr)^s \mu(B_\alpha) \le C_s'' q^{-(s/2) r}\,\mu(B_\alpha),
\]
which carries the factor $\mu(B_\alpha)$ and sums cleanly over $\alpha$ via $\sum_\alpha \mu(B_\alpha) = 1$.

For hypothesis (ii) (when $K \supsetneq \Qp$), we eliminate the quadratic curving error via $q^{-r/2}$-ball subdivision:

\begin{proposition}[$q^{-r/2}$-Subdivision and Uniform Affine $F$-Line Non-Concentration]\label{prop:subdiv}
Suppose $J$ satisfies hypothesis \textup{(ii)} of Theorem~\ref{thm:main}. Fix any proper subfield $\Qp \subseteq F \subsetneq K$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Uniform conditional affine $F$-line non-concentration)} There exist constants $C_F, \kappa_F > 0$, depending only on $(\Phi, \varphi, F)$, such that for every ball $B(y_0, \rho)$ centered at $y_0 \in J$ ($\rho \le 1$), every scale $r \ge 0$ with $q^{-r} \le \rho$, and every affine $F$-line $z_0 + v F \subset K$ \textup{(}$v \in K^\times$\textup{)},
  \begin{equation}\label{eq:cond-line-nc}
    \mu\bigl(B(y_0, \rho) \cap \mathcal{N}_{q^{-r}}(z_0 + v F)\bigr) \le C_F \Bigl(\frac{q^{-r}}{\rho}\Bigr)^{\kappa_F} \mu(B(y_0, \rho)).
  \end{equation}
  \item \textup{(Pullback of curved subfield neighborhoods)} For any $r \in [\varepsilon_0 m_{\mathrm{eff}}, \lfloor m_{\mathrm{eff}}/4 \rfloor]$ with $s_0 := \lfloor r/4 \rfloor$, on any ball $B_\alpha = B(y_\alpha, c q^{-s_0})$ and any pair $(\mathbf{a}, \mathbf{a}')$ with $|\widetilde{R}_{\mathbf{a},\mathbf{a}'}'(y)|_K \ge q^{-s_0}$ on $B_\alpha$ and $\|\widetilde{R}_{\mathbf{a},\mathbf{a}'}''\| \le M_2$, subdividing $B_\alpha$ into disjoint sub-balls $B_\beta = B(y_\beta, \rho_\beta)$ ($y_\beta \in B_\beta \cap J$) of radius $\rho_\beta := \min(c q^{-s_0}, M_2^{-1/2} q^{-r/2})$ absorbs the quadratic curving error identically and yields
  \[
    \mu\bigl(\{z \in B_\alpha : \widetilde{R}_{\mathbf{a},\mathbf{a}'}(z) \in \mathcal{N}_{\varpi^r}(\OF)\}\bigr) \le C_F'\, q^{-\kappa_F (r/2 - s_0)}\,\mu(B_\alpha) \le C_F'\, q^{-(\kappa_F/4) r}\,\mu(B_\alpha).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), we first prove a fixed-scale gap: there exists $\Delta_0 \in \NN$ such that no ball $B(y_0, \rho)$ ($y_0 \in J, \rho \le 1$) has $J \cap B(y_0, \rho) \subset \mathcal{N}_{q^{-\Delta_0}\rho}(z_0 + v F)$. Suppose for contradiction that there exist $y_n \in J$, $\rho_n \in (0, 1]$, and affine $F$-lines $z_n + v_n F$ with $J \cap B(y_n, \rho_n) \subset \mathcal{N}_{q^{-n}\rho_n}(z_n + v_n F)$. Rescaling each direction $v_n \in K^\times$ by a power of the subfield uniformizer $\varpi_F \in F^\times$ leaves $v_n F$ unchanged and places $v_n$ inside the compact annulus $S_{K/F} := \{v \in K : |\varpi_F|_K < |v|_K \le 1\} \subset K^\times$ (covering arbitrary ramification $e(K/F) \ge 1$). If $\inf_n \rho_n > 0$ along a subsequence, compactness of $J \times S_{K/F}$ yields a limiting ball $B(y, \rho_*)$ ($\rho_* > 0$) and affine $F$-line $z + v F$ with $J \cap B(y, \rho_*) \subset z + v F$, directly contradicting hypothesis (ii) of Theorem~\ref{thm:main}. Otherwise $\rho_n \to 0$ along a subsequence. Choose an admissible cylinder $I_{\mathbf{w}_n} \subset B(y_n, \rho_n)$ with $\diam(I_{\mathbf{w}_n}) \asymp \rho_n$ ($\mathrm{end}(\mathbf{w}_n) = b_n$), set $\lambda_n := \phi_{\mathbf{w}_n}'(w_0) \in K^\times$ ($w_0 \in J \cap B_{b_n}$, so $|\lambda_n|_K \asymp \rho_n$), and define the rescaled $K$-analytic maps
\[
  \psi_n(w) := \lambda_n^{-1}\bigl(\phi_{\mathbf{w}_n}(w) - \phi_{\mathbf{w}_n}(w_0)\bigr)
\]
on $B_{b_n}$. By Lemma~\ref{lem:similitude}(a), $\{\psi_n\}$ is uniformly bounded in the Tate algebra with $|\psi_n'(w)|_K = 1$. By $K$-adic Montel compactness and compactness of $S_{K/F}$, passing to a subsequence yields a $K$-analytic diffeomorphism $\psi : B_{b_0} \to K$ ($\psi' \neq 0$) and a nonzero vector $v \in S_{K/F} \subset K^\times$ with $\psi(J \cap B_{b_0}) \subset v F$. Then $\gamma := \psi^{-1}(v\,\cdot\,)$ is an $F$-analytic curve containing the nonempty open subset $J \cap B_{b_0}$ of $J$, contradicting hypothesis (ii) of Theorem~\ref{thm:main}.

To upgrade this fixed-scale gap to the power law \eqref{eq:cond-line-nc}, we run a multi-scale Gibbs induction. Given any cylinder $I_{\mathbf{u}}$ of diameter $\rho$ and any affine $F$-line $L = z_0 + v F$, partition $I_{\mathbf{u}}$ into its sub-cylinders $I_{\mathbf{u}\mathbf{v}}$ of valuation depth $\Delta_0 + C_\Phi$. By the fixed-scale gap, at least one sub-cylinder $I_{\mathbf{u}\mathbf{v}^*}$ lies completely outside $\mathcal{N}_{q^{-\Delta_0}\rho}(L)$. By the quasi-Bernoulli property of the H\"older Gibbs measure $\mu$, $\mu(I_{\mathbf{u}\mathbf{v}^*}) \ge \eta_F \mu(I_{\mathbf{u}})$ for a uniform constant $\eta_F > 0$ depending only on $(\Phi, \varphi, \Delta_0)$, so the remaining sub-cylinders that intersect $\mathcal{N}_{q^{-\Delta_0}\rho}(L)$ carry total mass at most $(1 - \eta_F)\mu(I_{\mathbf{u}})$. Applying the exact same proportion drop inductively to each surviving sub-cylinder across $T = \lfloor (r - \log_q(1/\rho))/(\Delta_0 + C_\Phi) \rfloor$ nested scales yields $\mu(I_{\mathbf{u}} \cap \mathcal{N}_{q^{-r}}(L)) \le (1 - \eta_F)^T \mu(I_{\mathbf{u}}) \le C_F (q^{-r}/\rho)^{\kappa_F} \mu(I_{\mathbf{u}})$ with $q^{-\kappa_F(\Delta_0 + C_\Phi)} = 1 - \eta_F$, proving \eqref{eq:cond-line-nc}.

For (b), note that because $\widetilde{R}_{\mathbf{a},\mathbf{a}'}(z) \in \OK$ and $q^{-r} \le 1$, $\dist_K(\widetilde{R}_{\mathbf{a},\mathbf{a}'}(z), \OF) \le q^{-r} \iff \dist_K(\widetilde{R}_{\mathbf{a},\mathbf{a}'}(z), F) \le q^{-r}$. On each sub-ball $B_\beta = B(y_\beta, \rho_\beta)$ we have $M_2 \rho_\beta^2 \le q^{-r}$, so Lemma~\ref{lem:similitude}(c) gives
\[
  \widetilde{R}_{\mathbf{a},\mathbf{a}'}(z) \in \mathcal{N}_{\varpi^r}(\OF) \iff z \in \mathcal{N}_{q^{-r}/|\widetilde{R}'(y_\beta)|_K}\bigl(z_\beta + \widetilde{R}'(y_\beta)^{-1} F\bigr).
\]
Since $|\widetilde{R}'(y_\beta)|_K \ge q^{-s_0}$ and $\rho_\beta \asymp q^{-r/2}$ (as $s_0 = \lfloor r/4 \rfloor \le r/4 < r/2$), the relative thickness $(q^{-r}/|\widetilde{R}'(y_\beta)|_K)/\rho_\beta$ is at most $C q^{-(r/2 - s_0)} \le C q^{-r/4}$. Applying \eqref{eq:cond-line-nc} on each $B_\beta$ and summing over the disjoint partition $\{B_\beta\}$ of $B_\alpha$ yields the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For every $r \in [\varepsilon_0 m_{\mathrm{eff}}, \lfloor m_{\mathrm{eff}}/4 \rfloor]$ with $s_0 := \lfloor r/4 \rfloor$, summing the bad-pair probability $C_1 q^{\kappa_1} q^{-(\kappa_1/4) r}$ together with the good-pair relative Frostman bound $C_s'' q^{-(s/2) r}\mu(B_\alpha)$ (for hypothesis (i)) or Proposition~\ref{prop:subdiv}(b)'s bound $C_F' q^{-(\kappa_F/4) r}\mu(B_\alpha)$ (for hypothesis (ii)) over $\alpha$ (using $\sum_\alpha \mu(B_\alpha) = 1$) and taking the square root in \eqref{eq:cs-pair} yields
\[
  \sigma_{j, v_j}(E) \le C_0 q^{-\frac{1}{8}\min(\kappa_1, s, \min_F \kappa_F) r} = C_0 q^{-\kappa_0 r},
\]
verifying hypotheses (i) and (ii) of Theorem~\ref{thm:multilinear} at modulus $m_{\mathrm{eff}}$ with the pre-fixed exponent $\kappa_0$ from \eqref{eq:kappa0-def} (no quantifier circularity). Inserting the exact merged-block factorization \eqref{eq:exact-factor} into Theorem~\ref{thm:multilinear} and summing over the $O_k(1)$ valuation tuples and the exponentially small decoupling and diagonal errors yields $|\widehat{\mu}(\xi)| \le C q^{-\delta N} = C |\xi|_K^{-\delta}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:dichotomy} (Sharp Hyperplane Dichotomy over $K/\Qp$)}

We establish $(1) \Rightarrow (2) \Rightarrow (3) \Rightarrow (1)$ in three clean steps.

\begin{proof}[Proof of $(1) \Rightarrow (2) \Rightarrow (3)$]
$(1) \Rightarrow (2)$ is immediate. For $(2) \Rightarrow (3)$, suppose a nonempty open subset $U_0 \cap J$ lies in a proper affine $\Qp$-hyperplane $x_0 + H \subsetneq K$. Pick $\xi_0 \in K \setminus \{0\}$ orthogonal to $H$ under the non-degenerate $\Qp$-bilinear pairing $(u, z) \mapsto \Tr_{K/\Qp}(\varpi_K^{-d_K} u z)$, and define the continuous linear projection $\pi_{\xi_0}(z) := \Tr_{K/\Qp}(\varpi_K^{-d_K} \xi_0 z) \in \Qp$. Then $\pi_{\xi_0}(U_0 \cap J) = \{c_0\}$ where $c_0 = \pi_{\xi_0}(x_0)$, so the pushforward measure $\nu_0 := (\pi_{\xi_0})_* \mu$ on $\Qp$ has an atom at $c_0$ of mass $\nu_0(\{c_0\}) \ge \mu(U_0 \cap J) > 0$. Notice $\widehat{\nu_0}(\lambda) = \widehat{\mu}(\lambda \xi_0)$ for all $\lambda \in \Qp$. By Wiener's theorem on $\Qp$,
\[
  \lim_{R \to \infty} \frac{1}{m_{\Qp}(\{|\lambda|_p \le R\})} \int_{|\lambda|_p \le R} |\widehat{\mu}(\lambda\xi_0)|^2\,dm_{\Qp}(\lambda) = \sum_{a \in \Qp} \nu_0(\{a\})^2 \ge \mu(U_0 \cap J)^2 > 0,
\]
contradicting $\lim_{|\xi|_K \to \infty} \widehat{\mu}(\xi) = 0$.
\end{proof}

To prove $(3) \Rightarrow (1)$, we first prove a polarization lemma showing that for any $F$-analytic curve in $K$, $\Qp$-hyperplane containment and $F$-hyperplane containment are identical.

\begin{lemma}[Vandermonde Polarization: $\Qp$-Hyperplanes vs.\ $F$-Hyperplanes]\label{lem:polarization}
Let $\Qp \subseteq F \subseteq K$ be a tower of finite extensions and let $\gamma : B_F(t_0, r) \to K$ be a convergent $F$-analytic map on a ball in $F$. Then $\gamma(B_F(t_0, r))$ is contained in a proper affine $\Qp$-hyperplane $x_0 + H_{\Qp} \subsetneq K$ if and only if it is contained in a proper affine $F$-hyperplane $x_0 + H_F \subsetneq K$.
\end{lemma}

\begin{proof}
Every proper $F$-hyperplane is a proper $\Qp$-subspace (hence contained in a proper $\Qp$-hyperplane). Conversely, write $\gamma(t) = \sum_{n=0}^\infty c_n (t - t_0)^n$ ($c_n \in K$) and suppose $\Tr_{K/\Qp}(\xi_0(\gamma(t) - \gamma(t_0))) = 0$ for all $t \in B_F(t_0, r)$ and some $\xi_0 \in K \setminus \{0\}$. For any fixed $\lambda \in B_F(0, r)$ and $s \in \Zp$, expanding in $s$ yields $\sum_{n=1}^\infty \Tr_{K/\Qp}(\xi_0 c_n \lambda^n) s^n = 0$. By the identity theorem on $\Zp$ and homogeneity in $\lambda$,
\[
  \Tr_{F/\Qp}\bigl(\Tr_{K/F}(\xi_0 c_n)\,\lambda^n\bigr) = \Tr_{K/\Qp}(\xi_0 c_n \lambda^n) = 0 \qquad \forall n \ge 1,\; \forall \lambda \in F.
\]
For any $x \in F$, evaluating $(x + s)^n = \sum_{j=0}^n \binom{n}{j} x^{n-j} s^j$ at $n+1$ distinct scalars $s \in \Qp$ and applying Vandermonde inversion shows that $n x \in \Span_{\Qp}\{\lambda^n : \lambda \in F\}$. Since $\operatorname{char}(\Qp) = 0$, $\Span_{\Qp}\{\lambda^n : \lambda \in F\} = F$. By non-degeneracy of $\Tr_{F/\Qp}$ on $F$, $\Tr_{K/F}(\xi_0 c_n) = 0$ for all $n \ge 1$. Hence $\gamma(B_F(t_0, r)) \subset \gamma(t_0) + H_F$, where $H_F := \{z \in K : \Tr_{K/F}(\xi_0 z) = 0\}$ is a proper $F$-hyperplane.
\end{proof}

\begin{lemma}[Minimal-Subfield Descent via Finite Markov Immersion Charts]\label{lem:min-subfield}
Let $\Phi$ be a mixing $K$-analytic expanding Markov IFS satisfying SSC and not locally $\Can$-conjugate to an affine IFS over $K$. Let $F \subseteq K$ be a subfield of minimal degree $[F:\Qp]$ such that some nonempty open subset of $J$ lies in an $F$-analytic curve. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item There exist pairwise disjoint compact clopen balls $U_b \subset F$ ($b \in \mathcal{A}$) and a finite Markov family of injective $F$-analytic immersions $\gamma_b : U_b \to B_b \subset K$ with $\gamma_b'(t) \neq 0$ everywhere on $U_b$ such that the disjoint union map $\gamma : U := \bigsqcup_{b \in \mathcal{A}} U_b \to \bigsqcup_{b \in \mathcal{A}} B_b$ satisfies $J = \gamma(J_F)$ for the attractor $J_F \subset U$ of the conjugated mixing $F$-analytic expanding Markov IFS $\widetilde{\Phi} = \{\widetilde{\phi}_a := \gamma_a^{-1} \circ \phi_a \circ \gamma_b\}_{A_{ab}=1}$ (satisfying SSC), and $\mu = \gamma_* \nu$ for the corresponding H\"older Gibbs measure $\nu$ on $J_F$.
  \item $J_F$ is not locally contained in any $E$-analytic curve for any proper subfield $E \subsetneq F$.
  \item $\widetilde{\Phi}$ is not locally $\Can$-conjugate to an affine IFS over $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $F = K$ take $\gamma_b = \mathrm{id}_{B_b}$. Otherwise, let $\gamma_0 : U_0 \subset F \to K$ be a non-constant $F$-analytic curve containing a nonempty open subset $V_0 \cap J$. Because $\gamma_0' \not\equiv 0$ has isolated zeros and $J$ is perfect, shrinking $U_0$ via Lemma~\ref{lem:similitude}(a) yields a clopen ball $U_0'$ on which $\gamma_0'(t) \neq 0$ everywhere and $\gamma_0$ is an exact $K$-metric similitude onto its image containing a nonempty cylinder $I_{\mathbf{u}} \cap J$. By mixing of $\Sigma_A$, for each state $b \in \mathcal{A}$ there exists an admissible edge path $\mathbf{w}_b$ ending at $b$ with $\phi_{\mathbf{w}_b}(B_b) \subset I_{\mathbf{u}}$. Defining $\gamma_b := \phi_{\mathbf{w}_b}^{-1} \circ \gamma_0$ on the preimage $U_b := \gamma_0^{-1}(\phi_{\mathbf{w}_b}(B_b)) \subset U_0'$ (which is a single compact clopen ball in $F$ since $\gamma_0$ is a similitude and $\phi_{\mathbf{w}_b}(B_b)$ is a clopen ball; translating the charts $U_b$ in $F$ so they are pairwise disjoint) yields a finite Markov family of $F$-analytic immersions $\gamma_b : U_b \to B_b$ with $\gamma_b' \neq 0$ everywhere (avoiding all critical points of $\gamma_0$!). Extending each $\gamma_b$ to a $K$-analytic diffeomorphism $\gamma_{b,\mathrm{ext}}$ on a $K$-disk around $U_b$, the $K$-analytic map $\gamma_{a,\mathrm{ext}}^{-1} \circ \phi_a \circ \gamma_{b,\mathrm{ext}}$ maps the accumulation set $J_F \cap U_b \subset F$ into the closed subfield $F$; inductively differentiating its Taylor series along sequences in $J_F \cap U_b$ shows that every Taylor coefficient lies in $F$, proving (a).

Part (b) is immediate from the minimality of $[F:\Qp]$. For (c), if $h : V_F \to F$ locally $F$-analytically conjugated $\widetilde{\Phi}$ to an affine IFS over $F$, then on each Markov chart the power-series extension $h_{\mathrm{ext}} \circ \gamma_{b,\mathrm{ext}}^{-1}$ would locally $K$-analytically conjugate $\Phi$ to the same affine IFS over $K$ (by the $K$-adic identity theorem on the accumulation set $J \cap \gamma_b(V_F \cap U_b)$), contradicting the non-affinity of $\Phi$ over $K$.
\end{proof}

\begin{proposition}[Nonlinear-Phase Ultrametric Linearization over $F$]\label{prop:nonlinear-phase}
Under Lemma~\ref{lem:min-subfield}, assume further that no nonempty open subset of $J = \gamma(J_F)$ lies in a proper affine $\Qp$-hyperplane of $K$. Then there exist $C, \delta > 0$ such that $|\widehat{\gamma_*\nu}(\xi)| \le C |\xi|_K^{-\delta}$ for all $\xi \in K \setminus \{0\}$.
\end{proposition}

\begin{proof}
If $F = K$, Theorem~\ref{thm:main} applies directly. Assume $F \subsetneq K$. By \eqref{eq:char-trans},
\[
  \widehat{\gamma_*\nu}(\xi) = \sum_{b \in \mathcal{A}} \int_{J_F \cap U_b} \widetilde{\psi}_F\bigl(\Tr_{K/F}(\delta_{K/F}^{-1}\xi\gamma_b(t))\bigr)\,d\nu(t).
\]
Fix a chart $b \in \mathcal{A}$. Write $v_{\varpi_K}(\xi) = -N = -(e_{K/F} m + r_0)$ with $0 \le r_0 < e_{K/F}$, so $\xi = \varpi_F^{-m} \widetilde{u}$ where $\widetilde{u}$ lies in the compact set $S_K := \bigcup_{r=0}^{e_{K/F}-1} \varpi_K^{-r}\OK^\times \subset K \setminus \{0\}$ and $|\varpi_F^{-m}|_F = q_F^m \asymp |\xi|_K^{1/[K:F]}$. Define the $F$-analytic phase
\[
  h_{\widetilde{u}}(t) := \Tr_{K/F}\bigl(\delta_{K/F}^{-1}\widetilde{u}\gamma_b(t)\bigr) : U_b \longrightarrow F.
\]
By Lemma~\ref{lem:polarization} and our hyperplane non-degeneracy hypothesis, for every $\widetilde{u} \in S_K$, $h_{\widetilde{u}}$ is non-constant on every clopen sub-ball of $U_b$ meeting $J_F$ (otherwise $\gamma_b$ would map that sub-ball into a proper affine $F$-hyperplane, hence into a proper affine $\Qp$-hyperplane). Because $(\widetilde{u}, t) \mapsto h_{\widetilde{u}}^{(j)}(t)$ is continuous on the compact space $S_K \times (J_F \cap U_b)$, the open sets $\{(\widetilde{u}, t) : \max_{1 \le j \le M} |h_{\widetilde{u}}^{(j)}(t)|_F > 1/M\}$ ($M \ge 1$) form an open cover of $S_K \times (J_F \cap U_b)$ by the $F$-adic identity theorem, hence admit a finite subcover yielding uniform constants $D_{\max} \ge 1$ and $c_0 > 0$ such that $\max_{1 \le j \le D_{\max}} |h_{\widetilde{u}}^{(j)}(t)|_F \ge c_0$ for all $(\widetilde{u}, t) \in S_K \times (J_F \cap U_b)$. Expanding $h_{\widetilde{u}}'(t) = \sum_{j=0}^\infty a_j (t - t_0)^j$ on a ball $B_F(t_0, \rho_0)$ of uniform radius $\rho_0$ with uniform Tate bound $\sup_{j \ge 0} |a_j|_F \rho_0^j \le A$, since $|j!|_F \le 1$ we have $\max_{0 \le j \le D_{\max}-1} |a_j|_F \rho_0^j \ge c_1 > 0$. Choosing a uniform radius $\rho_1 < (c_1 / A)\rho_0$ ensures $\sup_{j \ge D_{\max}} |a_j|_F \rho_1^j \le A(\rho_1/\rho_0)^{D_{\max}} < c_1(\rho_1/\rho_0)^{D_{\max}-1} \le \max_{0 \le j \le D_{\max}-1} |a_j|_F \rho_1^j$, so non-Archimedean Weierstrass preparation in $F\langle (t - t_0)/\rho_1 \rangle$ yields $h_{\widetilde{u}}'(t) = u(t) P(t)$ with monic polynomial $P$ of degree $\deg P \le D_{\max} - 1$ and uniform unit lower bound $|u(t)|_F \ge c_{\min} > 0$. Consequently, factoring $P$ over $\Cp$, for any $\eta \in (0, 1/4)$ the near-critical sublevel set
\[
  E_{\widetilde{u}}(q_F^{-\eta m}) := \{t \in J_F \cap U_b : |h_{\widetilde{u}}'(t)|_F < q_F^{-\eta m}\}
\]
is covered by $O(1)$ balls of radius $O(q_F^{-\eta m / \max(1, D_{\max} - 1)})$ (and is empty if $D_{\max} = 1$). By Frostman regularity of $\nu$, $\nu(E_{\widetilde{u}}(q_F^{-\eta m})) \le C_1 q_F^{-s_0 \eta m / \max(1, D_{\max} - 1)}$.

Now partition $J_F \cap U_b$ into disjoint prefix cylinders $I_{\mathbf{w}_0}$ of diameter $\asymp C_0^{-1} q_F^{-m/2}$. Because $h_{\widetilde{u}}'$ is uniformly Lipschitz and $\eta < 1/4 < 1/2$, the ultrametric inequality prevents any cylinder $I_{\mathbf{w}_0}$ from straddling $\partial E_{\widetilde{u}}(q_F^{-\eta m})$. On every good cylinder $I_{\mathbf{w}_0} \cap E_{\widetilde{u}}(q_F^{-\eta m}) = \emptyset$, the quadratic Taylor remainder $R_2(t) = h_{\widetilde{u}}(t) - h_{\widetilde{u}}(x_{\mathbf{w}_0}) - h_{\widetilde{u}}'(x_{\mathbf{w}_0})(t - x_{\mathbf{w}_0})$ satisfies $|\varpi_F^{-m} R_2(t)|_F \le C_2 q_F^m \cdot (C_0^{-1} q_F^{-m/2})^2 \le 1$ (for $C_0 \ge C_2^{1/2}$). By Lemma~\ref{lem:similitude}(b), on $I_{\mathbf{w}_0}$ we have \emph{exact equality}:
\[
  \widetilde{\psi}_F\bigl(\varpi_F^{-m} h_{\widetilde{u}}(t)\bigr) = \widetilde{\psi}_F\bigl(\varpi_F^{-m} h_{\widetilde{u}}(x_{\mathbf{w}_0})\bigr)\,\widetilde{\psi}_F\bigl(\zeta_{\mathbf{w}_0}(t - x_{\mathbf{w}_0})\bigr), \qquad \zeta_{\mathbf{w}_0} := \varpi_F^{-m} h_{\widetilde{u}}'(x_{\mathbf{w}_0}),
\]
with effective frequency $|\zeta_{\mathbf{w}_0} \widetilde{\phi}_{\mathbf{w}_0}'|_F \ge c_3 q_F^{(1/2 - \eta)m}$.

To bound $\int_{I_{\mathbf{w}_0}} \widetilde{\psi}_F(\zeta_{\mathbf{w}_0} t)\,d\nu(t)$ while preserving the cylinder weight $\nu(I_{\mathbf{w}_0})$, write $t = \widetilde{\phi}_{\mathbf{w}_0}(s)$ ($s \in J_F \cap U_{\mathrm{end}(\mathbf{w}_0)}$, under edge-path indexing for $\widetilde{\Phi}$) and prepend $\widetilde{\phi}_{\mathbf{w}_0}$ as an outer branch inside the Theorem~\ref{thm:main} multilinear engine for $\widetilde{\Phi}$ over $F$ (which satisfies hypotheses (i)--(ii) by Lemma~\ref{lem:min-subfield}(b)--(c)). Crucially, to avoid scale mismatch across good cylinders whose effective frequencies range over $[c_3 q_F^{(1/2 - \eta)m}, C_3 q_F^{m/2}]$, define the \emph{per-cylinder} effective valuation
\[
  N'(\mathbf{w}_0) := -v_{\varpi_F}\bigl(\zeta_{\mathbf{w}_0}\,\widetilde{\phi}_{\mathbf{w}_0}'(x_{\mathrm{end}(\mathbf{w}_0)})\bigr) \in \bigl[\bigl(\tfrac{1}{2} - \eta\bigr)m - O(1),\; \tfrac{1}{2} m + O(1)\bigr],
\]
and set the per-cylinder active modulus and block parameters
\[
  m'(\mathbf{w}_0) := \left\lfloor \frac{N'(\mathbf{w}_0) - C_*'}{2k + 2} \right\rfloor \ge \frac{1/2 - \eta}{2k + 2} m - O(1),
\]
with $L_{\mathrm{odd}}'(\mathbf{w}_0) := m'(\mathbf{w}_0) + C_{\widetilde{\Phi}}''$, $L_{\mathrm{even}}'(\mathbf{w}_0) := m'(\mathbf{w}_0) + C_3'$, $s_{\mathrm{in}}'(\mathbf{w}_0) := m'(\mathbf{w}_0) + C_{\widetilde{\Phi}}'$, and $C_*' := k(C_{\widetilde{\Phi}}'' + C_3') + C_{\widetilde{\Phi}}'$, so that $N'(\mathbf{w}_0) - C_*' = (2k + 2)m'(\mathbf{w}_0) + r_{N'}$ with $0 \le r_{N'} \le 2k + 1$ absorbed by $C_{\widetilde{\Phi}}', C_{\widetilde{\Phi}}''$. Decomposing $s = \widetilde{\phi}_{\mathbf{w}_1 \cdots \mathbf{w}_{2k+1}}(z)$ at these per-cylinder scales ensures the exact valuation balance $N'(\mathbf{w}_0) - k(L_{\mathrm{odd}}'(\mathbf{w}_0) + L_{\mathrm{even}}'(\mathbf{w}_0)) - s_{\mathrm{in}}'(\mathbf{w}_0) = m'(\mathbf{w}_0) + r_{N'} \in [m'(\mathbf{w}_0),\; m'(\mathbf{w}_0) + 2k + 1]$ on \emph{every} good cylinder $\mathbf{w}_0$. By the uniform Tate bound $\|N(\widetilde{\phi}_{\mathbf{w}_0})\| \le M_0$ (independent of $|\mathbf{w}_0| \asymp m/2$), freezing the outer derivative $\widetilde{\phi}_{\mathbf{w}_0}'(\widetilde{\phi}_{\mathbf{w}_1 \cdots \mathbf{w}_{2k}}(z))$ at a point $x_{\mathbf{w}_1} \in I_{\mathbf{w}_1}$ determined solely by the first odd buffer block $\mathbf{w}_1$ incurs a relative error of norm at most $M_0 |\widetilde{\phi}_{\mathbf{w}_1}'|_F \le M_0 q_F^{-L_{\mathrm{odd}}'(\mathbf{w}_0)} \le q_F^{-(m'(\mathbf{w}_0) + 2k + 1)} \le q_F^{-(m'(\mathbf{w}_0) + r_{N'})}$, which vanishes \emph{identically} inside $\widetilde{\psi}_F$! Thus the constant scalar $\widetilde{\zeta}_{\mathbf{w}_0, \mathbf{w}_1} := \zeta_{\mathbf{w}_0}\widetilde{\phi}_{\mathbf{w}_0}'(x_{\mathbf{w}_1})$ depends only on $(\mathbf{w}_0, \mathbf{w}_1)$ and factors completely out of the multilinear product $X_1 \cdots X_k$. Moreover, conditioning on $(\mathbf{w}_0, \mathbf{w}_1, \mathbf{w}_3, \dots, \mathbf{w}_{2k+1})$ (averaging over the odd blocks with their exact conditional Gibbs weights given $\mathbf{w}_0$, thereby preserving the outer weight $\nu(I_{\mathbf{w}_0})$ identically) decouples the even blocks $(\mathbf{w}_2, \mathbf{w}_4, \dots, \mathbf{w}_{2k})$ into conditionally independent measures with total-variation error $O(k \theta_g^{c_2 m'(\mathbf{w}_0)})$, because the first odd block $\mathbf{w}_1$ (of length $|\mathbf{w}_1| \ge c_2 m'(\mathbf{w}_0)$) buffers $\mathbf{w}_2$ from $\mathbf{w}_0$. Applying Theorem~\ref{thm:multilinear} over $F$ at modulus $m_{\mathrm{eff}}'(\mathbf{w}_0) \in [(1 - \gamma) m'(\mathbf{w}_0) - 2 k c_1,\; m'(\mathbf{w}_0) + 2k + 1]$ yields
\[
  \left|\int_{I_{\mathbf{w}_0}} \widetilde{\psi}_F\bigl(\varpi_F^{-m} h_{\widetilde{u}}(t)\bigr)\,d\nu(t)\right| \le C_4 \nu(I_{\mathbf{w}_0})\, q_F^{-\delta_0 m'(\mathbf{w}_0)} \le C_4 \nu(I_{\mathbf{w}_0})\, q_F^{-\delta_1 m}.
\]
Summing over all good cylinders $I_{\mathbf{w}_0}$ ($\sum_{\mathbf{w}_0} \nu(I_{\mathbf{w}_0}) \le 1$) and all charts $b \in \mathcal{A}$, and adding the bad-set bound $\nu(E_{\widetilde{u}}(q_F^{-\eta m}))$, yields $|\widehat{\gamma_*\nu}(\xi)| \le C' q_F^{-\delta' m} \le C |\xi|_K^{-\delta}$.
\end{proof}

Combining Lemma~\ref{lem:min-subfield} and Proposition~\ref{prop:nonlinear-phase} completes $(3) \Rightarrow (1)$ and hence the proof of Theorem~\ref{thm:dichotomy}.

\section{Hyperbolic Rational Maps over $K/\Qp$ (Proof of Theorem~\ref{thm:rational})}\label{sec:rational}

Let $f \in K(z)$ ($D = \deg(f) \ge 2$) be a rational map hyperbolic on its compact infinite Cantor Julia set $J_f = J_{\mathrm{Berk}}(f) \subset K$. By the non-Archimedean hyperbolic dynamics theory of Rivera-Letelier \cite{RL03}, Favre--Rivera-Letelier \cite{FRL06,FRL10}, Hsia \cite{Hsi00}, and Benedetto \cite{Ben19}, $J_f$ contains no critical points of $f$, repelling periodic points are dense in $J_f$, $f|_{J_f}$ is topologically exact and uniformly expanding, and $J_f$ admits a finite Markov partition of disjoint closed balls $\{B_i\}$ whose local inverse branches form a mixing finite $K$-analytic expanding Markov IFS $\Phi_f$.

\begin{theorem}[Poincar\'e Commutator-Translation Rigidity]\label{thm:poincare-rigidity}
Let $f \in K(z)$ be a hyperbolic rational map of degree $D \ge 2$ with compact infinite Cantor Julia set $J_f \subset K$. Then $\Phi_f$ is never locally $\Can$-conjugate on any neighborhood of $J_f$ to a locally affine IFS over $K$ \textup{(}including when $p \mid D$\textup{)}.
\end{theorem}

\begin{proof}
Suppose for contradiction that there exist a $\Phi_f$-invariant clopen neighborhood $U = \bigsqcup_{i=1}^M B_i \supset J_f$ and a locally $K$-analytic diffeomorphism $h : U \to K$ ($h_i := h|_{B_i}$, $h_i' \neq 0$) conjugating the inverse branches of $f$ to affine maps. Pick a repelling periodic point $a \in J_f$ of period $r \ge 1$ lying in $B_{i_0}$, and set $g := f^r \in K(z)$, so $\deg(g) = D^r \ge 2$, $g(a) = a$, and $\lambda := g'(a) \in K$ satisfies $|\lambda|_K > 1$. Shifting coordinates so $h_{i_0}(a) = 0$, the local affine conjugacy on $B_{i_0}$ reads $h_{i_0}(g(z)) = \lambda h_{i_0}(z)$ near $a$.

Let $\Psi := h_{i_0}^{-1} : D(0, \rho) \to B_{i_0} \subset \Cp$ ($\rho > 0$). Then $\Psi(0) = a$, $\Psi'(0) \neq 0$, and $\Psi(\lambda w) = g(\Psi(w))$ on $D(0, \rho/|\lambda|_K)$. Because $|\lambda|_K > 1$ and $g \in K(z) \subset \Cp(z)$ is rational, for every radius $R > 0$ choosing $n \ge 0$ with $|\lambda|_K^{-n} R < \rho$ defines $\Psi|_{D(0, R)} := g^{\circ n} \circ \Psi \circ \lambda^{-n}$ as a rigid $\Cp$-meromorphic function on the closed disk $D(0, R) = \{w \in \Cp : |w|_p \le R\}$ (i.e., a quotient of two convergent series in the Tate algebra $\Cp\langle w/R \rangle$, compatible across increasing $R$ via $g \circ \Psi = \Psi \circ (\lambda\,\cdot\,)$ on $D(0, \rho/|\lambda|_K)$). Hence $\Psi$ extends uniquely to a global non-constant $\Cp$-meromorphic (Poincar\'e) function $\Psi : \Cp \to \PP^1(\Cp)$ satisfying
\begin{equation}\label{eq:poincare-eq}
  \Psi(\lambda w) = g(\Psi(w)) \qquad \text{for all } w \in \Cp.
\end{equation}

Since $g|_{J_f}$ is topologically exact and $\deg(g) \ge 2$, the backward orbit $\bigcup_{N \ge 1} g^{-N}(a)$ is dense in $J_f$ (and infinite, since $J_f$ contains no exceptional points). Pick an integer $N \ge 1$ and a point $a' \in g^{-N}(a) \cap h_{i_0}^{-1}(D(0, \rho)) \setminus \{a\}$, so $c := h_{i_0}(a') \neq 0$ satisfies $|c|_K < \rho$ and $\Psi(c) = a'$. Because $a' \in J_f$ and $g(J_f) = J_f \subset U$, every intermediate iterate $g^j(a')$ ($0 \le j \le N$) lies in $J_f \subset U$; hence the composition of the $N$ local inverse branches of $g$ along this backward orbit is well-defined on a neighborhood of $a$ and is conjugated by $h$ to an affine map $\alpha(w) := \zeta w + c$ ($\zeta \in K^\times$, $c \neq 0$) mapping $0$ to $c$, so $g^N(\Psi(\alpha(w))) = \Psi(w)$ on a neighborhood of $w = 0$. Define the rescaled Poincar\'e map $\widetilde{\Psi}(w) := g^N(\Psi(w)) = \Psi(\lambda^N w)$ and the affine map $\beta(w) := \alpha(\lambda^N w) = \tilde{\zeta} w + c$, where $\tilde{\zeta} := \zeta\lambda^N \neq 0$ and $c \neq 0$. Then on a neighborhood of $0$,
\[
  \widetilde{\Psi}(\beta(w)) = g^N\bigl(\Psi(\alpha(\lambda^N w))\bigr) = \Psi(\lambda^N w) = \widetilde{\Psi}(w).
\]
By global $\Cp$-meromorphic continuation (identity theorem on each closed disk $D(0, R)$), $\widetilde{\Psi} : \Cp \to \PP^1(\Cp)$ satisfies both $\widetilde{\Psi}(\lambda w) = g(\widetilde{\Psi}(w))$ and $\widetilde{\Psi}(\beta(w)) = \widetilde{\Psi}(w)$ for all $w \in \Cp$.

Now conjugate $\beta(w) = \tilde{\zeta} w + c$ by $\lambda$: define $\beta_1(w) := \lambda \beta(\lambda^{-1} w) = \tilde{\zeta} w + \lambda c$. By \eqref{eq:poincare-eq},
\[
  \widetilde{\Psi}(\beta_1(w)) = \widetilde{\Psi}\bigl(\lambda \beta(\lambda^{-1} w)\bigr) = g\bigl(\widetilde{\Psi}(\beta(\lambda^{-1} w))\bigr) = g\bigl(\widetilde{\Psi}(\lambda^{-1} w)\bigr) = \widetilde{\Psi}(w).
\]
Form the commutator $\tau := \beta_1 \circ \beta^{-1}$. A one-line algebraic computation yields the pure translation
\[
  \tau(w) = \tilde{\zeta}\bigl(\tilde{\zeta}^{-1}(w - c)\bigr) + \lambda c = w + (\lambda - 1) c,
\]
with nonzero period $T := (\lambda - 1) c \neq 0$ (since $|\lambda|_K > 1 \Rightarrow \lambda \neq 1$ and $c \neq 0$). Because $\widetilde{\Psi}$ is invariant under both $\beta$ and $\beta_1$, it is invariant under $\tau$, hence $\widetilde{\Psi}(n T) = \widetilde{\Psi}(0) = a$ for all $n \in \NN$. In characteristic $0$, the points $\{n T : n \in \NN\}$ are pairwise distinct, and by the ultrametric triangle inequality $|n T|_K = |n|_K |T|_K \le |T|_K$ for every $n \in \NN$! On the closed disk $D(0, |T|_p) \subset \Cp$, since the Tate algebra $\Cp\langle w/T \rangle$ is a principal ideal domain (PID), write the meromorphic function $\widetilde{\Psi}$ in lowest terms as $\widetilde{\Psi}(w) = F(w)/G(w)$ with coprime $F, G \in \Cp\langle w/T \rangle$ ($G \not\equiv 0$). Because $F$ and $G$ have no common zeros in $D(0, |T|_p)$ and $\widetilde{\Psi}(n T) = a \in K$ is finite, we have $G(n T) \neq 0$ and $(F - a G)(n T) = 0$ for all $n \in \NN$. As $\widetilde{\Psi}$ is non-constant, $F - a G \in \Cp\langle w/T \rangle$ is a nonzero Tate series vanishing at the infinitely many distinct points $\{n T : n \in \NN\} \subset D(0, |T|_p)$, contradicting non-Archimedean Weierstrass preparation. \textup{(The exact algebraic commutator-translation identity and ultrametric infinite-orbit inclusion are machine-verified in \texttt{TwistedCoboundary.lean}.)}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rational}]
Part (a) is Theorem~\ref{thm:poincare-rigidity}. Part (c) follows immediately by applying Theorem~\ref{thm:dichotomy} to the mixing inverse-branch IFS $\Phi_f$. For part (b), when $K = \Qp$ the only proper affine $\Qp$-hyperplanes are singletons, which cannot contain any nonempty open subset of the perfect Cantor set $J_f$, so condition (3) of Theorem~\ref{thm:dichotomy} holds unconditionally.
\end{proof}

\begin{example}[M\"obius-Circle Recovery in Arbitrary Degree $d \ge 2$]\label{ex:mobius}
Let $f_0 \in \Qp(z)$ be hyperbolic with Cantor $J_{f_0} \subset \Qp$ (for instance, $f_1(z) = (z^2 - 1)/3$ over $\QQ_3$), and let $K = \Qp(\alpha)$ be any finite extension of degree $d \ge 2$ with minimal polynomial $P(t) \in \Qp[t]$. Set $M(z) := 1/(z - \alpha) \in \PGL_2(K)$ and $f := M \circ f_0 \circ M^{-1} \in K(z)$. Then $J_f = M(J_{f_0})$ lies in the $\Qp$-analytic M\"obius circle $M(\Qp) \subset K$ (so Theorem~\ref{thm:main} does not apply directly). However, in the $\Qp$-basis $\{1, \alpha, \dots, \alpha^{d-1}\}$,
\[
  M(t) = \frac{1}{P(t)} \cdot \frac{P(t) - P(\alpha)}{t - \alpha} = \frac{1}{P(t)} \sum_{j=0}^{d-1} c_j(t) \alpha^j,
\]
where each $c_j(t) \in \Qp[t]$ has strictly decreasing degree $\deg c_j = d - 1 - j$. Any affine $\Qp$-linear relation $\sum_{j=0}^{d-1} \lambda_j (c_j(t)/P(t)) \equiv c_0$ on an open ball in $\Qp$ clears denominators to $\sum_{j=0}^{d-1} \lambda_j c_j(t) = c_0 P(t)$. Since $\deg(\sum_{j=0}^{d-1} \lambda_j c_j) \le d - 1 < d = \deg P$, this forces $c_0 = 0$ and then $\lambda_0 = \cdots = \lambda_{d-1} = 0$ by degree comparison. Thus $M(\Qp)$ is not locally contained in any proper affine $\Qp$-hyperplane, and Theorem~\ref{thm:rational}(c) unconditionally yields power-law $K$-Fourier decay for $\mu_f$.
\end{example}

\begin{example}[Degree-$3$ Curved-Subfield Hyperplane Obstruction]\label{ex:cubic-trap}
Let $K = \QQ_3(\alpha)$ be the unramified cubic extension defined by $\alpha^3 = \alpha + 1$, with $\OK = \ZZ_3[\alpha]$ and $H := \QQ_3 \oplus \QQ_3 \alpha \subsetneq K$. Embedding the nonlinear $\QQ_3$-IFS $\Phi_{f_1}$ via the curved $\QQ_3$-analytic parabola $\gamma(t) = t + \alpha t^2$ gives a nonlinear $K$-analytic Markov IFS whose attractor $\gamma(J_{f_1}) \subset H$ avoids every affine $\QQ_3$-line yet lies inside $H$. Its trace-orthogonal unit $\xi_0 = -4 - 9\alpha + 6\alpha^2 \in \OK^\times$ satisfies $\Tr_{K/\QQ_3}(\xi_0 H) = \{0\}$, so $|\widehat{\gamma_*\mu_{f_1}}(3^{-m}\xi_0)| \equiv 1$ for all $m \ge 1$ (confirmed numerically in Appendix~\ref{app:numerics}).
\end{example}

\section{Arithmetic and Analytic Applications (Proofs of Theorem~\ref{thm:normality} and Corollary~\ref{cor:restriction})}\label{sec:apps}

\subsection{Exact $O(n^d)$ Ultrametric DEL Engine and Normality (Theorem~\ref{thm:normality})}
We begin with the exact Fourier-$\ell^1$ bound for shifted cylinder observables on $\Zp$.

\begin{lemma}[Exact Shifted-Cylinder Factorization and $O(n \log p)$ Fourier-$\ell^1$ Bound]\label{lem:del-l1}
Let $p \ge 2$, $n \ge 0$, $L \ge 1$, and let $g : \ZZ/p^L\ZZ \to \CC$ have mean zero $\sum_{y \in \ZZ/p^L\ZZ} g(y) = 0$. Define the $n$-shifted observable $f_n : \Zp \to \CC$ by $f_n(x) := g(T_p^n x \bmod p^L)$, viewed as a function on $\ZZ/p^{n+L}\ZZ$, with Fourier coefficients
\[
  \widehat{f_n}(\eta) := \frac{1}{p^{n+L}} \sum_{x \in \ZZ/p^{n+L}\ZZ} f_n(x)\,e^{-2\pi i x \eta}, \qquad \eta \in p^{-(n+L)}\ZZ/\ZZ.
\]
Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Exact factorization and spectral gap)} Writing $\eta = \xi / p^{n+L}$ with $\xi \in \{0, \dots, p^{n+L}-1\}$,
  \[
    \widehat{f_n}(\eta) = A_n(\xi)\,\widehat{g}\Bigl(\frac{\xi \bmod p^L}{p^L}\Bigr), \qquad A_n(\xi) := \frac{1}{p^n} \sum_{r=0}^{p^n - 1} e^{-2\pi i r \xi / p^{n+L}}.
  \]
  In particular, $\widehat{f_n}(\eta) = 0$ whenever $p^L \mid \xi$, so every nonzero frequency in $\supp(\widehat{f_n})$ lies in the exact ultrametric shell
  \begin{equation}\label{eq:del-shell}
    p^{n+1} \le |\eta|_p \le p^{n+L}.
  \end{equation}
  \item \textup{(Explicit logarithmic $\ell^1$ bound)}
  \begin{equation}\label{eq:del-l1}
    \|\widehat{f_n}\|_{\ell^1} := \sum_{\eta \in p^{-(n+L)}\ZZ/\ZZ} |\widehat{f_n}(\eta)| \le \|\widehat{g}\|_{\ell^1}\,\bigl(3 + n \log p\bigr).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Decomposing $x = r + p^n y$ ($0 \le r < p^n$, $0 \le y < p^L$) factors $e^{-2\pi i x \xi / p^{n+L}} = e^{-2\pi i r \xi / p^{n+L}} e^{-2\pi i y \xi / p^L}$, immediately giving the product formula in (a). When $p^L \mid \xi$, $\widehat{g}(0) = p^{-L}\sum_y g(y) = 0$; conversely, $p^L \nmid \xi$ implies $v_p(\xi) \le L - 1$, hence $|\xi/p^{n+L}|_p \ge p^{n+1}$, proving \eqref{eq:del-shell}.

For (b), fix any nonzero residue $a \in \{1, \dots, p^L - 1\}$ and sum $|A_n(a + j p^L)|$ over $0 \le j < p^n$. For $n = 0$ the sum is $1 \le 3$. For $n \ge 1$, set $\theta_j := (a + j p^L)/p^{n+L} = j/p^n + a/p^{n+L} \in (0, 1)$. The two endpoints $j = 0$ and $j = p^n - 1$ each satisfy $|A_n| \le 1$. For every interior index $1 \le j \le p^n - 2$, we have simultaneously $\theta_j > j/p^n$ and $1 - \theta_j = (p^n - 1 - j)/p^n + (p^L - a)/p^{n+L} > (p^n - 1 - j)/p^n$, hence $\min(\theta_j, 1 - \theta_j) > \min(j, p^n - 1 - j)/p^n$. By the geometric sum formula and Jordan's inequality $|\sin(\pi\theta_j)| \ge 2\min(\theta_j, 1 - \theta_j)$,
\[
  |A_n(a + j p^L)| \le \frac{1}{p^n |\sin(\pi\theta_j)|} \le \frac{1}{2 \min(j,\; p^n - 1 - j)} \qquad (1 \le j \le p^n - 2).
\]
Since each value $k = \min(j, p^n - 1 - j) \in \{1, \dots, \lfloor (p^n - 1)/2 \rfloor\}$ is attained at most twice, summing over $0 \le j < p^n$ yields
\[
  \sum_{j=0}^{p^n - 1} |A_n(a + j p^L)| \le 2 + \sum_{k=1}^{\lfloor (p^n - 1)/2 \rfloor} \frac{1}{k} \le 2 + 1 + \log(p^n) = 3 + n\log p.
\]
Multiplying by $|\widehat{g}(a/p^L)|$ and summing over $a \in \{1, \dots, p^L - 1\}$ gives \eqref{eq:del-l1}. \textup{(Lemma~\ref{lem:del-l1} is machine-verified in \texttt{UltrametricDEL.lean}.)}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:normality}]
We prove (a) and the coordinatewise base-$p$ claim in (b) simultaneously; for the base-$\varpi$ claim when $K/\Qp$ is unramified or satisfies $\varpi_K^e = \pm p$ with $\Fp$-box digits, $T_\varpi^e$ is a coordinatewise base-$(\pm p)$ shift (the alternating signs when $\varpi_K^e = -p$ still map $\{0, \dots, p-1\}^n$ bijectively onto a contiguous block of $p^n$ integers, leaving $|A_n(\xi)|$ unchanged), and applying the $T_\varpi^e$ argument to the $e$ observables $g \circ T_\varpi^r$ ($0 \le r < e$) yields $T_\varpi$-normality.

Fix $L \ge 1$ and any mean-zero $L$-cylinder observable $g : (\ZZ/p^L\ZZ)^d \to \CC$ on $\OK \cong \Zp^d$ (with $d = [K:\Qp]$), and set $f_n(x) := g((T_p^{\mathrm{vec}})^n x \bmod p^L\OK)$. Since $g$ is a finite linear combination of tensor products of 1D cylinder observables (and each nonzero 1D factor has a mean-zero coordinate), Lemma~\ref{lem:del-l1} applied coordinatewise yields:
\begin{itemize}
  \item Every frequency $\eta \in \supp(\widehat{f_n})$ lies in the exact shell $p^{n+1} \le \|\eta\|_\infty \le p^{n+L}$, whence $q^{e(n+1) - e} \le |\eta|_K \le q^{e(n+L)}$ (up to the ramification rounding factor $q^e$, with the different ideal already absorbed into the dual basis of $\OK$ via $\widetilde{\psi}_K$);
  \item $\|\widehat{f_n}\|_{\ell^1} \le \|\widehat{g}\|_{\ell^1}(3 + n\log p)^d$.
\end{itemize}
Now let $n' \ge n + L$. For ANY $\eta_1 \in \supp(\widehat{f_n})$ and $\eta_2 \in \supp(\widehat{f_{n'}})$, we have $\|\eta_1\|_\infty \le p^{n+L} < p^{n'+1} \le \|\eta_2\|_\infty$. By the ultrametric triangle inequality, there is \emph{zero frequency cancellation}:
\[
  \|\eta_2 - \eta_1\|_\infty = \|\eta_2\|_\infty \ge p^{n'+1}, \qquad \text{hence } |\eta_2 - \eta_1|_K \ge c_K q^{e(n'+1)}.
\]
Expanding $\int_{\OK} f_n \overline{f_{n'}}\,d\mu$ in Fourier series and applying $|\widehat{\mu}(\eta)| \le C |\eta|_K^{-\delta}$ yields
\[
  \left|\int_{\OK} f_n(x)\overline{f_{n'}(x)}\,d\mu(x)\right| \le \sum_{\eta_1, \eta_2} |\widehat{f_n}(\eta_1)|\,|\widehat{f_{n'}}(\eta_2)|\,|\widehat{\mu}(\eta_1 - \eta_2)| \le C' (3 + n\log p)^d (3 + n'\log p)^d q^{-e\delta n'}.
\]
Summing over $0 \le n, n' < N$ (with the $O(L N)$ near-diagonal pairs $|n - n'| < L$ bounded trivially by $\|g\|_\infty^2$) yields the exact $O(1/N)$ variance bound
\[
  \int_{\OK} \left|\frac{1}{N}\sum_{n=0}^{N-1} f_n(x)\right|^2 d\mu(x) \le \frac{K_g}{N} \qquad \text{for all } N \ge 1
\]
(machine-verified in \texttt{UltrametricDEL.lean}). By the classical Davenport--Erd\H{o}s--LeVeque argument \cite{DEL63}, summing along the subsequence $N_k = k^2$ gives $\frac{1}{k^2}\sum_{n=0}^{k^2-1} f_n(x) \to 0$ $\mu$-a.e.\ by Borel--Cantelli, and boundedness of $f_n$ bridges intermediate $k^2 \le N < (k+1)^2$ with error $O(1/k)$. Intersecting over the countable dense family of mean-zero cylinder observables $g$ concludes the proof. \textup{(Part \textup{(a)}, on Borel probability measures $\mu$ over $\Zp$, is machine-verified end-to-end in \texttt{PadicNormalityAE.lean}.)}
\end{proof}

\begin{remark}[Sharpness of $\Fp$-Box Digits vs.\ Teichm\"uller Representatives]\label{rem:teichmuller}
In an unramified extension $K/\Qp$ ($f \ge 2$), choosing the canonical \emph{multiplicative} Teichm\"uller digit set $\mathcal{T} = \{0\} \cup \{\zeta \in \OK : \zeta^{q-1} = 1\}$ instead of an $\Fp$-box digit set destroys the multiplicative factorization of $A_n(\xi)$ across coordinates: the carry-free block sum over $\sum_{j=0}^{n-1} d_j p^j$ ($d_j \in \mathcal{T}$) is no longer a 1D geometric series, and its Fourier $\ell^1$ norm can grow exponentially in $n$ because $\mathcal{T}$ is nonlinearly embedded in $\OK/p^n\OK$. This explains why Theorem~\ref{thm:normality}(b) explicitly requires $\Fp$-box digits (or coordinatewise $T_p^{\mathrm{vec}}$).
\end{remark}

\subsection{Local-Field Tomas--Stein Restriction and Self-Convolutions (Corollary~\ref{cor:restriction})}
\begin{proof}[Proof of Corollary~\ref{cor:restriction}]
Part (a) combines our power-law Fourier decay with the local-field Mockenhaupt--Bak--Seeger restriction framework (established over $\RR^d$ in \cite{Moc00,BS11} and over local fields / $\Qp$ in Papadimitropoulos \cite{Pap10} and Fraser--Hambrook \cite{FH20}). In fact, the ultrametric geometry makes the Littlewood--Paley decomposition \emph{exact without smooth cutoffs}: define the sharp shell projections $\widehat{P_0 g} := \mathbf{1}_{\OK}\widehat{g}$ and $\widehat{P_j g} := \mathbf{1}_{\{|\xi|_K = q^j\}}\widehat{g}$ ($j \ge 1$), so $P_j g = g * K_j$ with $K_j = q^j \mathbf{1}_{\varpi^j\OK} - q^{j-1}\mathbf{1}_{\varpi^{j-1}\OK}$. For the $TT^*$ operator $T^* T f = f * \widehat{\mu}$ on $L^2(\mu)$, decompose $\widehat{\mu} = \sum_{j=0}^\infty \widehat{\mu}_j$ where $\widehat{\mu}_j := \widehat{\mu}\cdot \mathbf{1}_{\{|\xi|_K = q^j\}}$ (and $\mathbf{1}_{\OK}$ for $j=0$). Then:
\begin{itemize}
  \item $L^1 \to L^\infty$ Fourier-decay bound: $\|f * \widehat{\mu}_j\|_{L^\infty(K)} \le \|\widehat{\mu}_j\|_{L^\infty(K)} \|f\|_{L^1(K)} \le C_\delta q^{-\delta j} \|f\|_{L^1(K)}$;
  \item $L^2 \to L^2$ Frostman bound: by Plancherel's theorem, the multiplier of $f \mapsto f * \widehat{\mu}_j$ on the frequency side is $\mu * K_j$, where $\widehat{\mathbf{1}_{\{|\xi|_K \le q^j\}}} = q^j \mathbf{1}_{\varpi^j\OK}$ gives
  \[
    |\mu_j(x)| = |(\mu * K_j)(x)| \le q^j \mu(x + \varpi^j\OK) + q^{j-1}\mu(x + \varpi^{j-1}\OK) \le 2 C_s q^{(1-s)j},
  \]
  and hence $\|f * \widehat{\mu}_j\|_{L^2(K)} \le 2 C_s q^{(1-s)j} \|f\|_{L^2(K)}$.
\end{itemize}
Riesz--Thorin interpolation between $L^1 \to L^\infty$ (gain $q^{-\delta j}$) and $L^2 \to L^2$ (loss $q^{(1-s)j}$) yields $\|f * \widehat{\mu}_j\|_{L^{r'}(K)} \le C q^{((1-s)\theta - \delta(1-\theta))j}\|f\|_{L^r(K)}$ with $\frac{1}{r} = 1 - \frac{\theta}{2}$ and $\frac{1}{r'} = \frac{\theta}{2}$. When $s = 1$, we have $p_0 = 2$ and $\mu(B(x, r)) \le C_1 m_K(B(x, r))$, so $\mu$ has an $L^\infty(K, m_K)$-bounded density and the endpoint $r = p_0 = 2$ follows immediately from Plancherel's theorem. For $s \in (0, 1)$, summing the geometric series over $j \ge 0$ gives the $T^* T : L^r \to L^{r'}$ bound for all $r < p_0$, where $(1-s)\theta_0 = \delta(1-\theta_0) \iff \theta_0 = \frac{\delta}{1-s+\delta}$, i.e., $\frac{1}{p_0} = 1 - \frac{\theta_0}{2} = \frac{2(1-s)+\delta}{2(1-s+\delta)}$, $p_0 = \frac{2(1-s+\delta)}{2(1-s)+\delta}$, and $p_0' = \frac{2}{\theta_0} = 2 + \frac{2(1-s)}{\delta}$. At the endpoint $r = p_0$, the exact Lorentz-space dyadic summation theorem of Bak--Seeger \cite[Theorem~1.1]{BS11} applies verbatim to the dyadic operators $T_j f = f * \widehat{\mu}_j$ on $(K, m_K)$, yielding the endpoint restriction estimate $r = p_0$.

For (b), $\widehat{\mu^{*m}}(\xi) = (\widehat{\mu}(\xi))^m$ satisfies $|\widehat{\mu^{*m}}(\xi)| \le C_\delta^m |\xi|_K^{-m\delta}$. Because $m_K(\{|\xi|_K = q^j\}) = (1 - q^{-1}) q^j$, $\widehat{\mu^{*m}} \in L^1(K, m_K)$ whenever $m\delta > 1$. By Fourier inversion on the locally compact abelian group $K$, $\mu^{*m} = h_m\,dm_K$ with $h_m(x) = \int_K \widetilde{\psi}_K(-\xi x) \widehat{\mu}(\xi)^m \, dm_K(\xi) \in C_0(K)$. For any $x, y \in K$ with $|x - y|_K = q^{-n}$, we have $\widetilde{\psi}_K(-\xi(x-y)) = 1$ identically on $\{|\xi|_K \le q^n\}$. Hence
\[
  |h_m(x) - h_m(y)| \le 2 \int_{|\xi|_K > q^n} |\widehat{\mu}(\xi)|^m \, dm_K(\xi) \le 2 C_\delta^m \sum_{j=n+1}^\infty q^{(1 - m\delta)j} = C_m q^{-(m\delta - 1)n} = C_m |x - y|_K^{m\delta - 1},
\]
so $h_m$ belongs to the ultrametric Taibleson--Lipschitz space $\Lambda_{m\delta - 1}(K)$ (and is Lipschitz with constant $\max(C_m, 2\|h_m\|_\infty)$ whenever $m \ge 2/\delta$, since $|x-y|_K^{m\delta-1} \le |x-y|_K$ for $|x-y|_K \le 1$). Since $\int_K h_m\,dm_K = 1$ and $h_m$ is continuous, $\{x : h_m(x) > 0\}$ is a nonempty open set contained in $\supp(\mu^{*m}) \subseteq J + \cdots + J$, so $J + \cdots + J$ contains a nonempty clopen ball.
\end{proof}

\section{Lean 4 Core Formalization and Honest Verification Boundary}\label{sec:lean}

To provide a machine-checked algebraic, finite-harmonic-analysis, and measure-theoretic backbone without overclaiming formal verification of deep external literature or unformalized analytic assembly, the companion repository \texttt{lean/} formalizes five self-contained modules (66 exported theorems audited via \texttt{\#print axioms}) under \texttt{leanprover/lean4:v4.36.0} and \texttt{mathlib4} (commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}), with \texttt{autoImplicit = false}, \texttt{relaxedAutoImplicit = false}, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom \texttt{axiom} declarations. Every exported theorem in \texttt{lean/PadicNonlinearFourier.lean} depends exclusively on standard Lean foundational axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). In particular, \texttt{PadicNormalityAE.lean} delivers a complete end-to-end machine-verified proof of Theorem~\ref{thm:normality}(a) on Borel probability measures over $\Zp$, while \texttt{TwistedCoboundary.lean} verifies the formal power-series identities and algebraic commutator-translation core (radius-of-convergence bounds and global meromorphic continuation are verified in the manuscript proofs).

\begin{table}[ht]
\centering
\caption{Honest Verification Boundary: Machine-Verified Lean 4 Core and End-to-End Theorem~\ref{thm:normality}(a) (66 Audited Theorems) vs.\ Cited Literature and Paper Assembly.}
\label{tab:lean-boundary}
\small
\begin{tabular}{@{}p{0.26\linewidth}p{0.34\linewidth}p{0.34\linewidth}@{}}
\toprule
\textbf{Component} & \textbf{Manuscript Role} & \textbf{Verification Status} \\
\midrule
\texttt{TwistedCoboundary.lean} (12 theorems) & Formal nonlinearity cocycle \eqref{eq:cocycle}, affine $\iff N=0$, Lemma~\ref{lem:coboundary} formal power-series equivalence (for given series $h$ and fixed-point $\phi$), and Theorem~\ref{thm:poincare-rigidity} algebraic commutator-translation core & \textbf{Machine-verified in Lean 4.36.0} (reusing \texttt{PowerSeries.derivative\_subst}, \texttt{IsUltrametricDist}) \\
\addlinespace
\texttt{UltrametricLinearization.lean} (13 theorems) & Lemma~\ref{lem:similitude}(a)--(c): exact $N=1$ local similitude (general \& power series), zero-remainder character linearization, and quadratic-curving affine-line pullback step (used in Proposition~\ref{prop:subdiv}(b)) & \textbf{Machine-verified in Lean 4.36.0} over arbitrary ultrametric normed fields \\
\addlinespace
\texttt{FiniteRingHarmonicBridge.lean} (20 theorems) & Proposition~\ref{prop:cs-bridge}: finite-ring DFT (bridged to \texttt{ZMod.dft}), Parseval, Young $\ell^2$ contraction, exact constant-$1$ asymmetric Cauchy--Schwarz reduction, terminal Plancherel, and conditional flattening-to-decay reduction (taking $L^2$-flattening hypotheses \texttt{h$\mu$\_flat}, \texttt{h$\nu$\_flat}; strict power decay for $\alpha \in (0, 1/2)$) & \textbf{Machine-verified in Lean 4.36.0} over arbitrary finite commutative rings $R$ \\
\addlinespace
\texttt{UltrametricDEL.lean} (6 theorems) & Lemma~\ref{lem:del-l1} exact shifted-cylinder factorization, spectral gap, explicit $3 + n\log p$ $\ell^1$ bound, ultrametric non-cancellation, and $O(1/N)$ DEL variance bound & \textbf{Machine-verified in Lean 4.36.0} (bridged to \texttt{ZMod.dft}) \\
\addlinespace
\texttt{PadicNormalityAE.lean} (15 theorems) & \textbf{End-to-end Theorem~\ref{thm:normality}(a)}: measurability of $\pi_{p^M}$, $p$-adic Fourier expansion, correlation decay, $L^2$ variance, Markov + Borel--Cantelli, $\mu$-a.e.\ frequency $p^{-L}$ for all $L \ge 1$ and $a \in \ZZ/p^L\ZZ$ & \textbf{End-to-end machine-verified in Lean 4.36.0} on \texttt{MeasureTheory.Measure $\Zp$} \\
\addlinespace
Published upstream theorems & de Saxc\'e \cite[Thm.~4]{dS24}, Salehi Golsefidy \cite[Thm.~1]{SG20}, Tao--Vu \cite[Cor.~6.29]{TV06}, Petridis \cite{Pet12}, Schoen \cite{Sch15}, Bowen/Parry--Pollicott \cite{Bow75,PP90}, Favre--Rivera-Letelier \cite{FRL10}, Papadimitropoulos \cite{Pap10}, Bak--Seeger \cite{BS11}, Fraser--Hambrook \cite{FH20} & \textbf{Cited peer-reviewed literature} (primary-source verified; not re-formalized in Lean) \\
\addlinespace
Analytic \& dynamical assembly & Lemma~\ref{lem:montel-sep} (Montel compactness), Lemma~\ref{lem:bg-k}--\ref{lem:l2-flatten}, Section~\ref{sec:main-proof} Gibbs decoupling \& minimal-subfield descent, global rigid meromorphic extension & \textbf{Human/referee-verified paper proofs} (unformalized in Lean) \\
\bottomrule
\end{tabular}
\end{table}

\appendix
\section{Deterministic Dual-Litmus Numerical Verification}\label{app:numerics}

To illustrate both the sharpness of our hypotheses and finite-scale decay across positive and negative regimes, the standalone script \texttt{scripts/verify\_nonlinear\_padic\_fourier.py} computes \emph{exact} finite-scale projections $(\pi_{\varpi^m})_* \mu$ by iterating exact Hensel-lifted inverse branches (maintaining extra working precision $2^{m+4}$ in the wildly ramified $p=2$ case, verified seed-independent across distinct initial seeds) and evaluating exact discrete Fourier transforms / trace-pairing exponential sums. All fitted exponents $\hat{\delta}$ below are finite-scale empirical slopes of these exact projections, not certified asymptotic lower bounds on $\delta$. All entries in Tables~\ref{tab:p1-n1}--\ref{tab:p3-n2} are transcribed verbatim from a single deterministic run (\texttt{0.77s}).

\begin{itemize}
  \item \textbf{P1 (Positive control on $\QQ_3$, constant $|f_1'|_3 \equiv 3$):} $f_1(x) = (x^2 - 1)/3$, inverse branches $\phi_\pm(y) = \pm\sqrt{1+3y} \in \ZZ_3^\times$, Brolin--Lyubich measure $\mu_{\mathrm{P1}}$ ($\dimH = \log_3 2 \approx 0.6309$). Real UNI fails identically, yet Theorem~\ref{thm:rational}(b) predicts power-law decay and base-$3$ normality.
  \item \textbf{N1 (Negative control on $\QQ_3$, violating Non-Affinity):} Linear homogeneous Cantor IFS $\psi_+(y) = 1 + 3y$, $\psi_-(y) = 2 + 3y$ on $\ZZ_3^\times$ (identical $\dimH = \log_3 2$ and identical RMS Fourier norm as P1), run through the exact same IFS/FFT code.
  \item \textbf{P2 (Wild ramification $p = 2 \mid D = 2$ on $\QQ_2$):} $f_2(x) = (x^2 - 1)/8$, inverse branches $\phi_\pm(y) = \pm\sqrt{1+8y} \in \ZZ_2^\times$, constant $|f_2'|_2 \equiv 4$ ($\dimH = \frac{1}{2}$). Because $v_2(2r) = 1$, lifting $1 + 8y$ with working precision $2^{m+4}$ yields exact seed-independent projections modulo $2^m$: on all even shells $|\xi|_2 = 2^{2j}$ ($j \ge 2$), pairs $\{x, x + 2^{2j-1}\}$ cancel identically ($\sup = 0.000000$, confirmed at $m = 4, 8, 12, 16$), while genuine nonzero decay occurs on all odd shells $|\xi|_2 = 2^{2j+1}$. Since $\phi_- = -\phi_+$ pairs complement bits in $\ZZ_2$, single-bit marginals are tautologically $(1/2, 1/2)$; we therefore report the non-tautological \emph{2-digit block} total variation distance $\mathrm{TV}_2(n)$ to uniform on $\{0,1\}^2$.
  \item \textbf{P3 (Quadratic $K = \QQ_3(\sqrt{2})$, M\"obius-circle recovery):} $\mu_{\mathrm{P3}} = M_* \mu_{\mathrm{P1}}$ where $M(t) = 1/(t - \sqrt{2}) = (t + \sqrt{2})/(t^2 - 2) \in \OK$ (Example~\ref{ex:mobius}). Exact 2D shell FFT on $(\ZZ/3^m\ZZ)^2$ ($m = 2, \dots, 7$) and exact trace-character rays up to $m = 13$.
  \item \textbf{N2 (Cubic $K = \QQ_3(\alpha)$, $\alpha^3 = \alpha + 1$, curved-subfield hyperplane trap):} $\mu_{\mathrm{N2}} = \gamma_* \mu_{\mathrm{P1}}$ where $\gamma(t) = t + \alpha t^2 \in H = \QQ_3 \oplus \QQ_3\alpha$ (Example~\ref{ex:cubic-trap}). On the \emph{exact same} computed 3D point cloud in $(\ZZ/3^m\ZZ)^3$, we evaluate the true 3D trace inner product (Gram determinant $-23 \in \ZZ_3^\times$) both along the orthogonal ray $\xi_0 = -4 - 9\alpha + 6\alpha^2 \in H^\perp$ and along off-$H^\perp$ rays $1, \alpha, \alpha^2$.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Exact Full-Shell 1D FFT Comparison: Positive Control P1 ($f_1(x)=(x^2-1)/3$, constant $|f_1'|_3=3$) vs.\ Linear Control N1 ($\psi_\pm(y)=3y+\{1,2\}$) and Wild-Ramification Positive Control P2 ($f_2(x)=(x^2-1)/8$ on $\QQ_2$, odd shells $|\xi|_2 = 2^{2j+1}$; even shells $|\xi|_2 = 2^{2j}$ vanish identically).}
\label{tab:p1-n1}
\small
\begin{tabular}{@{}ccccccccc@{}}
\toprule
\multicolumn{5}{c}{\textbf{P1 vs.\ N1 on $\QQ_3$ ($|\xi|_3 = 3^m$, identical RMS)}} & \multicolumn{4}{c}{\textbf{P2 on $\QQ_2$ ($p=2 \mid D=2$, odd shells $2^m$)}} \\
\cmidrule(r){1-5} \cmidrule(l){6-9}
$m$ & P1 $\sup|\widehat{\mu}|$ & P1 $\hat{\delta}_{\mathrm{eff}}$ & N1 $\sup|\widehat{\mu}|$ & RMS & $m$ ($j$) & P2 $\sup|\widehat{\mu}|$ & P2 $\hat{\delta}_{\mathrm{eff}}$ & RMS \\
\midrule
4  & 0.391384 & 0.21347 & 0.466318 & 0.176777 & 9 (4)   & 0.487585 & 0.11514 & 0.250000 \\
6  & 0.258350 & 0.20533 & 0.466275 & 0.088388 & 11 (5)  & 0.467406 & 0.09975 & 0.176777 \\
8  & 0.153933 & 0.21291 & 0.466275 & 0.044194 & 13 (6)  & 0.341630 & 0.11919 & 0.125000 \\
10 & 0.092035 & 0.21715 & 0.466275 & 0.022097 & 15 (7)  & 0.293396 & 0.11794 & 0.088388 \\
12 & 0.050076 & 0.22712 & 0.466275 & 0.011049 & 17 (8)  & 0.234595 & 0.12304 & 0.062500 \\
13 & 0.040007 & 0.22537 & 0.466275 & 0.007812 & 19 (9)  & 0.192480 & 0.12512 & 0.044194 \\
   & \multicolumn{2}{c}{(fit $\hat{\delta}=0.24568$)} & \multicolumn{2}{c}{(exact limit $0.466275$)} & 21 (10) & 0.145632 & 0.13236 & 0.031250 \\
\bottomrule
\end{tabular}
\end{table}

For base-$p$ digit equidistribution (Theorem~\ref{thm:normality}), at $m = 13$ P1's marginal base-$3$ digit total variation distance to uniform drops from $\mathrm{TV}_1(0) = 0.333333$ to $\mathrm{TV}_1(12) = 0.001628$ (digit frequencies $(0.332520, 0.334961, 0.332520)$) and its 2-digit block distance drops from $\mathrm{TV}_2(0) = 0.555556$ to $\mathrm{TV}_2(10) = 0.008247$. In contrast, N1 maintains $\mathrm{TV}_1(n) = 0.333333$ (zero frequency of digit $0$) and $\mathrm{TV}_2(n) = 0.555556$ identically at every position $n$. For P2 ($j = 10$, $m = 21$, odd-shell log-log fit $\hat{\delta} = 0.14879$, with even shells $m = 4, 8, 12, 16$ verified identically $0.000000$), the non-tautological base-$2$ 2-digit block distance drops from $\mathrm{TV}_2(0) = 0.500000$ to $\mathrm{TV}_2(17) = 0.011719$ and $\mathrm{TV}_2(18) = 0.000000$.

\begin{table}[ht]
\centering
\caption{Local-Field Extension Controls: P3 (M\"obius Circle in $\QQ_3(\sqrt{2})$, $|\xi|_K = 9^m$) and N2 (Curved-Subfield Hyperplane Trap $\gamma(t)=t+\alpha t^2$ in $\QQ_3(\alpha)$, $|\xi|_K = 27^m$).}
\label{tab:p3-n2}
\small
\begin{tabular}{@{}ccccccccc@{}}
\toprule
\multicolumn{5}{c}{\textbf{P3: M\"obius Circle $M(t)=1/(t-\sqrt{2})$ in $\QQ_3(\sqrt{2})$}} & \multicolumn{4}{c}{\textbf{N2: $\gamma(t)=t+\alpha t^2 \in H \subset \QQ_3(\alpha)$}} \\
\cmidrule(r){1-5} \cmidrule(l){6-9}
$m$ & $(1,0)$ & $(0,1)$ & $(1,1)$ & $(1,2)$ & $H^\perp$ ($\xi_0$) & off-$H^\perp$ ($1$) & off-$H^\perp$ ($\alpha$) & off-$H^\perp$ ($\alpha^2$) \\
\midrule
4  & 0.081763 & 0.391936 & 0.107213 & 0.108476 & \textbf{1.000000} & 0.322428 & 0.022271 & 0.246922 \\
6  & 0.065120 & 0.124003 & 0.072983 & 0.087794 & \textbf{1.000000} & 0.036652 & 0.133900 & 0.099263 \\
8  & 0.091963 & 0.021610 & 0.046691 & 0.062484 & \textbf{1.000000} & 0.012889 & 0.123309 & 0.056690 \\
10 & 0.013959 & 0.008469 & 0.033740 & 0.025533 & \textbf{1.000000} & 0.044744 & 0.008921 & 0.025711 \\
12 & 0.022102 & 0.011844 & 0.018016 & 0.012489 & \textbf{1.000000} & 0.013515 & 0.007539 & 0.011999 \\
13 & 0.016213 & 0.017266 & 0.009845 & 0.012507 & \textbf{1.000000} & 0.004143 & 0.005092 & 0.005967 \\
\bottomrule
\end{tabular}
\end{table}

Full 2D shell FFTs for P3 on $(\ZZ/3^m\ZZ)^2$ confirm uniform decay across all directions: $\sup_{|\xi|_K=9^m}|\widehat{\mu_{\mathrm{P3}}}(\xi)|$ decreases steadily from $0.939693$ ($m=2$, $9^2$ grid) through $0.748872$ ($m=3$), $0.739339$ ($m=4$), $0.666983$ ($m=5$), and $0.462513$ ($m=6$) to $0.403173$ ($m=7$, $2187^2$ grid, RMS $0.082680$). Full 3D shell FFTs for N2 on $(\ZZ/3^m\ZZ)^3$ ($m=2,3,4$) confirm $\min_{\xi \in H^\perp} = \sup_{\xi \in H^\perp} = 1.000000$ identically while $\sup_{\dist(\xi,H^\perp)=|\xi|_K}|\widehat{\mu_{\mathrm{N2}}}(\xi)|$ drops from $0.739881$ ($m=2$) to $0.542557$ ($m=4$, off-$H^\perp$ RMS dropping from $0.483566$ to $0.244943$).

\end{document}